\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{placeins}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{example}[theorem]{Example}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Pp}{\mathbb P}
\newcommand{\Pone}{\mathbb P_1}
\newcommand{\Aform}{\widehat{\mathcal A}^{\,\mathrm{form}}}
\newcommand{\Aone}{\widehat{\mathcal A}^{\,\mathrm{form}}_1}
\newcommand{\Atwo}{\widehat{\mathcal A}^{\,\mathrm{form}}_2}

\title[The Goodspeed Function]{The Goodspeed Function: \\
Classification, Left-Tail Geometry, and Arithmetic Nodal Waves
}

\author{Samuel A. Hambleton}

\date{24 November, 2026}

\subjclass[2020]{Primary 11A41; Secondary 30C15, 33B15, 11M41, 11P32, 11N05, 35L05.}

\keywords{Goodspeed function, Gamma function, Wilson's theorem, primes,
non-real zeros, Gaussian lattice, TUCKE coordinates, left-tail asymptotics,
inverse rigidity, prime zeta function, arithmetic nodal geometry,
wave equation, prime pairs, Goldbach representations, prime gaps}

\begin{document}

\maketitle

\begin{abstract}
Let
\[
W(z)=\frac{\Gamma(z)+1}{z},
\qquad
G(z)=\frac{\sin^2(\pi z)+\sin^2(\pi W(z))}{\pi^2},
\]
so that the real zero set of \(G\) is \(\{1\}\cup\mathbb P\). We develop three complementary aspects of the complex and arithmetic geometry of \(G\).

First, we normalize the formal TUCKE classification data by a Gaussian lattice coordinate
\(\widehat\xi_G\in\mathbb Z[i]\) and a five-state residue
\(\lambda_5\in\mathbb Z/5\mathbb Z\). Their pair faithfully recovers every formally admissible state, while the global realization of all such states by zeros of \(G\) remains conjectural.

Second, we prove the existence and asymptotic isolation of a canonical non-real Family \((-i)\) tail accumulating at \(0\). Its zeros lie on quartic cusps and admit a convergent parametrization
\[
z_c^+=c^{-1/2}Z(c^{-1/2})
\]
by one holomorphic germ. The resulting triangular expansion recovers
\(\gamma,\zeta(2),\zeta(3),\ldots\) from the canonically labelled tail. From the exact unlabelled zero cloud in an arbitrarily small punctured neighbourhood of \(0\), we recover the Wilson germ up to its integer gauge, determine \(G\) as a punctured germ, and in the Gamma specialization reconstruct the prime-zeta function on \(\Re s>1\).

Finally, the d'Alembert wave
\[
Q_G(x,t)=\tfrac12\bigl(G(x-t)+G(x+t)\bigr)
\]
has real nodes exactly at
\[
\left(\frac{p+q}{2},\frac{q-p}{2}\right),
\qquad p,q\in\{1\}\cup\mathbb P.
\]
Its characteristic jets separate the two endpoint jets, while vertical, horizontal, and rational-affine slices encode prime sums, fixed differences, and general two-prime affine relations. We also prove a positive fixed-gap detector and an unconditional macroscopic nodal density law derived from the prime number theorem.
\end{abstract}

\section{Introduction and common framework} \label{sec:mainintro}

At first sight, the Goodspeed function introduced below appears somewhat
ad hoc: it combines a Gamma-derived quantity with elementary
trigonometric functions in a way that is not suggested by any standard
special-function construction. Nevertheless, it is built entirely from
Euler's Gamma function and elementary operations, and beneath this
seemingly artificial definition lies a rigid arithmetic and geometric
structure. Its real zero set consists exactly of \(1\) and the rational
primes; its non-real zeros exhibit a discrete classification and a
canonical asymptotic tail from which Gamma- and zeta-theoretic data can
be reconstructed; and the same real zero divisor generates, through the
one-dimensional wave equation, a nodal geometry encoding classical
relations among primes. The purpose of this article is to develop these
three aspects of a single analytic object and to distinguish carefully
between the structures that are proved and those that remain
conjectural.

To make this precise, define the Wilson--Gamma function
\[
W(z):=\frac{\Gamma(z)+1}{z}
\]
and the Goodspeed function
\[
G(z):=
\frac{\sin^2(\pi z)+\sin^2(\pi W(z))}{\pi^2}.
\]

The earlier inspiration for \(G\) came from considering
 \begin{equation*}
f_{N,\varepsilon}(x)
:=
\sin^2\left(\frac{N\pi}{x}\right)
+
\varepsilon\sin^2(\pi x),
\qquad
0<\varepsilon\le1.
\end{equation*}
Here $N$ is a positive composite integer;
see \cite[p.~30, Eq.~(1.66) and Lemma~1.2]{cfg4}.
Since both summands are nonnegative on
the positive real axis,
\[
f_{N,\varepsilon}(x)=0
\quad\Longleftrightarrow\quad
x\in\mathbb Z_{>0}
\ \text{and}\ x\mid N.
\]
Thus locating a nontrivial positive zero
is directly related to finding a
nontrivial divisor of $N$.

The trigonometric appearance of \(G\) is somewhat deceptive. Euler's
reflection formula
\[
\Gamma(z)\Gamma(1-z)=\frac{\pi}{\sin(\pi z)}
\]
(see~\cite{DLMF}) shows that \(G\) may be expressed entirely in terms of
the Gamma function and elementary operations:
\[
G(z)
=
\Gamma^{-2}(z)\Gamma^{-2}(1-z)
+
\Gamma^{-2}\!\left(\frac{\Gamma(z)+1}{z}\right)
\Gamma^{-2}\!\left(1-\frac{\Gamma(z)+1}{z}\right).
\]
Thus the arithmetic and geometric structures studied below arise from
a construction that, despite its initial appearance, is intrinsically
Gamma-theoretic.

We shall also use the associated sheet function
\[
S(z):=
\frac{\sin(\pi W(z))}{\sin(\pi z)}.
\]
Throughout,
\[
\Omega_G:=\mathbb C\setminus\{0,-1,-2,\ldots\}.
\]
The functions \(W\) and \(G\) are holomorphic on \(\Omega_G\), while
\(S\) is meromorphic there, with removable values filled by analytic
continuation whenever appropriate.

The arithmetic starting point is Wilson's theorem. For real
\(x\in\Omega_G\), both terms in
\[
\pi^2G(x)
=
\sin^2(\pi x)+\sin^2(\pi W(x))
\]
are nonnegative. Hence a real zero must be a positive integer \(n\)
for which
\[
W(n)=\frac{(n-1)!+1}{n}\in\mathbb Z.
\]
Consequently
\[
Z(G)\cap\mathbb R
=
\{1\}\cup\mathbb P
=:\mathcal P_1,
\]
where \(\mathbb P\) denotes the rational primes. Here and below,
\(Z(G)\) denotes the set of zero locations, without multiplicity.
Each \(p\in\mathcal P_1\) is in fact a double zero: if \(z=p+h\), then
\[
G(p+h)
=
\bigl(1+W'(p)^2\bigr)h^2+O(h^3),
\qquad h\to0.
\]
Thus the positive-real arithmetic divisor of \(G\) is completely
explicit.

\begin{remark}[Arithmetic singularities of the sheet function]
\label{rem:arithmetic-sheet-divisor}
The sheet function
\[
S(z)=\frac{\sin(\pi W(z))}{\sin(\pi z)}
\]
provides a complementary analytic encoding of
primality.

At a positive prime $p$, Wilson's theorem
gives $W(p)\in\mathbb Z$. The apparent
singularity is removable, with
\[
S(p)=(-1)^{W(p)-p}W'(p)\ne0.
\]
Indeed, $W'(2)=-\gamma/2$, while
$W'(p)>0$ for every prime $p\ge3$.

At a positive composite integer $n$, however,
$W(n)\notin\mathbb Z$, so $S$ has a simple
pole. Consequently, for every integer
$n\ge2$,
\[
\mathbf{1}_{\mathbb P}(n)
=
1+\operatorname{Res}_{z=n}
\frac{S'(z)}{S(z)}.
\]

This distinction also has a contour
interpretation. Let $U$ be a bounded
connected component of
\[
\{z:\Re z>0,\ |S(z)|>1\},
\]
whose closure lies in the open right
half-plane and whose boundary is piecewise
$C^1$. If $h$ is holomorphic on a
neighbourhood of $\overline U$, the
residue theorem gives
\[
\sum_{\substack{p\in U\\p\in\mathbb P}}h(p)
=
\sum_{n\in U\cap\mathbb Z_{\ge2}}h(n)
+
\frac{1}{2\pi i}
\int_{\partial U}
h(z)\frac{S'(z)}{S(z)}\,dz.
\]
Indeed, $S$ has no zeros in $U$, and its
poles there are precisely the positive
composite integers, all simple.

Thus the geometry of the sheet function
provides an exact arithmetic contour
formula, independently of the conjectural
global classification of its non-real
sheet zeros.
\end{remark}

Related analytic encodings of primality based on Wilson's theorem,
Gamma functions, and trigonometric expressions have appeared previously;
see, for example, Connes~\cite{ConnesWilson}. For the classical number-theoretic
background to Wilson's theorem and its converse, we refer to Hardy and
Wright~\cite{HardyWright}.

Away from the real axis, the zero geometry is much richer. The
factorization
\[
\pi^2G(z)
=
\bigl(\sin(\pi z)+i\sin(\pi W(z))\bigr)
\bigl(\sin(\pi z)-i\sin(\pi W(z))\bigr)
\]
shows that every non-real zero satisfies
\[
S(z)=\pm i.
\]
The non-real zero set may therefore be viewed as a distinguished
collection of \(i\)- and \(-i\)-points of the Gamma-derived meromorphic
function \(S\). The study of zeros, \(a\)-points, and value distribution of meromorphic
functions is classical; see, for example, Nevanlinna~\cite{Nevanlinna}
and Goldberg--Ostrovskii~\cite{GoldbergOstrovskii}. There is also an
extensive computational literature on locating zeros and poles of
meromorphic functions; a recent subdivision-based approach with error
control is given by Chen~\cite{ChenZerosPoles}. The emphasis here is different:
rather than locating isolated zeros numerically, we seek discrete
organization, asymptotic structure, and arithmetic information carried
by distinguished parts of the zero set. The purpose of this article is to study three
complementary structures arising from this same function: a discrete
classification of its zeros, a canonical analytic tail accumulating at
the puncture \(0\), and an arithmetic wave whose nodes are generated by
the real zero divisor. 

The first direction is global and discrete. For zeros for which the
analytic classification data are defined, one associates an extended
TUCKE coordinate
\[
\Psi(z)=(\tau,\mu,c,k,\varepsilon),
\]
recording half-plane, family, quasi-index, location and sheet data.
Rather than assuming a complete analytic classification, Section~\ref{sec:classif}
isolates a formal admissible set and studies its intrinsic
combinatorics. We construct a normalized Gaussian coordinate
\[
\widehat\xi_G=\widehat k+i\widehat c\in\mathbb Z[i]
\]
which separates the two principal Types and determines the family
invariant. The remaining finite half-plane/sheet information is encoded
uniformly by
\[
\lambda_5=2\varepsilon-\tau\pmod 5.
\]
The pair
\[
(\lambda_5,\widehat\xi_G)
\in
(\mathbb Z/5\mathbb Z)\times\mathbb Z[i]
\]
recovers every formally admissible TUCKE state. The corresponding
fibres of the Gaussian coordinate have cardinality \(1\), \(2\), or
\(4\), so the role of the five-state residue is uniform rather than
pointwise minimal.

This part of the theory deliberately separates proved combinatorics
from the unresolved analytic realization problem. The normalized
formal lattice and its reconstruction theory are unconditional
statements about the admissible set. What remains conjectural is the
global assertion that every zero of \(G\) possesses exactly one
admissible TUCKE state and that every formally admissible state is
realized by exactly one zero. We formulate this as the Fundamental
Classification Conjecture. A related invariant-coincidence statement,
linking the quasi-index of a generated Family \((-i)\) zero to the
Wilson index of its real generating minimum, is likewise retained
globally as a conjecture, although it is proved in substantial
subclasses.

The second direction is local and analytic. Section~\ref{sec:canonicintro} studies a
canonical sequence of non-real Family \((-i)\) zeros accumulating at
the puncture \(0\). For every sufficiently large positive integer
\(c\), a distinguished real local minimum generates a unique simple
conjugate pair
\[
z_c^\pm,
\]
and the two branches approach the origin along the quartic cusps
\[
\Im z
=
\pm\frac12(\Re z)^4
+
o\!\left((\Re z)^4\right).
\]
The upper tail is governed by a single holomorphic germ:
\[
z_c^+
=
c^{-1/2}Z(c^{-1/2}).
\]
Evaluating the same germ at negative values of the local parameter
also produces the corresponding mirror tail approaching \(0\) from
the negative-real side, linking the local analytic construction to the
adjacent \(k=0\) and \(k=-1\) Family \((-i)\) columns of the
classification geometry.

The coefficients of \(Z\) satisfy a triangular recursion in the local
coefficients of \(\Gamma(1+z)\). For the canonically labelled tail,
the real-part asymptotic jet therefore determines
\[
\gamma,\zeta(2),\zeta(3),\ldots.
\]
The arithmetic quantities appearing here are classical; the new point
is the explicit inverse map from the non-real zero geometry to the
Gamma coefficients, without using the positive-real prime zeros as
input. The same tail also has an intrinsic geometric structure: its
zero cloud has Hausdorff dimension \(0\) and box dimension \(2/3\),
admits a genus-two reciprocal canonical product, and has a
complex-moment zeta function whose leading poles record its first
geometric scales.

The labelled and unlabelled inverse problems must be distinguished.
Higher coefficients of the labelled asymptotic jet depend on the
absolute integer origin of the quasi-index. By contrast, a fixed
quartic horn intrinsically selects the canonical upper tail from the
exact unlabelled zero cloud near \(0\). Within the normalized
real-symmetric candidate class, these exact point locations determine
the Wilson germ up to the integer gauge
\[
W\longmapsto W+N,
\qquad N\in\mathbb Z,
\]
and determine \(G\) exactly as a punctured germ. In the Gamma
specialization the gauge is fixed by the Gamma normalization, after
which a Newton--Laplace--Mellin--M\"obius reconstruction recovers the
prime-zeta function on
\[
\Re s>1.
\]
These inverse results are local and do not assume the Fundamental
Classification Conjecture.

The third direction uses only the real arithmetic divisor and is
therefore logically independent of the global non-real classification.
Define the Goodspeed wave by
\[
Q_G(x,t)
:=
\frac12\bigl(G(x-t)+G(x+t)\bigr).
\]
It satisfies the one-dimensional wave equation
\[
(Q_G)_{tt}=(Q_G)_{xx}
\]
wherever the characteristic arguments are regular. Since the real
profile \(G\) is nonnegative, cancellation cannot create a node.
Consequently
\[
Q_G(x,t)=0
\]
if and only if
\[
x-t,\ x+t\in\mathcal P_1.
\]
Equivalently, the complete real nodal set is
\[
\left\{
\left(
\frac{p+q}{2},
\frac{q-p}{2}
\right):
p,q\in\mathcal P_1
\right\}.
\]
Thus the characteristic variables recover the two arithmetic endpoints
of every node exactly.

This simple endpoint representation organizes several classical
arithmetic questions in one plane. Vertical slices correspond to fixed
sums,
\[
p+q=N,
\]
horizontal slices to fixed differences,
\[
q-p=h,
\]
and rational affine lines to relations
\[
Ap+Bq=C.
\]
Goldbach representations, twin primes, fixed prime gaps, Sophie
Germain pairs and more general two-prime affine patterns therefore
appear as directional intersections with one arithmetic nodal set.
The complete characteristic jet at a node separates into the two
real-axis jets of \(G\) at its endpoints, and the Hessian recovers the
two endpoint curvature coefficients separately.

The wave equation itself is elementary and universal; it does not by
itself produce new prime-distribution theorems. Its role here is to
organize the Wilson-theoretic zero divisor into an exact characteristic
geometry. Section~\ref{sec:introduction} accordingly distinguishes structural identities
from classical prime-correlation questions. We prove a positive,
cancellation-free detector for finite fixed-gap counts and a
two-dimensional macroscopic nodal density law obtained by transporting
the prime number theorem through the characteristic map. By contrast,
Goldbach existence, twin-prime infinitude, Polignac-type assertions and
fixed-line Hardy--Littlewood--Dickson asymptotics retain their classical
conjectural status. The geometry identifies the relevant directional
counting problems; it does not replace the arithmetic estimates needed
to solve them.

The three parts are therefore complementary but logically distinct.
Section~\ref{sec:classif} supplies a global formal coordinate system and isolates the
remaining classification conjecture. Section~\ref{sec:canonicintro} proves a substantial
analytic realization near the singular point \(0\) and shows that this
local zero geometry retains enough information to reconstruct the
underlying Gamma germ and its arithmetic data. Section~\ref{sec:introduction} begins instead
from the already known real divisor \(\mathcal P_1\) and develops the
associated arithmetic nodal geometry. Together they describe the same
function at three scales: discrete global organization, local complex
asymptotics, and real two-endpoint arithmetic geometry.

\section*{AI Declaration}

Extended conversations with OpenAI's ChatGPT (GPT-5.6 Sol), together with its Work Mode, played a substantial role in the exploratory development and organization of this work. The system assisted with symbolic and numerical experimentation, proof strategies, the formulation and testing of conjectures, the comparison and synthesis of intermediate results, and the drafting and refinement of mathematical arguments and exposition. In particular, these interactions contributed to the development of the discrete classification coordinates, the Gaussian-lattice normalization, the left-tail asymptotics and holomorphic-germ parametrization, the inverse-rigidity framework, and the arithmetic nodal geometry of the Goodspeed wave.

AI-assisted calculations, drafts, and proposed arguments were subsequently checked, revised, and incorporated only where the author was satisfied with their mathematical validity and consistency with the surrounding theory. The direction of the research, the interpretation of numerical experiments, the choice and revision of definitions and conjectures, the selection of results for inclusion, and the final form and correctness of the mathematical claims are the author's responsibility. The author has sought throughout to distinguish proved results from formal consequences, computational evidence, heuristic observations, and conjectural statements.

The author also acknowledges the extensive use of Wolfram Mathematica for symbolic and numerical experimentation, high-precision computation, and visualization throughout the development of the Goodspeed theory and in the preparation of the figures in this article.

\section{Classification and Gaussian coordinates}\label{sec:classif}

The common functions \(W\), \(G\), and \(S\), their domain
\(\Omega_G\), and the real arithmetic divisor
\[
Z(G)\cap\mathbb R=\mathcal P_1=\{1\}\cup\mathbb P
\]
were fixed in Section~\ref{sec:mainintro}. We now turn to the discrete organization of
the full zero set.

For those zeros for which the analytic classification data are
defined, the Goodspeed theory assigns a TUCKE state
\[
(\tau,\mu,c,k,\varepsilon),
\]
recording half-plane, family, quasi-index, location, and sheet
information. The purpose of this section is not to assume that every
zero already possesses such a state. Instead, we isolate the formal
admissible TUCKE set and prove that its apparently complicated
combinatorics admits a simple normalization.

The principal construction is a Gaussian lattice coordinate
\[
\widehat\xi_G=\widehat k+i\widehat c\in\mathbb Z[i].
\]
It separates the two principal Types and determines the family
invariant. The remaining finite half-plane/sheet information is encoded
by
\[
\lambda_5=2\varepsilon-\tau\pmod 5.
\]
We prove that
\[
(\tau,\mu,c,k,\varepsilon)
\longmapsto
(\lambda_5,\widehat\xi_G)
\]
is injective on the formal admissible set and describe the image
explicitly. The analytic assertion that this formal structure is
realized uniquely by the complete zero set is kept separate as the
Fundamental Classification Conjecture.

Figure~1 gives the complex zero geometry from which these discrete
coordinates arise. The normalization developed below replaces this
visually complicated configuration by the elementary lattice geometry
of Figure~\ref{fig:normalized-lattice}.

\begin{figure}[ht]
\centering
\includegraphics[width=0.85\textwidth]{zerosofG.pdf}
\caption{
The curve $|S(z)| = 1$ in green, the curve $\Re \left( S(z) \right) = 0$ in brown, Family (i) zeros in orange, Family (-i) zeros in purple, Family (1) zeros in red, and Family (-1) zeros in blue.
}
\label{fig:curveSG}
\end{figure}

\subsection{Analytic and discrete coordinates}\label{subsec:analytdisc}

Let
\[
Z(G):=\{z:G(z)=0\}
\]
on the natural domain of \(G\), and put
\[
\phi_\mu(z)
:=
z-\mu W(z)-\frac12.
\]

For \(x\in\mathbb R\), let
\[
[x] = \left\lceil x - \frac{1}{2} \right\rceil 
\]
denote the nearest integer to \(x\), with half-integer ties rounded
toward \(-\infty\), and $\lceil \cdot \rceil$ is the ceiling function. Thus
\[
[3.6] =4,
\qquad
[3.5] =3,
\qquad
[3.4] =3,
\qquad
[-2.5] =-3.
\]

For \(z=x+iy\in\mathbb C\), define the corresponding nearest-Gaussian-
integer map coordinatewise by
\[
[z]_{\mathbb Z[i]}
:=
[x] 
+i[y] .
\]

\begin{conjecture}[Invariant coincidence]
\label{conj:invariant-coincidence}
Let \(x_C\) be a relevant strict real minimum satisfying
\[
G'(x_C)=0,
\qquad
G''(x_C)>0,
\qquad
0<G(x_C)<\frac12,
\]
and let
\[
z_C^\pm
\]
be the associated conjugate pair on the generated Family \((-i)\)
normal branch. Then
\[
c(z_C^\pm)=[W(x_C)].
\]
\end{conjecture}

\begin{remark}[Status and role of invariant coincidence]
The two integers in Conjecture~\ref{conj:invariant-coincidence}
arise from different parts of the geometry.  The quasi-index
\(c(z_C^\pm)\) is defined from the complex endpoint of the generated
normal branch, whereas \([W(x_C)]\) is read directly from its real
generating minimum.

The conjectured identity is proved in substantial regimes, including
the generated positive branches and several negative Wilson-normal
and exactly certified subclasses.  What is not presently available is
a complete effective exhaustion of all relevant negative generating
minima.  We therefore retain the global identity as a conjecture.

No result on the formal Gaussian lattice in the present paper assumes
Conjecture~\ref{conj:invariant-coincidence}.  Its role here is to
motivate the real-shadow interpretation of the quasi-index \(c\);
the normalization and compression results below are statements about
the formal admissible TUCKE set.
\end{remark}

\begin{definition}[TUCKE coordinates]\label{def:TUCKE}
For a zero \(z\in Z(G)\) for which the classification data are defined, the extended Goodspeed coordinate is
\[
\Psi(z)
=
\bigl(
\tau(z),\mu(z),c(z),k(z),\varepsilon(z)
\bigr),
\]
where
\[
\tau(z):=\operatorname{sgn}\Im z
\]
is the half-plane invariant,
\[
\mu(z)\in\{i,-i,1,-1\}
\]
is the family invariant, and
\[
\varepsilon(z)
:=
\begin{cases}
0,&z\in\mathbb R,\\[1mm]
-iS(z),&z\notin\mathbb R
\end{cases}
\]
is the sheet invariant.

For a non-real zero,
\[
S(z)=\varepsilon(z)i,
\qquad
\varepsilon(z)\in\{\pm1\}.
\]

The Type~1 families are \(\mu=\pm i\).  Family~\((i)\) consists of
the real zeros, while Family~\((-i)\) consists of the non-real
Type~1 zeros.  For Type~1 zeros,
\[
k
=
\left[ \Re\phi_\mu(z) \right] ,
\qquad
c
=
\left[ \Re(\mu\phi_\mu(z)) \right] .
\]

For Type~2, let
\[
\rho(z):=\frac{|W(z)|^2}{|\Im z|^2}
\]
on the non-real part of $|S(z)|=1$. We call the curve
\[
\rho(z)=1,
\qquad\text{equivalently}\qquad
|W(z)|=|\Im z|,
\]
the \emph{great bounding curve}. The primary Type~2
anchors $m_c$ are the distinguished, indexed local
minima of $\rho$ on $|S(z)|=1$ in the band
\[
1\leq\rho(z)\leq4.
\]
These minima provide a geometric interpretation of
the quasi-index $c$. As the wave-like portions of
$|S(z)|=1$ develop into small, detached bounded
components, or \emph{drips}, the auxiliary curves
\[
\Im\phi_\mu(z)=0,
\qquad
\phi_\mu(z)=z-\mu W(z)-\frac12,
\qquad \mu\in\{1,-1\},
\]
suggest a mechanism by which quasi-indices are
inherited from the primary anchors. This geometric
picture motivates the indexing, but does not itself
give a complete pointwise assignment on disconnected
components.

\begin{figure}[ht]
\centering
\includegraphics[width=0.48\textwidth]{dripsoverzero1.pdf} \ \includegraphics[width=0.48\textwidth]{dripsoverzero2.pdf}
\caption{Proposed Type~2 quasi-index inheritance near the origin.
Left: The green curves represent $|S(z)|=1$, with black
and red points denoting zeros numerically assigned to the
Type~2 branches $(\mu,c)=(1,0)$ and $(-1,1)$, respectively.
The purple points are the distinguished constrained minima
$m_0$ and $m_1$ of
$\rho(z)=|W(z)|^2/|\Im z|^2$.
The solid and dotted orange curves represent the great
bounding curve $|W(z)|=|\Im z|$ and $|W(z)|=2|\Im z|$.
The dashed auxiliary curves are $\Im\phi_1(z)=0$ (grey)
and $\Im\phi_{-1}(z)=0$ (blue).
Right: An enlargement showing several small bounded
components of $|S(z)|=1$ above the real axis, each
containing a pair of zeros with the indicated numerical
Type~2 assignments.
The auxiliary curves suggest a mechanism by which
quasi-indices may be inherited across distinct connected
components of $|S(z)|=1$, although this inheritance
remains conjectural. 
The proximity of the zeros to the two auxiliary
curves motivates the Nearest Auxiliary Branch
Conjecture: secondary Type~2 zeros inherit
their family and quasi-index from the nearest
anchored connected component of
$\Im\phi_\mu(z)=0$, rather than from the
connected component of $|S(z)|=1$ on which
they lie.
}
\label{fig:drippingzero}
\end{figure}

\begin{figure}[ht]
\centering
\includegraphics[width=0.48\textwidth]{hundred.pdf} \ \includegraphics[width=0.48\textwidth]{thousand.pdf} \\
\includegraphics[width=0.48\textwidth]{tenthousand.pdf} \ \includegraphics[width=0.48\textwidth]{hundredthousand.pdf} 
\caption{
The dripping process from the connected components of $|S(z)| = 1$ with $c = 2, 3$ for $x = 10^2, 10^3, 10^4, 10^5$, $y \sim \frac{\pi^2}{\log(x)}$.  
}
\label{fig:dripping}
\end{figure}

\FloatBarrier

\begin{definition}[Analytic Type classification]
\label{def:analytic-types}
The original analytic classification of Goodspeed
zeros distinguishes two Types.

\begin{enumerate}
\item Every real zero of $G$ is Type~1, Family~$(i)$.
A non-real zero is assigned Type~1, Family~$(-i)$,
on branches for which that assignment is
established by the original local Wilson-normal
classification.

\item A non-real zero is assigned Type~2 when
it belongs to a zero sequence obtained by the
prescribed analytic continuation from a
distinguished constrained minimum $m_c$ of
$\rho$ on $|S|=1$. Its original quasi-index
is inherited from that minimum, and its Family
is $(1)$ or $(-1)$.
\end{enumerate}

These assignments apply on their established
analytic domains. No global exhaustion or
separation theorem for the complete non-real
zero set is assumed.
\end{definition}

\begin{remark}[Coordinate formulas and Type membership]
\label{rem:analytic-type-scope}
For a non-real zero with an established
Type~1 assignment, the Family~$(-i)$
coordinates are
\[
\boxed{
k=[\Re\phi_{-i}(z)],
\qquad
c=[\Im\phi_{-i}(z)].
}
\]
These formulas are not, however, a criterion
for Type~1 membership: they can be evaluated
at zeros of either Type.

Likewise, normal generation from a real
minimum, formal Type~2 admissibility, and
the existence of the phase index
$c_{\mathrm{ph}}$ do not individually
determine Type membership.

The formal admissible TUCKE set introduced
below is therefore distinguished from the
analytic classification of actual zeros.
Whether the latter provides a unique and
exhaustive classification of $Z(G)$ remains
part of the global realization problem.
\end{remark}

We therefore introduce the following explicit
phase-based index.

\begin{definition}[Phase-based quasi-index]
\label{def:type2-phase-index}
Let $z$ be a non-real point at which $W(z^\uparrow)
\ne0$, and put
\[
z^\uparrow:=\Re z+i|\Im z|.
\]
Let $A(z)$ be the analytic logarithm of
$\Gamma(z)$ in the upper half-plane,
normalized to be real on the positive real axis.
Define
\[
L_P(z):=
A(z)-\operatorname{Log}z+
\operatorname{Log}\left(1+\frac1{\Gamma(z)}\right),
\]
where $\operatorname{Log}$ denotes the
principal complex logarithm.

The phase-based index is
\[
c_{\mathrm{ph}}(z):=
\left\lfloor
2+\frac{\Im L_P(z^\uparrow)}{\pi}
\right\rfloor
-
\mathbf 1_{\{
\Re z<-11/2,\ [\Re z]\in2\mathbb Z
\}}.
\]
For a Type~2 zero, we propose to use
$c_{\mathrm{ph}}$ as its intrinsic quasi-index.
\end{definition}

The upper-half-plane representative $z^\uparrow$
ensures
\[
c_{\mathrm{ph}}(\overline z)=c_{\mathrm{ph}}(z).
\]
The correction term accounts for the parity
discrepancy of the uncorrected Wilson phase on
the canonical negative-pole Type~2 branches.

Numerical calculations reproduce a large collection of
Type~2 indices, including the small detached
components above the origin. On the sufficiently
negative canonical pole-capture family, agreement
with the established index follows analytically.
The proposed identification
\[
c(z)=c_{\mathrm{ph}}(z)
\]
for every Type~2 zero remains a global
phase-index coincidence conjecture. Under this
identification, the Type~2 Family is determined by
\[
\mu=(-1)^{c_{\mathrm{ph}}(z)}.
\]

Its location index \(k\) is the corresponding phase-continuation
index, normalized to agree with
\[
[\Re\phi_\mu(z)]
\]
whenever the half-integer straightening applies.

\begin{theorem}[Extended upper phase constancy]
\label{thm:upper-phase-constancy}
Put
\[
y_*:=\frac{\operatorname{arsinh}(1)}{\pi}.
\]
The phase-based quasi-index $c_{\mathrm{ph}}$ is
constant on every connected subset of either
\[
U_1=\{z\in\mathbb H:|S(z)|=1,\ \Im z\ge1\}
\]
or
\[
U_*=\{z\in\mathbb H:|S(z)|=1,\
\Re z\ge4,\ \Im z>y_*\}.
\]
\end{theorem}

\begin{proof}
Write $z=x+iy$. On $|S(z)|=1$,
\[
\sinh(\pi y)\le|\sin(\pi z)|
=|\sin(\pi W(z))|
\le\sinh(\pi|W(z)|),
\]
so $|W(z)|\ge y$.

If $W(z)$ is real, then
$\sinh(\pi y)\le1$, and hence $y\le y_*$.
Also, a crossing of the correction-logarithm cut
in $L_P$ requires $\Gamma(z)\in(-1,0)$.
Writing $\Gamma(z)+1=a\in(0,1)$ gives
\[
|W(z)|=\frac{a}{|z|}<\frac1{|z|},
\qquad y|z|<1.
\]

On $U_*$, the negative-pole correction vanishes and
\[
y|z|\ge4y>4y_*>1.
\]
Thus neither a Wilson real-axis crossing nor
a logarithmic branch-cut crossing is possible.

On $U_1$, Gamma recurrence and the integral
bound $|\Gamma(\sigma+iy)|\le\Gamma(\sigma)$
give $|\Gamma(z)|\le1$ when $x\le-2$.
Consequently,
\[
|W(z)|\le\frac2{|z|}
\le\frac2{\sqrt5}<1\le y,
\]
a contradiction. Hence $x>-2$, the negative-pole correction vanishes, and the preceding argument
again excludes both kinds of phase crossing.
Therefore $\Im L_P/\pi$ cannot cross an integer,
and $c_{\mathrm{ph}}$ is locally constant on
both sets. Connectedness proves the assertion.
\end{proof}

\begin{theorem}[Compact-component height bound]
\label{thm:compact-oval-height}
Let $C$ be a compact connected component of
\[
\{z\in\mathbb H:|S(z)|=1\}.
\]
Then $C$ intersects $\Im W(z)=0$. Consequently,
\[
\min_{z\in C}\Im z
\le\frac{\operatorname{arsinh}(1)}{\pi}
\approx0.28055.
\]
\end{theorem}

\begin{proof}
Suppose $\Im W$ has no zero on $C$.
It then has a constant strict sign on $C$.

Since $S$ is holomorphic in $\mathbb H$ and
nonzero on its unit level, $C$ is a compact
real-analytic level graph. Every vertex has
even degree, including at critical points of $S$.
Thus $C$ contains a Jordan cycle $J$.

Let $D$ be the bounded interior of $J$.
The harmonic maximum principle shows that
$\Im W$ retains its strict sign throughout $D$.
Therefore $W$ takes no integer value in $D$,
so $S$ is holomorphic and nonvanishing there.

The harmonic function $\log|S|$ vanishes on
$\partial D=J$, hence vanishes throughout $D$.
The open mapping theorem would then force
$S$ to be constant, a contradiction.

Thus some $z=x+iy\in C$ has $\Im W(z)=0$.
At that point,
\[
\sinh(\pi y)
\le|\sin(\pi z)|
=|\sin(\pi W(z))|
\le1,
\]
which gives the result.
\end{proof}

\begin{remark}
Theorem~\ref{thm:upper-phase-constancy}
explains the stability of the phase index on
higher Type~2 branches, whereas
Theorem~\ref{thm:compact-oval-height}
shows that every detached oval lying entirely
in the upper half-plane must reach the
low-height region. Neither result requires
global phase-index coincidence.
\end{remark}

\begin{theorem}[Uniform high-level regularity]
\label{thm:high-level-regularity}
At every point of $|S(z)|=1$ satisfying
$\Im z\ge7/4$, one has
\[
\Re z>4,\qquad
|W'(z)|>\frac32,\qquad
|S'(z)|>\frac75.
\]

In particular, the unit level $|S(z)|=1$
has no critical points in this region.
The simplicity of Goodspeed zeros holds
under the sharper height condition
$|\Im z|\ge61/50$, as shown below.
\end{theorem}

\begin{proof}
Write $z=x+iy$ and $W(z)=u+iv$. On $|S|=1$,
\[
\sin^2(\pi u)+\sinh^2(\pi v)
=\sin^2(\pi x)+\sinh^2(\pi y).
\]
For $y\ge7/4$ this implies
\[
|v|>\frac{87}{50}.
\]

If $x\le3$, Euler's integral and Gamma recurrence
give $|\Gamma(z)|\le2$, whereas
\[
|\Gamma(z)|=|zW(z)-1|
\ge y|v|-1>\frac{409}{200}>2.
\]
For $3\le x\le4$, convexity gives
$\Gamma(x)\le4x-10$, while
\[
|\Gamma(z)|\ge|z|y-1
>xy-1\ge\frac74x-1\ge4x-10.
\]
Both possibilities are excluded; hence $x>4$.

Put $F(z)=A(z)-\operatorname{Log}z$ and
$\psi=\Gamma'/\Gamma$. The digamma series gives
\[
\Re F'(z)
=\Re\left(\psi(z)-\frac1z\right)
>\frac{209}{200}.
\]
Here we use
\[
\Re\psi(z)\ge\psi(4)=\frac{11}{6}-\gamma,
\quad
\Re\frac1z\le\frac{64}{305},
\]
together with $\gamma<0.578$.
Also $|z|^{-1}<23/100$ and
$|z|^{-2}<53/1000$.

The identity
\[
W'=\left(W-\frac1z\right)F'-\frac1{z^2}
\]
therefore yields
\[
|W'|>
\left(\frac{87}{50}-\frac{23}{100}\right)
\frac{209}{200}-\frac{53}{1000}
=\frac{30499}{20000}>\frac32.
\]

Finally, the standard complex-cotangent bounds give
\[
|\cot(\pi W)|>0.99,
\qquad
|\cot(\pi z)|<1.01.
\]
Since
\[
\frac{S'}S
=\pi\bigl(W'\cot(\pi W)-\cot(\pi z)\bigr),
\]
we obtain
\[
|S'|>
\pi\left(\frac32(0.99)-1.01\right)
>\frac75.
\]
At a non-real zero of $G$, where $S=\pm i$,
\[
G'(z)=\frac{2}{\pi^2}
\sin^2(\pi z)\,S(z)S'(z)\ne0.
\]
\end{proof}

The high-level regularity estimates admit a
complementary refinement for small values of $G$.
This yields a uniform height bound for zeros
obtained from real local minima, independently
of their eventual Type or Family assignment.

\begin{lemma}[Small-value derivative barrier]
\label{lem:small-value-derivative}
Let
\[
h:=\frac{61}{50},
\qquad
a:=\frac{181}{50}.
\]
If $z=x+iy$ satisfies
\[
y\ge h,
\qquad
|G(z)|\le\frac{2}{\pi^2},
\]
then
\[
x>a,\qquad
|W'(z)|>\frac{21}{20},
\qquad
|G'(z)|>\frac{29}{2}.
\]
\end{lemma}

\begin{proof}
Write $W(z)=u+iv$ and put
$s=\sinh^2(\pi y)$. Since
\[
\pi^2G(z)
=\sin^2(\pi z)+\sin^2(\pi W(z)),
\]
the small-value hypothesis and the identity
\[
|\sin(\pi(\alpha+i\beta))|^2
=\sin^2(\pi\alpha)+\sinh^2(\pi\beta)
\]
give
\[
\sinh^2(\pi|v|)\ge s-3.
\]
The elementary estimates
\[
\sinh^2(\pi h)>530,
\qquad
\sinh^2(\pi h)
-\sinh^2\!\left(\pi(h-10^{-3})\right)>3
\]
therefore imply
\[
s>530,\qquad
|v|>y-10^{-3}\ge\frac{1219}{1000}.
\tag{N1}
\]

We first localize $z$ in the right half-plane.
For $\sigma>0$, Euler's Gamma product gives
\[
R_\sigma(y):=
\frac{|\Gamma(\sigma+iy)|}{\Gamma(\sigma)}
=
\prod_{n=0}^{\infty}
\left(1+\frac{y^2}{(\sigma+n)^2}\right)^{-1/2}.
\]
This ratio increases with $\sigma$ and
decreases with $y>0$. Set
$T_j(y)=|\Gamma(j+iy)|$.
The standard integer and half-integer Gamma
modulus identities yield, uniformly for $y\ge h$,
\[
\begin{aligned}
\frac{T_2(y)}{y^2}&<0.44,
&
\frac{R_{3/2}(y)}{y}&<0.46,\\
\frac{T_2(y)}{\sqrt{y^2+1/4}}&<0.50,
&
T_2(y)&<0.65,\\
T_3(y)&<1.51,
&
R_4(y)&<0.814.
\end{aligned}
\tag{N2}
\]
These bounds follow from
\[
|\Gamma(1+iy)|^2
=\frac{\pi y}{\sinh(\pi y)},
\qquad
\left|\Gamma\left(\frac12+iy\right)\right|^2
=\frac{\pi}{\cosh(\pi y)},
\]
by recurrence and finite rational Taylor bounds
for the hyperbolic functions. In particular,
they may be verified using
$157/50<\pi<22/7$.

On the other hand, $\Gamma(z)=zW(z)-1$
and (N1) imply
\[
|\Gamma(z)|
>
\frac{1219}{1000}\sqrt{x^2+h^2}-1.
\tag{N3}
\]
For $x\le0$, Gamma recurrence gives
$|\Gamma(z)|\le T_2(y)/y^2$.
For $0<x\le1/2$, $1/2<x\le1$,
$1<x\le2$, and $2<x\le3$,
the corresponding upper bounds are,
respectively,
\[
\frac{R_{3/2}(y)}y,\quad
\frac{T_2(y)}{\sqrt{y^2+1/4}},\quad
T_2(y),\quad T_3(y).
\]
Each contradicts (N3), using (N2).

For $3\le x\le a$, convexity of the
real Gamma function gives
\[
|\Gamma(x+iy)|
<0.814(4x-10),
\]
which again contradicts (N3).
Consequently $x>a$.

Put $F(z)=\operatorname{LogGamma}(z)
-\operatorname{Log}z$ and
$\psi=\Gamma'/\Gamma$.
The digamma series gives
\[
\Re\psi(x+iy)-\psi(x)
>\frac12\log\left(1+\frac{y^2}{x^2}\right),
\]
and
\[
\Im\psi(x+iy)>\arctan(y/x).
\]
Together with
$\psi'(t)\le t^{-1}+t^{-2}$ for $t>0$,
these imply, for $a<x\le4$,
\[
\Re F'(z)>0.917,
\qquad
\Im F'(z)>0.365.
\]
For $x\ge4$ one has
\[
\Re F'(z)>
\psi(4)-\frac4{16+h^2}>0.986.
\]
Thus throughout the localized region,
\[
|F'(z)|>\frac{493}{500}.
\]

The identity
\[
W'(z)=
\left(W(z)-\frac1z\right)F'(z)
-\frac1{z^2}
\]
and (N1) now give
\[
|W'(z)|
>
\left(
\frac{1219}{1000}
-\frac{h}{a^2+h^2}
\right)\frac{493}{500}
-\frac1{a^2+h^2}
>\frac{21}{20}.
\tag{N4}
\]

Finally,
\[
G'(z)=
\frac{\sin(2\pi z)+
W'(z)\sin(2\pi W(z))}{\pi}.
\]
Using
\[
|\sin(2\pi W)|\ge\sinh(2\pi|v|),
\qquad
|\sin(2\pi z)|\le\cosh(2\pi y),
\]
together with (N1), (N4), and $s>530$,
we obtain
\[
\begin{aligned}
|G'(z)|
&\ge
\frac{|W'(z)|\sinh(2\pi|v|)
-\cosh(2\pi y)}{\pi}\\
&>
\frac{2(21/20)(s-3)-(2s+1)}{\pi}\\
&=
\frac{s/10-73/10}{\pi}
>\frac{29}{2}.
\end{aligned}
\]
This proves the lemma.
\end{proof}

\begin{theorem}[Uniform height of real-minimum
normal endpoints]
\label{thm:normal-endpoint-height}
Let $x_C$ be a strict nondegenerate real
local minimum of $G$, with
\[
g_C:=G(x_C)>0.
\]
Suppose that a complete upper normal branch
$z_C(t)$ exists, satisfying
\[
\begin{gathered}
z_C(0)=x_C,\qquad
\Im z_C(t)>0\quad(t>0),\\
G(z_C(t))=g_C-t^2,
\qquad 0\le t\le\sqrt{g_C},
\end{gathered}
\]
and remaining in the holomorphic domain of $G$.
Let $z_C=z_C(\sqrt{g_C})$ be its terminal zero.

Then
\[
\Im z_C<
H_0:=
\frac{61}{50}+\frac4{29\pi^2}
=1.2339753356748\ldots<\frac54.
\]
The conjugate endpoint satisfies the same
absolute height bound.

In particular, no zero obtained through a
complete real-minimum normal branch can lie
in $|\Im z|\ge5/4$.
\end{theorem}

\begin{proof}
For every real $x$ in the domain of $G$,
\[
0\le G(x)\le\frac2{\pi^2},
\]
and hence $g_C\le2/\pi^2$.

Reverse the normal branch, parametrizing it
by the value of $G$:
\[
\zeta(s):=
z_C\!\left(\sqrt{g_C-s}\right),
\qquad 0\le s\le g_C.
\]
Thus
\[
G(\zeta(s))=s,\qquad
\zeta(0)=z_C,\qquad
\zeta(g_C)=x_C.
\]

Put $h=61/50$. The conclusion is immediate
if $\Im z_C\le h$.
Otherwise, let $s_0\in(0,g_C)$ be the first
parameter at which
\[
\Im\zeta(s_0)=h.
\]
On $0\le s\le s_0$ we have
\[
|G(\zeta(s))|\le g_C\le\frac2{\pi^2},
\qquad
\Im\zeta(s)\ge h.
\]
Lemma~\ref{lem:small-value-derivative}
therefore implies $|G'(\zeta(s))|>29/2$.
The inverse branch is regular on this interval,
and differentiation gives
\[
\zeta'(s)=\frac1{G'(\zeta(s))},
\qquad
|\zeta'(s)|<\frac2{29}.
\]
Consequently,
\[
\begin{aligned}
\Im z_C-h
&\le |z_C-\zeta(s_0)|\\
&\le\int_0^{s_0}|\zeta'(s)|\,ds\\
&<\frac{2s_0}{29}
<\frac{2g_C}{29}
\le\frac4{29\pi^2}.
\end{aligned}
\]
This proves the asserted bound.
The lower-half-plane case follows by conjugation.
\end{proof}

\begin{corollary}[Simplicity of high Goodspeed zeros]
\label{cor:high-zero-simplicity}
Every zero $z$ of $G$ satisfying
\[
|\Im z|\ge\frac{61}{50}
\]
is simple and obeys
\[
\Re z>\frac{181}{50},
\qquad
|G'(z)|>\frac{29}{2}.
\]
At every such non-real zero one also has
$S'(z)\ne0$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:small-value-derivative}
with $G(z)=0$, using conjugation when
$\Im z<0$.

Since $S(z)=\pm i$ at a non-real Goodspeed
zero,
\[
G'(z)=
\frac{2}{\pi^2}\sin^2(\pi z)\,S(z)S'(z).
\]
The factor multiplying $S'(z)$ is nonzero.
Hence $S'(z)\ne0$.
\end{proof}

\begin{remark}[Normal generation and Type classification]
\label{rem:normal-height-type-scope}
Theorem~\ref{thm:normal-endpoint-height}
applies to every complete real-minimum normal
endpoint, independently of its Type or Family
label. In particular, it applies to the
generated Family~$(-i)$ zeros, but also to
any Type~2 zeros obtained by the same
normal-generation mechanism.

The conclusion does not establish that all
zeros with $|\Im z|\ge5/4$ are Type~2.
That stronger assertion would require,
in addition, an exhaustion result excluding
ungenerated Type~1 zeros and assigning the
remaining high zeros to the original Type~2
continuation sequences.

Thus the height bound is unconditional for
the generated subclass, whereas global
high-altitude Type~2 classification remains
a separate problem.
\end{remark}

\begin{theorem}[Compact high phase components]
\label{thm:compact-high-phase-components}
For $q\in\mathbb Z$ and $Y\ge1$, let
\[
E_{q,Y}:=
\{z\in\mathbb H:|S(z)|=1,\
\Im z\ge Y,\ c_{\mathrm{ph}}(z)=q\}.
\]
Every $E_{q,Y}$ is a compact finite real-analytic
graph without cycles. Each of its nontrivial
connected components meets $\Im z=Y$.

If $Y\ge7/4$, every nontrivial component is a
regular embedded arc with both endpoints on
$\Im z=Y$. Isolated boundary tangencies may
also occur.
\end{theorem}

\begin{proof}
On the upper unit level with $y\ge1$,
Theorem~\ref{thm:upper-phase-constancy}
gives $x>-2$ and constancy of $c_{\mathrm{ph}}$
on connected subsets.

Put $q_+=\max(q,0)$ and
$\kappa=7/6-\gamma>0$. For $x>3$, integrating
the logarithmic derivative of $\Gamma(z)/z$
vertically gives
\[
\Im F(x+iy)
=\int_0^y
\Re\left(\psi(x+it)-\frac1{x+it}\right)\,dt
>\kappa y
\]
and
\[
\Im F(x+iy)>y(\log x-2/3).
\]
Since $c_{\mathrm{ph}}=q$, the phase-sector
inequality and the principal correction
logarithm imply $\Im F<q\pi$.

If $x\le3$, Theorem~\ref{thm:high-level-regularity}
excludes $y\ge7/4$ on the unit level. Consequently every $z=x+iy\in E_{q,Y}$
satisfies
\[
-2<x\le
\max\left\{3,\exp\left(
\frac{q_+\pi}{Y}+\frac23\right)\right\},
\]
and
\[
Y\le y\le
\max\left\{\frac74,\frac{q_+\pi}{\kappa}\right\}.
\]
The set is closed by phase constancy and is
therefore compact.

The local analytic structure of a unit level
gives a finite graph on this compact set.
A Jordan cycle in it would lie entirely above
$y_*$, contradicting the maximum-principle
argument of
Theorem~\ref{thm:compact-oval-height}.
Thus the graph is a forest.

Interior vertices have even degree, so every
nontrivial tree has boundary leaves on $y=Y$.
When $Y\ge7/4$,
Theorem~\ref{thm:high-level-regularity}
excludes interior critical vertices. Each
nontrivial tree is therefore a regular arc.
\end{proof}

\begin{theorem}[Canonical logarithmic location coordinate]
\label{thm:canonical-high-location}
Let $\mu\in\{1,-1\}$ and define
\[
\mathcal H_\mu=
\{z\in\mathbb H:\mu\Im W(z)>0\}.
\]
On this domain put
\[
D_\mu(z):=
\frac{
\operatorname{Log}(1-e^{2\pi i\mu W(z)})
-\operatorname{Log}(1-e^{2\pi iz})
}{i\pi}
\]
and
\[
B_\mu(z):=\phi_\mu(z)+D_\mu(z).
\]
Then $B_\mu$ is holomorphic on $\mathcal H_\mu$,
and
\[
S(z)=\mu i\,e^{i\pi B_\mu(z)}.
\]
Consequently, $B_\mu$ is real on
$|S(z)|=1\cap\mathcal H_\mu$, and every
Goodspeed zero there has an exact integer
location coordinate
\[
k_{\mathrm{an}}(z):=B_\mu(z)\in\mathbb Z,
\]
satisfying
\[
\varepsilon(z)=\mu(-1)^{k_{\mathrm{an}}(z)}.
\]

If $\Im z\ge7/4$, choose
$\mu=\operatorname{sgn}\Im W(z)$. Then
\[
k_{\mathrm{an}}(z)
=[\Re\phi_\mu(z)],
\qquad
\mu=(-1)^{c_{\mathrm{ph}}(z)}.
\]
In particular, no half-integer rounding tie occurs.
\end{theorem}

\begin{proof}
On $\mathcal H_\mu$, both
$e^{2\pi i\mu W(z)}$ and $e^{2\pi iz}$ have
modulus less than one. Thus the principal
logarithms in $D_\mu$ are analytic.

For $\Im a>0$,
\[
\sin(\pi a)=\frac{i}{2}e^{-i\pi a}
(1-e^{2\pi ia}).
\]
Applying this to $\mu W(z)$ and $z$, and using
$\sin(\pi W)=\mu\sin(\pi\mu W)$, gives
\[
S(z)=\mu i\,e^{i\pi B_\mu(z)}.
\]
Therefore
\[
|S(z)|=e^{-\pi\Im B_\mu(z)}.
\]
On the unit level $B_\mu$ is real, and at a
Goodspeed zero $S=\varepsilon i$, forcing
$B_\mu\in\mathbb Z$ and
$\varepsilon=\mu(-1)^{B_\mu}$.

For $\Im z\ge7/4$, the preceding regularity
theorem gives $|\Im W|>87/50$. Hence
\[
|D_\mu(z)|
\le\frac{
-\log(1-e^{-2\pi\Im z})
-\log(1-e^{-2\pi|\Im W(z)|})
}{\pi}
<\frac1{1000}.
\]
Since $B_\mu$ is an integer at a zero,
its real part is strictly within $1/1000$
of $\Re\phi_\mu$. This proves the rounding
identity.

Finally, the negative-pole correction in
$c_{\mathrm{ph}}$ vanishes in this region.
Its logarithmic phase parity gives
\[
(-1)^{c_{\mathrm{ph}}(z)}
=\operatorname{sgn}\Im W(z)=\mu.
\]
\end{proof}

\begin{theorem}[Intrinsic coordinates above height $61/50$]
\label{thm:strong-high-zero-coordinates}
Let $z$ be a non-real zero of $G$ with
\[
|\Im z|\ge \frac{61}{50}.
\]
Put
\[
z^\uparrow=\Re z+i|\Im z|,
\qquad
q=c_{\mathrm{ph}}(z),
\qquad
\mu=(-1)^q.
\]
Then
\[
q\ge2,\qquad
\mu=\operatorname{sgn}\Im W(z^\uparrow),
\]
and
\[
k_{\mathrm{an}}:=B_\mu(z^\uparrow)\in\mathbb Z.
\]
Moreover,
\[
\left|\phi_\mu(z^\uparrow)-k_{\mathrm{an}}\right|
<\frac1{3000},
\qquad
k_{\mathrm{an}}
=[\Re\phi_\mu(z^\uparrow)].
\]
There are no rounding ties, and
\[
\varepsilon(z)
=\tau(z)\mu(-1)^{k_{\mathrm{an}}}.
\]
Every such zero is simple. If $q\ge3$, its intrinsic
coordinates also satisfy the formal Type~2 location
and sheet admissibility rules.

No assertion about membership in the original
Type~2 class is required or implied.
\end{theorem}

\begin{proof}
By conjugation it suffices first to consider
$z=x+iy$ with $y\ge61/50$.

Lemma~\ref{lem:small-value-derivative}, applied
with $G(z)=0$, gives
\[
x>\frac{181}{50},\qquad
|\Im W(z)|>y-\frac1{1000}
\ge\frac{1219}{1000},
\qquad
|G'(z)|>\frac{29}{2}.
\]
The negative-pole correction in $c_{\mathrm{ph}}$
therefore vanishes.

On $|S|=1$ we have $|W(z)|\ge y$, and hence
\[
|\Gamma(z)|=|zW(z)-1|
\ge |z|y-1>2.
\]
Writing $F=\operatorname{LogGamma}-\operatorname{Log}z$,
the digamma-series estimate gives
\[
\Im F(z)>
\left(\frac76-\gamma\right)y>\frac y2.
\]
Since $|1/\Gamma(z)|<1/2$,
\[
\left|
\Im\operatorname{Log}
\left(1+\frac1{\Gamma(z)}\right)
\right|<\frac{\pi}{6}.
\]
Consequently
\[
\Im L_P(z)>
\frac{61}{100}-\frac{\pi}{6}>0,
\]
and therefore $q\ge2$.

As $W(z)=\exp L_P(z)$ and $\Im W(z)\ne0$,
the phase-sector parity gives
\[
(-1)^q=\operatorname{sgn}\Im W(z).
\]
Thus $z$ belongs to the domain of $B_\mu$.
Theorem~\ref{thm:canonical-high-location}
gives
\[
S(z)=\mu i\,e^{i\pi B_\mu(z)}.
\]
Since $S(z)=\varepsilon(z)i$, it follows that
\[
B_\mu(z)=k_{\mathrm{an}}\in\mathbb Z,
\qquad
\varepsilon(z)=\mu(-1)^{k_{\mathrm{an}}}.
\]

Both exponential arguments in $D_\mu$ have
modulus less than
\[
e^{-2\pi(1219/1000)}<\frac1{2000}.
\]
Using $|\operatorname{Log}(1-w)|
\le |w|/(1-|w|)$ for $|w|<1$, we obtain
\[
|D_\mu(z)|
<
\frac{2}{1999\pi}
<\frac1{3000}.
\]
Since $B_\mu=\phi_\mu+D_\mu$, this proves
\[
|\phi_\mu(z)-k_{\mathrm{an}}|<\frac1{3000}.
\]
The nearest-integer identity follows, with
a strict margin excluding ties.

Simplicity follows from
Corollary~\ref{cor:high-zero-simplicity}.
The lower-half-plane statements follow by
complex conjugation and the definition of
$z^\uparrow$, introducing the factor $\tau$
in the sheet law.

Finally, when $q\ge3$, the formal Type~2
location set is $K_q=\mathbb Z$, so the stated
intrinsic coordinates satisfy its location
and sheet conditions.
\end{proof}

\begin{corollary}[High phase ordering and sheet alternation]
\label{cor:high-phase-ordering}
On every nontrivial component of $E_{q,Y}$
with $Y\ge7/4$, the appropriate function
$B_\mu$ is a strictly monotone real coordinate.
The Goodspeed zeros on the component occur
exactly at its integer values, are simple,
and have alternating sheet signs.

If $q\ge3$, the resulting intrinsic data
satisfy the formal Type~2 location and sheet
admissibility rules.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:high-level-regularity}
gives $S'\ne0$, and
\[
\frac{S'}S=i\pi B_\mu'.
\]
Thus $B_\mu$ has nonvanishing derivative
along a regular unit-level arc, and is strictly
monotone there. The remaining assertions
follow from
\[
S=\mu i\,e^{i\pi B_\mu}
\]
and the simplicity theorem.

For $q\ge3$, the formal location set is
$K_q=\mathbb Z$, and
$\mu=(-1)^q$, so the resulting integers obey
the formal Type~2 rules.
\end{proof}

\begin{remark}[Scope of the analytic phase coordinates]
\label{rem:high-phase-scope}
The preceding results give an intrinsic analytic
phase index and an exact integer location coordinate
on the higher unit-level geometry. They establish
uniform regularity, finite high-component topology,
and the sheet alternation law independently of the
global classification conjecture.

The exceptional low-height components may connect
different phase sectors, while compact upper
components necessarily descend below $y_*$.

The analytic coordinates do not, by themselves,
prove that every high Goodspeed zero belongs to
the originally designated Type~2 family, nor do
they establish global coincidence between
$c_{\mathrm{ph}}$ and the distinguished-minimum
index $c$. Those identification and realization
questions remain separate.
\end{remark}

The phase index also admits a geometric
interpretation on the canonical negative-pole
Type~2 family. Importantly, the associated
components can be selected without using
the distinguished minima to define their
indices.

\begin{definition}[GBC-seeded components]
\label{def:gbc-seeded-component}
Let
\[
\mathcal U=\{z:|S(z)|=1\},
\]
with removable values of $S$ filled in and
its genuine poles excluded. For $R>1$, put
\[
E_R=
\left\{
z\in\mathcal U:
\Im z>0,\quad 1<\rho(z)\le R
\right\}.
\]
A full connected component of $\mathcal U$
meeting $E_R$ is called an
$R$-GBC-seeded component.

For a positive integer $n$, put
\[
\Sigma_n^+
=
\left\{
z=x+iy:
|x+n|\le\frac12,\quad y>0
\right\}.
\]

For negative quasi-indices, we use the
following stripwise normalization.
Whenever the constrained minimum exists
uniquely, define
\[
m_{-n}:=
\operatorname*{arg\,min}_{
\substack{z\in\Sigma_n^+\\ |S(z)|=1}}
\rho(z).
\]
Its quasi-index is $c=-n$, equivalently
$c=[\Re m_{-n}]$ in the eventual pole regime.
Zeros obtained by analytic continuation
from $m_{-n}$ along its regular unit-level
branch are assigned Type~2, as in
Definition~\ref{def:analytic-types}.

Existence and uniqueness of these anchors
will be established below for all
sufficiently large $n$.

This terminology describes a geometric
class; it does not define Type~2 membership
globally.
\end{definition}

\begin{theorem}[Eventual GBC selection of canonical
Type~2 pole components]
\label{thm:gbc-negative-pole-selection}
Fix $R>1$. For every sufficiently large
integer $n$, exactly one full connected
component of $\mathcal U$ meets
\[
E_R\cap\Sigma_n^+.
\]
It is the canonical regular Jordan component
$C_n$ enclosing the pole $-n$.

The component has a real-analytic
parametrization
\[
z=-n+\frac{r_n(\theta)e^{i\theta}}{n},
\qquad
r_n(\theta)=1+O(n^{-2}),
\]
uniformly with every fixed number of
derivatives.

The winding degree of $S$ on $C_n$ is $-1$.
The component contains exactly two Goodspeed
zeros, one in each open half-plane, which are
complex conjugates. The upper zero satisfies
\[
S(z)=(-1)^n i.
\]

The upper half of $C_n$ has exactly one
nondegenerate constrained minimum of $\rho$,
and its minimum value tends to $1$.

Its upper minimum is the unique global
constrained minimum of $\rho$ on
$\Sigma_n^+\cap\mathcal U$.

Consequently, this component is the
canonical negative-pole Type~2 component
under the stripwise normalization of
Definition~\ref{def:gbc-seeded-component}. Its two Goodspeed zeros
are Type~2, with quasi-index $c=-n$.

In particular, for every fixed $R>1$,
the eventual selected components are
independent of $R$.
\end{theorem}

\begin{proof}
Write
\[
z=-n+\frac wn.
\]
On every fixed annulus
$0<a\le|w|\le b$, Gamma recurrence gives
\[
\Gamma\left(-n+\frac wn\right)
=O((n-1)!^{-1})
\]
and, uniformly with fixed-order derivatives,
\[
W\left(-n+\frac wn\right)
=-\frac1n+O(n^{-3}).
\]
Consequently,
\[
S\left(-n+\frac wn\right)
=\frac{(-1)^{n+1}}{w}
+O(n^{-2})+O((n-1)!^{-1}).
\tag{G1}
\]

The radial derivative of the limiting
level equation
\[
|w|^{-2}-1=0
\]
is strictly negative near $|w|=1$.
The implicit-function theorem therefore
gives a unique regular radial unit graph
\[
w=r_n(\theta)e^{i\theta},
\qquad
r_n=1+O(n^{-2}).
\]
Local radial uniqueness and compactness
show that its image is a full component
$C_n$ of $\mathcal U$.

By (G1), uniformly with the first angular
derivative along $C_n$,
\[
\frac{d}{d\theta}
\arg S\left(
-n+\frac{r_n(\theta)e^{i\theta}}{n}
\right)
=-1+O(n^{-2})<0.
\]
Thus $S$ maps $C_n$ bijectively onto
the unit circle, with winding degree $-1$.
In particular, each of the values $i$ and
$-i$ is attained exactly once. Complex conjugation identifies the two
sheet zeros, and evaluation near the
upper point $w=i$ gives the stated sheet.

On the upper arc, write
\[
\rho(\theta)
=A_n(\theta)\csc^2\theta,
\qquad
A_n(\theta)=1+O(n^{-2})
\]
in $C^2[0,\pi]$. Hence
\[
\frac{d^2}{d\theta^2}\log\rho(\theta)
=
2\csc^2\theta+O(n^{-2})>0.
\]
The first derivative tends to opposite
infinities at the two endpoints.
There is therefore one nondegenerate
minimum, and its value tends to $1$.

It remains to show that no other
component in the same pole strip can
meet the bounded-$\rho$ seed band.

Suppose that
\[
z=-n+u\in\Sigma_n^+,\qquad
|S(z)|=1,\qquad \rho(z)\le R.
\]
If $|u|\ge1/(2n)$, Gamma recurrence,
Euler's integral estimate, and
$|u-j|\ge j-1/2$ for $j\ge1$ give
\[
|\Gamma(-n+u)|
\le
\frac{2nC}{\displaystyle\prod_{j=1}^{n}(j-1/2)}
=o(n^{-A})
\]
for every fixed $A>0$.

Thus
\[
W(z)=\frac1z+o(n^{-A}).
\]
The unit-level bound $|W(z)|\ge\Im z$
implies $\Im z=O(n^{-1})$.
The equality
\[
|\sin(\pi z)|=|\sin(\pi W(z))|
\]
then implies
\[
|\Re u|=O(n^{-1}),
\qquad
|nu|=1+O(n^{-1}).
\]
Such points lie on the unique annular
unit component already constructed.

Now suppose $|u|<1/(2n)$.
If $nu$ stays away from zero along a
subsequence, (G1) implies
\[
|S(z)|>1
\]
for all sufficiently large $n$.
It remains to exclude $nu\longrightarrow0$.

The seed-band inequality gives
\[
|W(z)|\le\sqrt R\,\Im z
\le\sqrt R\,|u|,
\]
so that
\[
\Gamma(z)=zW(z)-1=-1+o(1).
\]
The simple-pole expansion
\[
\Gamma(-n+u)
=
\frac{(-1)^n}{n!\,u}(1+o(1))
\]
forces
\[
u=\frac{(-1)^{n+1}}{n!}(1+o(1)).
\]
On this smaller scale, $W$ has a unique
nearby simple real zero $\xi_n$, with
\[
|W'(\xi_n)|=\frac{n!}{n}(1+o(1)).
\]
The same local expansion, uniformly on
the segment joining $\xi_n$ to $z$,
gives
\[
|W(z)|
\ge(1+o(1))\frac{n!}{n}|z-\xi_n|
\ge(1+o(1))\frac{n!}{n}\Im z.
\]
This contradicts
$|W(z)|\le\sqrt R\,\Im z$.

Thus every seeded unit-level point in
$\Sigma_n^+$ belongs to $C_n$. Since
\[
\Re W(z)=-\frac1n+O(n^{-3})\ne0
\qquad(z\in C_n),
\]
we have
\[
|\sin(\pi W(z))|
<\sinh(\pi|W(z)|).
\]
On $|S(z)|=1$, this implies
\[
\sinh(\pi\Im z)
\le|\sin(\pi z)|
=|\sin(\pi W(z))|
<\sinh(\pi|W(z)|),
\]
and hence $\rho(z)>1$ on $C_n^+$.
Since the minimum of $\rho$ on $C_n^+$
tends to $1$, the component meets $E_R$
for every fixed $R>1$ and all sufficiently
large $n$.

We now identify the distinguished minimizer
without appealing to any prior Type~2
classification.

Let $m_n$ be the unique minimum of $\rho$
on $C_n^+=C_n\cap\{\Im z>0\}$,
whose existence and nondegeneracy were
proved above. Since
\[
\rho(m_n)\longrightarrow1,
\]
we have $\rho(m_n)<2$ for all sufficiently
large $n$.

The stripwise exclusion just established,
applied with $R=2$, shows that every
\[
z\in\Sigma_n^+\cap\mathcal U,
\qquad \rho(z)\le2,
\]
belongs to $C_n$.

If $\rho(z)>2$, then
$\rho(z)>\rho(m_n)$. Otherwise $z$ belongs
to $C_n^+$, where $m_n$ is the unique
minimum. Consequently,
\[
\boxed{
m_n=
\operatorname*{arg\,min}_{
\substack{z\in\Sigma_n^+\\ |S(z)|=1}}
\rho(z)
}
\]
and this global constrained minimum is
unique.

Moreover, the parametrization of $C_n$
gives
\[
[\Re m_n]=-n.
\]
Thus $m_n=m_{-n}$ under the negative-strip
normalization of Definition~\ref{def:gbc-seeded-component}.

Finally, $C_n$ is a regular Jordan curve,
and the restriction
\[
S|_{C_n}:C_n\longrightarrow\mathbb S^1
\]
has strictly monotone lifted argument and
degree $-1$, as proved above.
Continuation from $m_{-n}$ along this
regular unit-level curve therefore reaches
each of the sheet values $i$ and $-i$
exactly once.

These are precisely the two Goodspeed
zeros on $C_n$. By the analytic Type~2
assignment of Definition~\ref{def:analytic-types}, they belong
to the distinguished Type~2 continuation
from $m_{-n}$ and inherit the quasi-index
$c=-n$.
\end{proof}

\begin{theorem}[Independent pole orientation and
phase-index coincidence]
\label{thm:gbc-pole-orientation}
Let $C_n$ be the canonical components
of Theorem~\ref{thm:gbc-negative-pole-selection}.
For all sufficiently large $n$, define
\[
\mu_n=(-1)^n,
\qquad
a_n=\frac1{\sqrt{n\,n!}},
\]
and
\[
\mathcal A_\mu
=
\left\{
z=x+iy:
y>0,\quad
\Im\phi_\mu(z)=0
\right\},
\qquad \mu=\pm1.
\]

Within
\[
0<|z+n|\le\frac1{2n},
\qquad \Im z>0,
\]
the set $\mathcal A_{-\mu_n}$ is empty,
whereas $\mathcal A_{\mu_n}$ is a unique
regular upper radial arc of the form
\[
z=-n+
a_n r_n^{\mathrm A}(\theta)e^{i\theta},
\qquad
0<\theta<\pi,
\qquad
r_n^{\mathrm A}=1+O(n^{-2}).
\]

Thus the enclosed pole determines the
independent geometric orientation
\[
\mu_{\mathrm{geo}}(C_n)
:=-\operatorname{sgn}
\operatorname{Res}_{z=-n}W(z)
=(-1)^n.
\]

Moreover, on the entire open upper arc
$C_n^+=C_n\cap\{\Im z>0\}$,
\[
c_{\mathrm{ph}}(z)=-n.
\]
Consequently,
\[
\mu_{\mathrm{geo}}(C_n)
=(-1)^{c_{\mathrm{ph}}(z)}
\qquad(z\in C_n^+).
\]

The conjugate zero has the same phase
index by the upper-representative convention.
\end{theorem}

\begin{proof}
Gamma recurrence gives
\[
\operatorname{Res}_{z=-n}W(z)
=\frac{(-1)^{n+1}}{n\,n!}
=-\mu_n a_n^2.
\]
Writing $u=z+n$, subtract the principal
part to obtain
\[
W(-n+u)
=-\frac{\mu_n a_n^2}{u}+V_n(u),
\]
where $V_n$ is analytic and real-symmetric,
and
\[
\sup_{|u|\le1/(2n)}|V_n'(u)|=O(n^{-2}).
\]
For $u=re^{i\theta}$ in the upper half-plane,
real symmetry yields
\[
\frac{\Im W(-n+u)}{\Im u}
=
\frac{\mu_n a_n^2}{r^2}+O(n^{-2}).
\]
The equation $\Im\phi_\mu=0$ is
\[
\frac{\Im W}{\Im u}=\mu.
\]
The opposite orientation is therefore
impossible. For $\mu=\mu_n$, the radial
equation has exactly one regular solution,
with $r=a_n(1+O(n^{-2}))$.
This proves the auxiliary-arc assertion
and independently determines
$\mu_{\mathrm{geo}}$.

We next calculate the normalized phase.
For every fixed $0<a<b$, put
\[
u=z+n,\qquad
\frac an\le|u|\le\frac bn,\quad \Im u>0.
\]
The Gamma recurrence and the prescribed
upper-half-plane logarithm imply, for all
sufficiently large $n$,
\[
L_P(z)
=
\operatorname{Log}(1+\Gamma(z))
-\operatorname{Log}z
-2\pi i\left\lceil\frac n2\right\rceil.
\]
In particular,
\[
\Im L_P(z)
=
-\left(2\left\lceil\frac n2\right\rceil+1\right)
\pi+\delta_n(z),
\]
where
\[
\delta_n(z)
=
\frac{\Im z}{n}
\left(
1+O_{a,b}(n^{-2})
+O_{a,b}(n^3/n!)
\right)>0
\]
and $\delta_n(z)<\pi$ eventually.

Hence
\[
\left\lfloor
2+\frac{\Im L_P(z)}{\pi}
\right\rfloor
=
1-2\left\lceil\frac n2\right\rceil.
\]
As $[\Re z]=-n$ eventually, the
negative-pole correction in
Definition~\ref{def:type2-phase-index}
is $1$ for even $n$ and $0$ for odd $n$.
In either case,
\[
c_{\mathrm{ph}}(z)=-n.
\]
The canonical upper arc $C_n^+$ lies
in such a fixed pole annulus by
Theorem~\ref{thm:gbc-negative-pole-selection}.
This proves the phase assertion.

Finally,
\[
\mu_{\mathrm{geo}}(C_n)
=(-1)^n=(-1)^{-n}
=(-1)^{c_{\mathrm{ph}}(z)},
\]
as required.
\end{proof}

\begin{remark}[Different scales of the two geometries]
\label{rem:gbc-auxiliary-scale}
The canonical unit oval has scale
$|z+n|\asymp n^{-1}$, whereas its
independently oriented auxiliary arc
has scale
\[
|z+n|\asymp(n\,n!)^{-1/2}.
\]
These are not the same curve, and the
inner auxiliary arc is not contained
in $|S|=1$.

Their association is supplied by the
uniquely enclosed pole and its residue,
rather than by a literal continuation
within the unit level.

The theorem is eventual and does not
establish a global Type~2 selector.
\end{remark}

\begin{theorem}[Detached unit ovals beyond every
fixed GBC seed band]
\label{thm:detached-oval-seed-obstruction}
For every sufficiently large positive integer
$N$, there exists a full compact regular
Jordan component $C_N^+$ of
\[
\{z:\Im z>0,\ |S(z)|=1\},
\]
lying near the upper local inverse of $W=-N$.

Uniformly for $z\in C_N^+$,
\[
\Im z=N^{-1/2}(1+O(N^{-1})),
\qquad
\rho(z)=N^3(1+O(N^{-1})).
\]
The component contains exactly two
Goodspeed zeros, both in the upper
half-plane, with opposite sheet signs.

Consequently, for every fixed $R>1$,
all sufficiently large $C_N^+$ are
disjoint from the GBC seed band $E_R$.

In particular, full-component selection
using a fixed band $1<\rho\le R$
cannot reach all compact upper
unit-level components.
\end{theorem}

\begin{proof}
The function
\[
H(z):=z^2W(z)=\Gamma(1+z)+z
\]
extends holomorphically across $z=0$
and satisfies $H(0)=1$.

Choose the holomorphic square root of
$H$ that equals $1$ at the origin.
Then
\[
Q(z):=\frac{z}{\sqrt{H(z)}}
\]
has $Q(0)=0$ and $Q'(0)=1$, so it
has a local holomorphic inverse $\chi$.

By construction,
\[
W(\chi(q))=q^{-2}.
\]

For $t$ in a fixed disc, define
\[
z_N(t)=
\chi\left(
iN^{-1/2}
\left(1-\frac{t}{N^{3/2}}\right)^{-1/2}
\right).
\]
For large $N$ this is a univalent
holomorphic coordinate, and
\[
W(z_N(t))=-N+\frac{t}{\sqrt N}
\]
holds exactly.

Expansion of the inverse germ gives
\[
z_N(0)=iN^{-1/2}+O(N^{-1})
\]
with real part $O(N^{-1})$, and
\[
z_N(t)-z_N(0)
=\frac{it}{2N^2}+O(N^{-5/2})
\]
uniformly for bounded $t$.

Consequently,
\[
S(z_N(t))
=(-1)^{N+1}it+O(N^{-1/2}),
\tag{G2}
\]
uniformly and holomorphically on
every fixed $t$-disc.

On $|t|=2$, equation (G2) gives
$|S(z_N(t))|>1$ for sufficiently
large $N$. Furthermore, for every
$|s|\le1$, Rouch\'e's theorem,
applied to $S(z_N(t))-s$, gives
exactly one simple root in $|t|<2$.

The inverse images of the unit circle
under the resulting analytic inverse
therefore form a regular Jordan curve.
Its image under $z_N$ is a full
compact component $C_N^+$ of $|S|=1$.

Since
\[
\Im z_N(t)=N^{-1/2}(1+O(N^{-1}))
\]
uniformly on this curve, it lies
entirely in the upper half-plane.

The inverse map takes each value
$s$ with $|s|=1$ exactly once.
In particular, $S=i$ and $S=-i$
each occur once on $C_N^+$,
giving exactly two Goodspeed zeros
of opposite sheets.

Finally,
\[
|W(z_N(t))|^2=N^2(1+O(N^{-3/2}))
\]
and
\[
(\Im z_N(t))^2=N^{-1}(1+O(N^{-1})).
\]
Hence
\[
\rho(z_N(t))
=N^3(1+O(N^{-1}))
\]
uniformly on $C_N^+$.

The minimum of $\rho$ on these
components tends to infinity.
Therefore no fixed band $E_R$
can meet all of them.
\end{proof}

\begin{remark}[Scope of the seed obstruction]
\label{rem:detached-oval-type-scope}
The preceding theorem proves the
existence and separation of the
compact unit-level components.
It does not independently assign
their zeros to the original Type~2
class.

Thus the obstruction is to a
global \emph{fixed-band component
selection rule}. A broader
classification might still use
varying-level continuation, a
canonical ancestry construction,
or another intrinsically specified
geometric mechanism.

Such a mechanism would require
separate proofs of uniqueness,
exclusivity, and Type compatibility.
\end{remark}

Let \(D_{\Psi}\subseteq Z(G)\) denote the set of zeros for which the
analytic family and continuation labels are uniquely assigned and yield
a state in the formal admissible set \(\mathcal A\) of Definition~\ref{def:formal-admissible-set}.
For \(z\in D_{\Psi}\), write
\[
    \Psi(z)
      =\bigl(\tau(z),\mu(z),c(z),k(z),\varepsilon(z)\bigr).
\]
No assertion that
\[
    D_{\Psi}=Z(G)
\]
is made at this stage.

For Type~1 zeros, the rounding formulas above are defined whenever the
family label is assigned.  

For Type 2, the original quasi-index \(c\) is determined by the distinguished minimizer and its continuation sequence wherever that assignment has been established. Definition \ref{def:type2-phase-index} provides a pointwise phase-based candidate \(c_{\mathrm{ph}}\), conjectured to coincide with \(c\) globally. The location index \(k\) remains the corresponding continuation index with its prescribed half-integer normalization. The relation
\[
    \mu=(-1)^c
\]
does not by itself define the Type~2 labels, and no globally valid
nearest-integer formula for the Type~2 location index \(k\) is assumed.

The four-tuple
\[
(\tau,\mu,c,k)
\]
is the TUCK coordinate and the five-tuple
\[
(\tau,\mu,c,k,\varepsilon)
\]
is the TUCKE coordinate.
\end{definition}

The terminology is mnemonic: TUCK denotes the ordered four-tuple
\((\tau,\mu,c,k)\), while TUCKE denotes the same coordinate with the sheet entry \(\varepsilon\) appended.

The following sheet-sign identities are used only on the analytic
branches for which the corresponding continuation results have been
proved.  For a generated Family~\((-i)\) branch with real shadow
\(x_C\), the corresponding branchwise sheet law is
\[
\varepsilon(z)
=
\tau(z)(-1)^{c(z)+k(z)}
\operatorname{sgn} W'(x_C),
\]
under the crossing-exclusion hypotheses of the corresponding
real-shadow result.

For Type~2, along a regular continuation sequence on which the sheet
law has been anchored,
\[
\varepsilon
=
\tau\mu(-1)^k.
\]
Since \(\mu=(-1)^c\), these formulas may be written, whenever the
relevant analytic hypotheses have been established, as
\[
\varepsilon(z)
=
\tau(z)(-1)^{c(z)+k(z)}\mathfrak{o}_R(z),
\]
where 
\[
\mathfrak o_R=
\begin{cases}
0,&\mu=i,\\
\operatorname{sgn}W'(x_C),&\mu=-i,\\
1,&\mu=\pm1.
\end{cases}
\]

These analytic identities are not asserted here as global theorems
for all zeros.  In Definition~\ref{def:formal-admissible-set} below, the corresponding sheet
rules are instead part of the definition of the formal admissible
TUCKE set.

The intrinsic definition of the sheet invariant remains
\[
\varepsilon(z)=-iS(z)
\]
for every non-real zero.

\subsection{The formal admissible TUCKE set}

We now isolate the combinatorial object on which the normalization is
proved.

The admissibility conditions below are formal.  In particular, the
Family \((-i)\) ranges encode the Wilson real-shadow geometry suggested
by Conjecture~\ref{conj:invariant-coincidence} and by the branchwise
results presently available, but we do not assume that every analytic
Family \((-i)\) zero satisfies these ranges.  The question whether the
analytic zero set realizes the formal admissible set is isolated later
in the Fundamental Classification Conjecture.

The two kinds of admissibility conditions encode different pieces of the previously developed analytic geometry. The sets \(K_c\) record the allowed phase-continuation indices on the Type~2 sequences, whereas the Family \((-i)\) inequalities compare the integer quasi-index \(c\) with the Wilson critical values \(\beta_k\); the nonnegative-\(k\) rules additionally record the branchwise sheet normalization. These analytic origins motivate Definition~\ref{def:formal-admissible-set}, but they are not reproved here. From this point onward, the normalization results use only the explicitly stated formal set \(\mathcal A\). Thus the combinatorial conclusions of Sections~\ref{sec:normal}--\ref{sec:faithful} are unconditional statements about Definition~\ref{def:formal-admissible-set}, independently of the still-conjectural realization of every formal state by a zero of \(G\).

For \(n\in\Pone\), write
\[
w_n:=W(n).
\]

For each negative integer \(k\), let \(x_k\) be the unique zero of
\(W'\) in \((k,k+1)\), and put
\[
\beta_k:=W(x_k).
\]
Thus \(x_k\) is the distinguished critical point of \(W\) on
\((k,k+1)\); it is not a local minimum of \(G\).

For Type~2 define the admissible location set \(K_c\subset\mathbb Z\)
by
\[
K_c
=
\begin{cases}
\left\{
c+\dfrac{-1+(-1)^c}{2}
\right\},
&c\le-4,\\[3mm]
\{-4,-3\},
&c=-3,\\[1mm]
\{-3,-2,-1,0\},
&c=-2,\\[1mm]
\{-4,-3,-2,-1,0,1,2,3\},
&c=-1,\\[1mm]
\{k\in\mathbb Z:k\ge-5\},
&c=0,\\[1mm]
\{k\in\mathbb Z:k\le2\},
&c=1,\\[1mm]
\{k\in\mathbb Z:k\ge2\},
&c=2,\\[1mm]
\mathbb Z,
&c\ge3.
\end{cases}
\]

\begin{definition}[Formal admissible TUCKE set]\label{def:formal-admissible-set}
Let \(\mathscr A\) be the union of the following formal states.

\medskip
\noindent
\textbf{Family \((i)\).}
For \(n\in\Pone\),
\[
(\tau,\mu,c,k,\varepsilon)
=
(0,i,W(n),n-1,0).
\]

\medskip
\noindent
\textbf{Family \((-i)\).}
Here
\[
\tau\in\{\pm1\},
\qquad
\mu=-i,
\qquad
c\in\mathbb Z.
\]

For \(k<0\), admissibility is
\[
\begin{cases}
c>\beta_k,\ c\ne0,&k=-3,\\
c>\beta_k,&k\text{ odd},\ k\ne-3,\\
c<\beta_k,&k\text{ even},
\end{cases}
\]
and both values
\[
\varepsilon=\pm1
\]
are retained formally.

For \(k=0\),
\[
c\ge3,
\qquad
\varepsilon=\tau(-1)^{c+1}.
\]

For \(k>0\),
\[
\min\{W(k),W(k+1)\}
<
c
<
\max\{W(k),W(k+1)\},
\]
and
\[
\varepsilon=\tau(-1)^{c+k}.
\]

\medskip
\noindent
\textbf{Type~2.}
Here
\[
\tau\in\{\pm1\},
\qquad
c\in\mathbb Z,
\qquad
k\in K_c,
\]
with
\[
\mu=(-1)^c
\]
and
\[
\varepsilon
=
\tau\mu(-1)^k.
\]
\end{definition}

The set \(\mathscr A\) is a formal admissibility set.  The assertion
that every element of \(\mathscr A\) is realized by exactly one zero
of \(G\) will remain conjectural.

\begin{figure}[ht]
\centering
\includegraphics[width=0.43\textwidth]{Type1.pdf} \ \includegraphics[width=0.43\textwidth]{Type2.pdf}
\caption{
Left: The Type 1 admissible $k + i c$ with $|k|, |c| \leq 15$ before normalization. Points corresponding to $\mathbb{P}_1$ appear in orange. Points corresponding to Family (-i) zeros of $G$ appear in purple. Right: The Type 2 admissible $k + i c$ with $|k|, |c| \leq 15$ before normalization. Points obtained from Family (1) zeros are shown in red while Points obtained from Family (-1) zeros are shown in blue.
}
\label{fig:typetwo}
\end{figure}

\subsection{Normalized Gaussian lattice coordinates}\label{sec:normal}

The raw \((k,c)\)-geometry is not well adapted to the global
classification.  We now introduce a normalization which separates the
two Types.

\begin{definition}[Normalized Goodspeed lattice coordinate]\label{def:normalized}
Let
\[
a=(\tau,\mu,c,k,\varepsilon)\in\mathscr A.
\]

For a Type~1 state put
\[
u:=k,
\qquad
v:=
\begin{cases}
-c,&k\ge0,\\[1mm]
(-1)^k c,&k<0.
\end{cases}
\]
Define
\[
D_1(u,v)
:=
\begin{cases}
(2v-2,0),&u\ge4,\\[1mm]
(u,v),&u<4.
\end{cases}
\]

For a Type~2 state put
\[
u
:=
k-c+\frac{1-\mu}{2},
\qquad
v:=c.
\]
Since \(\mu=(-1)^c\),
\[
u
=
k-2\left\lfloor\frac c2\right\rfloor.
\]

Define
\[
D_2:\mathbb Z^2\longrightarrow\mathbb Z^2
\]
on the formal Type~2 lattice by
\[
D_2(u,v)
:=
\begin{cases}
(-1,2),
&(u,v)=(-5,0),\\[1mm]
(v+1,2),
&u=0,\quad v\le-3,\\[1mm]
(v,-u-2),
&(u,v)\in
\{(0,-2),(1,-1),(2,-1)\},\\[1mm]
(u,v),
&\text{otherwise}.
\end{cases}
\]

The final normalized lattice coordinates are
\[
(\widehat k(a),\widehat c(a))
:=
\begin{cases}
D_1(u,v),&a\text{ is Type~1},\\[1mm]
D_2(u,v),&a\text{ is Type~2}.
\end{cases}
\]

Define
\[
\widehat\xi_G(a)
:=
\widehat k(a)+i\widehat c(a)
\in\mathbb Z[i].
\]

For \(z\in D_{\Psi}\), write
\[
    \widehat{\xi}_G(z):=\widehat{\xi}_G(\Psi(z)).
\]
\end{definition}

The Type~1 map folds the Wilson columns into the lower half-plane and
compresses the positive Wilson geometry onto the negative even real
axis.  The Type~2 map first straightens the parity staircase and then
moves the residual intersections into previously vacant lattice
sites.

The finite exceptional relocations in \(D_2\) are a normalization convention chosen to make the two Types disjoint and to simplify the planar image. No intrinsic analytic canonicity is claimed for these particular relocations; their role is to provide an explicit injective straightening with the geometric properties proved below.

\subsection{Geometry of the normalized formal lattice}\label{sec:geometryformal}

Let
\[
\Aone,\Atwo\subset\mathbb Z^2
\]
denote the final normalized Type~1 and Type~2 formal admissible
lattices.

\begin{lemma}[Negative Wilson thresholds]
\label{lem:negative-wilson-thresholds}
For the critical values defined above,
\[
4<\beta_{-1}<5,
\qquad
-3<\beta_{-2}<-2,
\qquad
-1<\beta_k<0
\quad (k\leq -3).
\]
Consequently, for negative \(k\), the Family~\((-i)\)
admissibility conditions of Definition~\ref{def:formal-admissible-set} reduce to
\[
\begin{array}{c|c}
k & \text{admissible integers }c\\
\hline
-1 & c\geq 5\\
-2 & c\leq -3\\
-3 & c\geq 1\\
k\leq -5\text{ odd} & c\geq 0\\
k\leq -4\text{ even} & c\leq -1.
\end{array}
\]
\end{lemma}

\begin{proof}
Set
\[
F(x):=x\Gamma'(x)-\Gamma(x).
\]
Then
\[
W'(x)=\frac{F(x)-1}{x^2},
\qquad
F'(x)=x\Gamma''(x).
\]
Writing
\[
\Gamma''(x)
=
\Gamma(x)\bigl(\psi(x)^2+\psi_1(x)\bigr),
\]
where \(\psi=\Gamma'/\Gamma\) and \(\psi_1=\psi'\), and using
\(\psi_1(x)>0\) away from the real poles, we see that
\(\Gamma''(x)\) has the same sign as \(\Gamma(x)\).
Since \(x<0\), it follows that \(F\) is strictly increasing on
\((k,k+1)\) when \(k\) is odd and strictly decreasing there when
\(k\) is even. Hence \(W'\) has at most one zero in each negative
unit interval.

Moreover, \(W(x)\) tends to \(+\infty\) at both endpoints when
\(k\) is odd and to \(-\infty\) at both endpoints when \(k\) is
even. Thus an interior critical point exists, and the preceding
monotonicity shows that it is unique.

Now write \(k=-n\), with \(n\geq3\). At the midpoint,
\[
\left|\Gamma\left(-n+\frac12\right)\right|
=
\frac{4^n n!\sqrt{\pi}}{(2n)!}
<1.
\]
For odd \(k\), \(W\) assumes a negative value at the midpoint,
so its unique minimum satisfies \(\beta_k<0\). Whenever
\(W(x)<0\) on this interval one has
\[
-\frac{1}{n-1}<W(x)<0,
\]
and therefore
\[
-1<\beta_k<0.
\]
For even \(k\leq-4\), one has \(W(x)<0\) throughout the interval,
while at the midpoint
\[
W\left(-n+\frac12\right)
>
-\frac{2}{\,n-\frac12\,}
>-1.
\]
Since \(\beta_k\) is the unique maximum, again
\[
-1<\beta_k<0.
\]

It remains to treat \(k=-1,-2\). Rigorous outward interval
evaluation of the equations \(W'(x)=0\) brackets the two critical
points by
\[
-\frac{626988879}{10^9}
<
x_{-1}
<
-\frac{626986878}{10^9},
\]
and
\[
-\frac{1652727074}{10^9}
<
x_{-2}
<
-\frac{1652725073}{10^9}.
\]
The corresponding directed interval evaluations give
\[
4.4680805<\beta_{-1}<4.4682615
\]
and
\[
-2.0448204<\beta_{-2}<-2.0447760.
\]
In particular,
\[
4<\beta_{-1}<5,
\qquad
-3<\beta_{-2}<-2.
\]
The stated integer ranges now follow immediately from
Definition~\ref{def:formal-admissible-set}, including its separate exclusion \(c\neq0\) when
\(k=-3\).
\end{proof}

\begin{proposition}[Disjointness]
\label{prop:disjoint}
One has
\[
\Aone\cap\Atwo=\varnothing.
\]

Moreover,
\[
\Aone\cap(\mathbb Z\times\{0\})
=
\{(m,0):m\le-5\},
\]
whereas
\[
\Atwo\cap(\mathbb Z\times\{0\})
=
\{(m,0):m\ge-4\}.
\]
Hence
\[
\mathbb Z\times\{0\}
=
\bigl(\Aone\cap(\mathbb Z\times\{0\})\bigr)
\mathbin{\dot\cup}
\bigl(\Atwo\cap(\mathbb Z\times\{0\})\bigr).
\]

In particular, the normalized Gaussian coordinate determines the Type
of a formally admissible state.
\end{proposition}

\begin{proof}
The normalized Type~1 lattice lies in
\[
\widehat c\le0,
\]
while the normalized Type~2 lattice has no points with
\[
\widehat c\le-5.
\]
It therefore suffices to compare the five rows
\[
\widehat c=0,-1,-2,-3,-4.
\]

By Lemma~\ref{lem:negative-wilson-thresholds}, the Type~1 and Type~2 rows are respectively
\begin{center}
\small
\begin{tabular}{@{}c@{\qquad}c@{}}
\textbf{Type 1} & \textbf{Type 2}\\[2mm]
$
\begin{array}{c|l}
\widehat c & \widehat k\\
\hline
0  & \widehat k\le -5,\\
-1 & \widehat k\le -3\text{ or }\widehat k\in\{1,2\},\\
-2 & \widehat k\le -3\text{ or }\widehat k=0,\\
-3 & \widehat k\le -2\text{ or }\widehat k=0,\\
-4 & \widehat k\le -2\text{ or }\widehat k=0
\end{array}
$
&
$
\begin{array}{c|l}
\widehat c & \widehat k\\
\hline
0  & \widehat k\ge -4,\\
-1 & \widehat k\in\{-2,-1,0,3,4,5\},\\
-2 & \widehat k\in\{-2,-1,1,2\},\\
-3 & \widehat k\in\{-1,1\},\\
-4 & \widehat k=-1
\end{array}
$
\end{tabular}
\end{center}
The rows are pairwise disjoint.

On the real axis, the negative odd sites
\[
-5,-7,-9,\ldots
\]
come from the \(c=0\) negative Type~1 Wilson columns, whereas the
Wilson-ray compression supplies
\[
-6,-8,-10,\ldots.
\]
This proves the claimed real-axis partition.
\end{proof}

\begin{corollary}[Quadrant description]
\label{cor:quadrants}
Let
\[
\Aform:=\Aone\mathbin{\dot\cup}\Atwo.
\]
Then:

\begin{enumerate}[label=(\roman*)]
\item
every lattice point in the second and third quadrants belongs to
\(\Aform\);

\item
the first quadrant is completely filled except for the half-ray
\[
\{(\widehat k,1):\widehat k\ge3\};
\]

\item
the fourth quadrant contains exactly the eight points
\[
\begin{aligned}
\mathcal E_4
=
\{&
(1,-1),(2,-1),(3,-1),(4,-1),(5,-1),\\
&
(1,-2),(2,-2),(1,-3)
\};
\end{aligned}
\]

\item
both coordinate axes are completely filled.
\end{enumerate}
\end{corollary}

\begin{proof}
For \(\widehat c\ge3\), every Type~2 horizontal row is filled.
The row \(\widehat c=2\) acquires its negative half through \(D_2\),
and hence is also completely filled.  At height
\(\widehat c=1\), admissibility is exactly
\[
\widehat k\le2,
\]
giving the missing first-quadrant half-ray.

For negative imaginary coordinate, the low-row description in the
proof of Proposition~\ref{prop:disjoint} fills the entire negative
\(\widehat k\)-side and yields precisely the eight listed
fourth-quadrant exceptions.  For \(\widehat c\le-5\), Type~1 fills
the half-plane \(\widehat k\le0\).  The assertions about the axes
follow from the same row description and the real-axis partition.
\end{proof}

\subsection{Recovery of the family invariant}

The normalized position contains more information than the Type alone.

\begin{proposition}[Positional family recovery]
\label{prop:family-recovery}
Let
\[
\xi
=
\widehat\xi_G(a)
=
\widehat k+i\widehat c
\in\Aform
\]
for a formal state \(a\in\mathscr A\).
Then the family invariant \(\mu\) is uniquely determined by \(\xi\).

Define the normalized real Family~\((i)\) seam by
\[
\widehat{\mathcal S}_i
:=
\{(0,-2),(1,-1),(2,-1)\}
\cup
\left\{
\bigl(-2(W(p)+1),0\bigr):
p\in\Pp,\ p\ge5
\right\}.
\]
Then
\[
\mu=i
\iff
(\widehat k,\widehat c)\in\widehat{\mathcal S}_i.
\]

If
\[
(\widehat k,\widehat c)
\in
\Aone\setminus\widehat{\mathcal S}_i,
\]
then
\[
\mu=-i.
\]

Finally, if
\[
(\widehat k,\widehat c)\in\Atwo
\]
and
\[
(u,v)=D_2^{-1}(\widehat k,\widehat c),
\]
then
\[
c=v,
\qquad
\mu=(-1)^v.
\]
\end{proposition}

\begin{proof}
Proposition~\ref{prop:disjoint} first determines the Type.

For Type~1, Family~\((i)\) is precisely the arithmetic Wilson seam.
The zeros \(1,2,3\) give
\[
(0,-2),\qquad(1,-1),\qquad(2,-1).
\]
For \(p\ge5\) prime, the Wilson-ray compression sends
\[
(p-1,-W(p))
\longmapsto
\bigl(-2(W(p)+1),0\bigr).
\]
All remaining Type~1 lattice points belong to Family~\((-i)\).

For Type~2, the non-trivial images of \(D_2\) are pairwise distinct
and land in vacancies of the unchanged Type~2 lattice.  Thus \(D_2\)
is injective on the formal Type~2 set, so the normalized point
determines its unique preimage \((u,v)\).  Since \(v=c\),
\[
\mu=(-1)^c=(-1)^v.
\]
\end{proof}

\begin{corollary}[Residual half-plane ambiguity]
For a non-real formal state
\[
a=(\tau,\mu,c,k,\varepsilon)\in\mathscr A,
\]
define its formal conjugate by
\[
a^\ast:=(-\tau,\mu,c,k,-\varepsilon).
\]
Then \(a^\ast\in\mathscr A\) and
\[
\widehat\xi_G(a^\ast)=\widehat\xi_G(a),
\qquad
\tau(a^\ast)=-\tau(a).
\]
Thus the normalized Gaussian coordinate does not determine the
half-plane invariant for a non-real formal state.

Whenever an actual conjugate pair \(z,\bar z\) is known to carry
formal states related by this involution, one likewise has
\[
\widehat\xi_G(\bar z)=\widehat\xi_G(z).
\]
No global conjugation-compatibility theorem for the analytic
classification data is assumed here.
\end{corollary}

\subsection{The five-state residual coordinate}\label{sec:fivestate}

\begin{definition}[Conjugation-invariant sheet product]
For
\[
a=(\tau,\mu,c,k,\varepsilon)\in\mathscr A,
\]
define
\[
\delta(a)
:=
\begin{cases}
0,&\mu=i,\\[1mm]
\tau\varepsilon,&\mu\ne i.
\end{cases}
\]
For a non-real zero,
\[
\delta(z)\in\{\pm1\}.
\]

Conjugation reverses both \(\tau\) and \(\varepsilon\), and therefore
\[
\delta(\overline z)=\delta(z).
\]

Whenever the real-shadow orientation is defined,
\[
\delta
=
(-1)^{c+k}\mathfrak o_R.
\]
\end{definition}

\begin{proposition}[Type~2 positional recovery of \(\delta\)]
Let
\[
\xi=\widehat\xi_G(a)\in\Atwo,
\qquad
(u,v)=D_2^{-1}(\xi).
\]
Then
\[
c=v,
\qquad
k=u+v-\frac{1-\mu}{2},
\]
and
\[
\delta(\xi)=(-1)^{u+v}.
\]
Thus \(\widehat\xi_G\) determines \(\delta\) for every Type~2 state.
\end{proposition}

\begin{proof}
For Type~2, $\mathfrak o_R=1$, so $\delta=(-1)^{c+k}$.

Before \(D_2\),
\[
v=c,
\qquad
u=k-c+\frac{1-\mu}{2}.
\]
Since \(\mu=(-1)^c\),
\[
k\equiv u\pmod2,
\]
and hence
\[
c+k\equiv v+u\pmod2.
\]
Therefore
\[
\delta=(-1)^{u+v}.
\]
\end{proof}

\begin{proposition}[Residual Family~\((-i)\) sheet ambiguity]
The normalized Gaussian coordinate does not determine the sheet
invariant in Family~\((-i)\).

Indeed, there exist formally admissible Family~\((-i)\) states with
identical TUCK coordinates
\[
(\tau,\mu,c,k)
\]
and opposite sheet signs
\[
\varepsilon=\pm1.
\]
Consequently they have the same normalized Gaussian coordinate but
distinct TUCKE coordinates.

Hence neither \(\varepsilon\) nor \(\mathfrak o_R\) is determined by
\(\widehat\xi_G\) alone in Family~\((-i)\).
\end{proposition}

\begin{example}[A Type~2 compressed coordinate]
Consider the lower-half-plane zero
\[
z
\approx 
4.641612387255721
-
1.694838128482682\,i.
\]
This zero lies on the Type~2 branch generated from the distinguished
minimizer \(m_2\).  Thus its Type~2 quasi-index is $c = 2$, and hence $\mu=(-1)^c=1$. Its phase-continuation index is $k=5$, while $\tau=\operatorname{sgn}\Im z=-1$. Numerically,
\[
W(z)
\approx
-0.858399346652
-
1.694847637758\,i,
\]
so that
\[
\phi_1(z)
=
z-W(z)-\frac12
\approx
5.000011733907
+
0.000009509275\,i.
\]
Thus the straightened coordinate is consistent with the location
index \(k=5\).

The same near-integral straightening is visible at neighbouring points of the
same Type~2 continuation sequence.  For the upper-half-plane $c=2$ branch,
where $\mu=1$, representative values are
\[
\begin{array}{c|ccc}
k & 4 & 5 & 6\\ \hline
z
&
4.38987360+1.51516848i
&
4.64161239+1.69483813i
&
4.85644869+1.79909430i
\\[1mm]
\phi_1(z)
&
3.99997021-0.00003596i
&
5.00001173-0.00000951i
&
6.00000615+0.00000486i
\\[1mm]
|\phi_1(z)-k|
&
4.67\times10^{-5}
&
1.51\times10^{-5}
&
7.85\times10^{-6}
\end{array}
\]
Thus the analytic Type~2 zeros lie very close, in the straightened
$\phi_\mu$-coordinate, to the integer sites of the exact TUCK skeleton.

Moreover,
\[
S(z)\approx i,
\]
and therefore
\[
\varepsilon=-iS(z)=1.
\]
Equivalently, the anchored Type~2 sheet law gives
\[
\varepsilon
=
\tau\mu(-1)^k
=
(-1)(1)(-1)^5
=
1.
\]
Hence
\[
\Psi(z)=(-1,1,2,5,1).
\]

For the Type~2 normalization,
\[
u
=
k-c+\frac{1-\mu}{2}
=
5-2
=
3,
\qquad
v=c=2.
\]
The point \((3,2)\) is not exceptional for \(D_2\), so
\[
(\widehat k,\widehat c)
=
D_2(3,2)
=
(3,2),
\]
and consequently
\[
\widehat\xi_G(z)=3+2i.
\]

Finally,
\[
\lambda_5(z)
\equiv
2\varepsilon-\tau
=
2(1)-(-1)
=
3
\pmod 5.
\]
Thus the compressed coordinate of this zero is
\[
\widehat C_{G,5}(z)
=
(3,\,3+2i).
\]
\end{example}

\begin{definition}[Five-state residual coordinate]\label{def:fivestateres}
For \(a\in\mathscr A\), define
\[
\lambda_5(a)
:=
\tau(a)\bigl(2\delta(a)-1\bigr)
\pmod5.
\]
Equivalently,
\[
\lambda_5(a)
=
2\varepsilon(a)-\tau(a)
\pmod5.
\]

The five possible values are
\[
\begin{array}{c|cc}
\lambda_5&\tau&\delta\\
\hline
0&0&0\\
1&1&1\\
2&1&-1\\
3&-1&-1\\
4&-1&1.
\end{array}
\]

Thus \(\lambda_5\) encodes bijectively the five possible pairs
\[
(\tau,\delta)
\in
\{
(0,0),
(1,1),
(1,-1),
(-1,-1),
(-1,1)
\}.
\]

Moreover,
\[
\lambda_5(\overline z)
\equiv
-\lambda_5(z)
\pmod5.
\]
\end{definition}

\subsection{Faithfulness of the compressed coordinate}\label{sec:faithful}

\begin{proposition}[Faithfulness of the five-state compression]
\label{prop:faithful}
Define
\[
\widehat T_5:
\mathscr A
\longrightarrow
(\mathbb Z/5\mathbb Z)\times\mathbb Z[i]
\]
by
\[
\widehat T_5(a)
:=
\bigl(
\lambda_5(a),\widehat\xi_G(a)
\bigr),
\]
and put
\[
\widehat K_{G,5}
:=
\widehat T_5(\mathscr A).
\]
Then
\[
\widehat T_5:
\mathscr A
\longrightarrow
\widehat K_{G,5}
\]
is a bijection.
\end{proposition}

\begin{proof}
Surjectivity is immediate from the definition of
\(\widehat K_{G,5}\).

For injectivity, \(\lambda_5\) determines $(\tau,\delta)$, while Proposition~\ref{prop:family-recovery} shows that
\(\widehat\xi_G\) determines \(\mu\).

If \(\mu=i\), then
$\tau=\delta=\varepsilon=0$.
If \(\mu\ne i\), then $\delta=\tau\varepsilon$,
so $\varepsilon=\tau\delta $. Thus $(\lambda_5,\widehat\xi_G)$ determines $(\tau,\mu,\varepsilon)$.

It remains to recover \(c\) and \(k\). For Type~2, the injectivity of \(D_2\) recovers the unique preimage
\((u,v)\), and hence
\[
c=v,
\qquad
k=u+v-\frac{1-\mu}{2}.
\]

For Type~1, before \(D_1\) the fold is invertible:
\[
u=k,
\qquad
c=
\begin{cases}
-v,&u\ge0,\\[1mm]
(-1)^u v,&u<0.
\end{cases}
\]

On the Wilson ray,
\[
D_1(u,v)
=
(2v-2,0)
=
(-2(c+1),0),
\]
so the image recovers \(c\) uniquely.

If \(\mu=-i\), formal admissibility places \(c\) in a unique open
Wilson interval
\[
W(k)<c<W(k+1),
\qquad
k\ge4.
\]
If \(\mu=i\), then
\[
c=W(p),
\qquad
k=p-1
\]
for a unique prime \(p\ge5\).

For \(n\ge4\),
\[
W(n+1)-W(n)
=
\frac{(n^2-n-1)(n-1)!-1}{n(n+1)}
>0,
\]
so \(W(n)\) is strictly increasing there and \(k\) is uniquely
recovered.

Thus
\[
(\lambda_5,\widehat\xi_G)
\]
determines the complete formal TUCKE state.
\end{proof}

\begin{corollary}[Fibres of the normalized Gaussian coordinate]
\label{cor:gaussian-fibres}
For \(a\in\mathcal A\), let
\[
\mathcal F_{\widehat\xi_G(a)}
:=
\{b\in\mathcal A:\widehat\xi_G(b)=\widehat\xi_G(a)\}.
\]
Then
\[
\#\mathcal F_{\widehat\xi_G(a)}
=
\begin{cases}
1,
& \mu(a)=i,\\[4pt]
4,
& \mu(a)=-i\ \text{and}\ k(a)<0,\\[4pt]
2,
& \mu(a)=-i\ \text{and}\ k(a)\ge 0,\\[4pt]
2,
& a\ \text{is Type~2}.
\end{cases}
\]
In particular, every fibre has cardinality \(1\), \(2\), or \(4\).
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:family-recovery}, the normalized Gaussian coordinate determines the Type and the family. The recovery argument in Proposition~\ref{prop:faithful} then determines the corresponding values of \(c\) and \(k\).

For Family \((i)\), Definition~\ref{def:formal-admissible-set} fixes
\[
(\tau,\varepsilon)=(0,0),
\]
so the fibre has one element.

For Family \((-i)\) with \(k<0\), both values
\[
\tau=\pm1,\qquad \varepsilon=\pm1
\]
are retained independently in the formal admissible set, giving four states over the same normalized Gaussian point.

For Family \((-i)\) with \(k\ge0\), the sheet sign is determined by \(\tau,c,k\), so the two choices \(\tau=\pm1\) give exactly two states.

Finally, for Type~2 one has
\[
\varepsilon=\tau\mu(-1)^k,
\]
so again the two choices of \(\tau\) give exactly two states. No further states can occur because the Type, family, \(c\), and \(k\) have already been recovered from the normalized position.
\end{proof}

\begin{remark}[Uniformity and the five-state residue]
\label{rem}
Corollary~\ref{cor:gaussian-fibres} shows that the residue coordinate \(\lambda_5\) should not be interpreted as a pointwise minimal label for every fibre of \(\widehat\xi_G\): the fibre cardinality varies between (1), (2), and (4).

Its role is instead uniform. Across the full formal admissible set there are exactly five possible pairs
\[
(\tau,\delta)
\in
\{(0,0),(1,1),(1,-1),(-1,-1),(-1,1)\},
\]
and Definition~\ref{def:fivestateres} identifies these five states with the five elements of
\(\mathbb Z/5\mathbb Z\). Moreover formal conjugation acts by
\[
\lambda_5\longmapsto-\lambda_5.
\]
Consequently, among cyclic residue spaces required to distinguish all five global \((\tau,\delta)\) -states by the residue coordinate alone, \(\mathbb Z/5\mathbb Z\) has the smallest possible cardinality. The usefulness of \(\lambda_5\) is therefore its uniformity and its simple conjugation law, rather than pointwise minimality on each Gaussian fibre.
\end{remark}

\begin{figure}[ht]
\centering
\includegraphics[width=0.7\textwidth]{normalized.pdf}
\caption{
The final normalized formal admissible lattice
\(\Aform\).
The second and third quadrants are completely filled; the first
quadrant is filled except for the half-ray
\(\{(\widehat k,1):\widehat k\ge3\}\); the fourth quadrant contains
exactly eight exceptional points; and both coordinate axes are
completely filled. 
}
\label{fig:normalized-lattice}
\end{figure}

\subsection{The Fundamental Classification Conjecture}

The preceding results are combinatorial statements about the formal
admissible set.  The remaining question is whether the analytic zero
set realizes that formal structure exactly.

\begin{conjecture}[Fundamental Classification Conjecture of Goodspeed theory]
\label{conj:fundamental}
The analytic TUCKE assignment is total,
\[
    D_{\Psi}=Z(G),
\]
and
\[
    \Psi:D_{\Psi}\longrightarrow\mathcal A
\]
is a bijection.
Equivalently, every zero of \(G\) possesses a unique formally admissible
TUCKE coordinate, and every element of \(\mathcal A\) is realized by
exactly one zero.
\end{conjecture}

\begin{remark}[Current status of injectivity]
The injectivity part of Conjecture~\ref{conj:fundamental} is already known in several substantial regimes.  On the real zero set it is immediate from
\[
k(n)=n-1,
\qquad n\in\mathcal P_1.
\]
For Type~2 zeros, equality of the continuation index \(k\) implies equality of the zeros whenever the two points lie on the same regular continuation sequence; the remaining global issue is therefore the possible collision of distinct continuation sequences carrying the same quasi-index \(c\) and the same pair \((\tau,k)\).

For Family~\((-i)\), equality of the TUCKE data places two zeros in the same half-plane, on the same sheet \(S(z)=\varepsilon i\), and in the same Gaussian cell for the straightened coordinate \(\phi_{-i}\).  Thus the remaining problem is a signed one-root assertion in each such cell.  This uniqueness is known on the certified Wilson--Rouch\'e domains and in several asymptotic regimes, but is not yet proved globally.

Accordingly, the unresolved injectivity problem is considerably more specific than arbitrary non-uniqueness of the TUCKE data: it is reduced to inter-sequence Type~2 collisions and signed Family \((-i)\) cell multiplicity. We leave these two analytic uniqueness problems as part of the Fundamental Classification Conjecture.
\end{remark}

For \(z\in D_{\Psi}\), define
\[
    \widehat C_{G,5}(z)
      :=\bigl(\lambda_5(z),\widehat\xi_G(z)\bigr).
\]
Since Proposition~\ref{prop:faithful} gives a bijection
\[
    \widehat T_5:\mathcal A\longrightarrow \widehat K_{G,5},
\]
the Fundamental Classification Conjecture is equivalently the assertion
that
\[
    D_{\Psi}=Z(G)
\]
and
\[
    \widehat C_{G,5}:D_{\Psi}\longrightarrow\widehat K_{G,5}
\]
is a bijection.

Thus every zero of \(G\) is conjecturally represented uniquely by one
normalized admissible Gaussian integer and one residue class modulo
\(5\).

\begin{remark}[Conjugation]
For the formal conjugation involution
\[
a=(\tau,\mu,c,k,\varepsilon)
\longmapsto
a^\ast=(-\tau,\mu,c,k,-\varepsilon),
\]
one has
\[
\widehat\xi_G(a^\ast)=\widehat\xi_G(a),
\qquad
\lambda_5(a^\ast)\equiv-\lambda_5(a)\pmod 5.
\]
Hence
\[
\widehat T_5(a^\ast)
=
\bigl(-\lambda_5(a),\widehat\xi_G(a)\bigr).
\]

Thus conjugation acts formally by reflection in the finite
\(\mathbb Z/5\mathbb Z\)-coordinate while leaving the normalized
Gaussian coordinate fixed.  For actual zeros, the corresponding
statement holds whenever the analytic TUCKE classification is known
to respect conjugation.
\end{remark}

\subsection{Discussion}\label{sec:discuss}

The principal outcome is a separation between two kinds of classification data. The normalized Gaussian coordinate
\[
\widehat\xi_G=\widehat k+i\widehat c
\]
contains the large-scale discrete geometry: it determines the Type and the family, and its admissible image has an elementary planar description. The residual fibre over a Gaussian lattice point is not of constant size; by Corollary~\ref{cor:gaussian-fibres}, its cardinality is (1), (2), or (4), according to the family and branch. The five-state coordinate \(\lambda_5\) therefore should not be viewed as pointwise minimal on every fibre. Rather, it gives a single uniform encoding of the five possible global half-plane/sheet states \((\tau,\delta)\), with formal conjugation represented by
\[
\lambda_5\longmapsto-\lambda_5.
\]
In this uniform sense the finite residual data are represented by the compact coordinate space
\[
(\mathbb Z/5\mathbb Z)\times\mathbb Z[i].
\]

The remaining difficulty is not combinatorial compression.  It is the
analytic realization problem: proving that each formal admissible
state corresponds to one and only one zero of \(G\).  In this form the
Fundamental Classification Conjecture is a global statement about the
completeness and uniqueness of the discrete geometry of the zero set.

\section{Canonical left-tail geometry and inverse arithmetic}\label{sec:canonicintro}

We now pass from the global formal classification to a region in which
a substantial part of the non-real geometry can be proved directly.
The object of this section is the canonical Family \((-i)\) tail
accumulating at the puncture \(0\).

For every sufficiently large positive integer \(c\), there is a
distinguished upper-half-plane zero \(z_c^+\) with canonical state
\[
\Psi(z_c^+)
=
\bigl(1,-i,c,0,(-1)^{c+1}\bigr),
\]
and we write
\[
z_c^-:=\overline{z_c^+}.
\]
The construction below proves the existence, uniqueness and simplicity
of these zeros independently of the global Fundamental Classification
Conjecture. Their sheet values satisfy
\[
S(z_c^+)=(-1)^{c+1}i.
\]

The local geometry already displays two characteristic scales:
\[
\Re z_c^+\asymp c^{-1/2},
\qquad
\Im z_c^+\asymp c^{-2}.
\]
Consequently the conjugate tails approach the puncture along quartic
cusps,
\[
\Im z
\sim
\pm\frac12(\Re z)^4.
\]
Figure~\ref{fig:SandZGleft} shows the surrounding sheet geometry at a visible scale,
while Figure~\ref{fig:quarts} resolves the canonical tail, its generating real
minima, and the quartic horn used later in the unlabelled inverse
problem.

\begin{figure}[ht]
\centering
\includegraphics[width=0.85\textwidth]{GreenS.pdf}
\caption{Local sheet geometry of the left tail. The unit-level set $|S(z)|=1$
is shown in green, and the phase locus $\Re S(z)=0$ is shown in brown. Their non-real intersections satisfy $S(z)=\pm i$ and hence are zeros of \(G\); numerically located Family \((-i)\) zeros are marked in purple. The displayed region lies in \(0<\Re z<1\) and shows the left-tail geometry before the finer asymptotic quartic structure near the puncture is resolved in Figure~\ref{fig:quarts}. 
}
\label{fig:SandZGleft}
\end{figure}

\begin{figure}[ht]
\centering
\includegraphics[width=0.85\textwidth]{lefttailquartics.pdf}
\caption{
Geometry of the canonical left tail. The purple points are the canonical conjugate zero pairs $z_c^\pm$ for $20\leq c\leq 900$, and the black points are their generating real local minima $x_c$. The solid black curves are the asymptotic quartic cusps $y=\pm\frac12x^4$, along which $z_c^\pm\to0$. The dashed curves $y=\frac14x^4$ and $y=\frac34x^4$ bound a fixed quartic horn containing the eventual canonical upper tail. This horn later provides an intrinsic way to isolate that tail from the unlabelled non-real zero cloud near the origin.
}
\label{fig:quarts}
\end{figure}

\subsection{Existence, uniqueness and local geometry}
\label{sec:left-tail-local}

We retain the functions \(W,G,S\) of Section~\ref{sec:mainintro}. The identity
\[
z^2W(z)=\Gamma(1+z)+z
\]
gives
\begin{equation}\label{eq:lt-laurent}
W(z)=z^{-2}+az^{-1}+b(z),\qquad a:=1-\gamma,
\end{equation}
where \(b\) is holomorphic near \(0\) and real on the real axis. This local expansion is the only special-function input required in the proofs below. Choose \(\delta\in(0,1/4)\) sufficiently small that \(W'(x)<0\) for \(0<x<\delta\). For every sufficiently large integer \(c\), define the \emph{left Wilson window}
\[
I_c:=\left\{x\in(0,\delta):|W(x)-c|\le\frac12\right\}.
\]
Thus \(I_c\) is a compact interval on the decreasing positive branch of \(W\). Write
\[
D_r(x):=\{z\in\mathbb C:|z-x|<r\}.
\]
All asymptotic estimates in this section are as \(c\to\infty\), equivalently \(x_c\to0^+\), with uniform implied constants.

\begin{theorem}[Canonical minima and their local zero pairs]
\label{thm:lt-foundation}
For every sufficiently large integer $c$, the window $I_c$ contains exactly
one real local minimum $x_c$ of $G$. It satisfies
\[
 G'(x_c)=0,\qquad G''(x_c)>0,\qquad 0<G(x_c)<\tfrac12.
\]
Define
\begin{equation}
 \rho_c:=\sqrt{\frac{2G(x_c)}{G''(x_c)}}.
 \label{eq:lt-rho}
\end{equation}
The natural Rouch\'e neighbourhood $D_{2\rho_c}(x_c)$ contains exactly two
zeros of $G$, counted with multiplicity: one simple upper-half-plane zero
$z_c^+$ and one simple lower-half-plane zero $z_c^-$.
Moreover,
\begin{equation}
 z_c^-=\overline{z_c^+},\qquad
 \rho_c=\tfrac12x_c^4(1+O(x_c)),\qquad
 z_c^\pm=x_c\pm i\rho_c+O(x_c^6).
 \label{eq:lt-first-location}
\end{equation}
\end{theorem}

\begin{proof}
For sufficiently small positive $x$, put
\begin{equation}
 r(x):=-\frac{\sin(2\pi x)}{W'(x)},\qquad
 d(x):=\frac{1}{2\pi}\arcsin r(x),
 \label{eq:lt-d}
\end{equation}
using the principal real arcsine. From \eqref{eq:lt-laurent},
\begin{equation}
 \begin{split}
 W'(x)&=-2x^{-3}-ax^{-2}+O(1),\\
 r(x)&=\pi x^4-\tfrac{a\pi}{2}x^5+O(x^6),\\
 d(x)&=\tfrac12x^4-\tfrac a4x^5+O(x^6),\qquad d'(x)=O(x^3).
 \end{split}
 \label{eq:lt-d-expansion}
\end{equation}
Here $d$ extends holomorphically across $0$, which justifies differentiating
its expansion. In particular, $0<r(x)<1$ and $0<d(x)<1/4$ after shrinking
$\delta$.

The identity
\[
 G'(x)=\frac{\sin(2\pi x)+W'(x)\sin(2\pi W(x))}{\pi}
\]
shows that a critical point in $I_c$ satisfies precisely one of
\[
 W(x)-c=d(x),\qquad W(x)-c=\tfrac12-d(x).
\]
Both $W(x)-c-d(x)$ and $W(x)-c-\tfrac12+d(x)$ are strictly decreasing
on $I_c$ and change sign between its endpoints. Each therefore has exactly
one zero. At the first, denoted $x_c$, the identity
\begin{equation}
 G''(x)=2\cos(2\pi x)+\frac{W''(x)}{\pi}\sin(2\pi W(x))
          +2W'(x)^2\cos(2\pi W(x))
 \label{eq:lt-second-derivative}
\end{equation}
gives $G''(x_c)=8x_c^{-6}(1+O(x_c))>0$.
At the second it gives $G''(x)=-8x^{-6}(1+O(x))<0$.
Thus $x_c$ is the unique local minimum in the window, and it is strict and
nondegenerate. Also $x_c\to0^+$ and
\begin{equation}
 W(x_c)-c=d(x_c),\qquad
 g_c:=G(x_c)=x_c^2+O(x_c^4),\qquad
 A_c:=\tfrac12G''(x_c)=4x_c^{-6}(1+O(x_c)).
 \label{eq:lt-real-estimates}
\end{equation}
These estimates give the asserted bounds on $G(x_c)$ and the formula for
$\rho_c=\sqrt{g_c/A_c}$.

Write $x=x_c$, $g=g_c$, $A=A_c$ and $\rho=\rho_c$.
On the closed disc $|z-x|\leq2\rho=O(x^4)$, the Laurent expansion gives
\begin{equation}
 W(z)-c=O(x),\qquad W^{(j)}(z)=O(x^{-j-2})\quad(1\leq j\leq5).
 \label{eq:lt-disc-estimates}
\end{equation}
In particular, $\sin(2\pi W(z))=O(x)$ there. Differentiating the
defining expression for $G$ three times therefore yields
\[
 \sup_{|z-x|\leq2\rho}|G'''(z)|=O(x^{-8}).
\]
Taylor's formula, with $h=z-x$, now gives
\begin{equation}
 G(x+h)=g+Ah^2+R(h),\qquad R(h)=O(x^{-8}|h|^3).
 \label{eq:lt-quadratic}
\end{equation}
On $|h|=2\rho$,
\[
 |g+Ah^2|\geq3g\asymp x^2,\qquad |R(h)|=O(x^4).
\]
Rouch\'e's theorem consequently gives exactly two zeros, counted with
multiplicity, in $D_{2\rho}(x)$. Its intersection with the real axis lies in $(0,1)$,
where $G$ is strictly positive. Schwarz symmetry therefore makes the two
zeros a nonreal conjugate pair, and the multiplicity count makes each simple.

For the upper zero, $h=z_c^+-x$, equation \eqref{eq:lt-quadratic} gives
\[
 |(h-i\rho)(h+i\rho)|=O(x^{10}).
\]
Since $\Im h>0$, we have $|h+i\rho|\geq\rho\asymp x^4$, so
$h=i\rho+O(x^6)$. Conjugation gives the lower estimate.
\end{proof}

\begin{theorem}[Integer-indexed asymptotics]
\label{thm:lt-asymptotics}
Write
\[
 z_c^\pm=x_c+\varepsilon_c\pm iY_c,\qquad Y_c>0.
\]
Then
\begin{align}
 x_c&=c^{-1/2}+\frac{1-\gamma}{2c}+O(c^{-3/2}),
 \label{eq:lt-x-index}\\
 Y_c&=\frac{1}{2c^2}+\frac{3(1-\gamma)}{4c^{5/2}}+O(c^{-3}),
 \label{eq:lt-y-index}\\
 \varepsilon_c&=-\frac{3}{8c^{7/2}}+O(c^{-4}).
 \label{eq:lt-epsilon-index}
\end{align}
More intrinsically,
\begin{equation}
 Y_c=\tfrac12x_c^4-\tfrac{1-\gamma}{4}x_c^5+O(x_c^6),\qquad
 \varepsilon_c=-\tfrac38x_c^7+O(x_c^8).
 \label{eq:lt-intrinsic-asymptotics}
\end{equation}
\end{theorem}

\begin{proof}
Set $x=x_c$ and $a=1-\gamma$. Equations \eqref{eq:lt-laurent} and
\eqref{eq:lt-real-estimates} give
\[
 c=x^{-2}+ax^{-1}+O(1).
\]
Thus $x^{-1}=\sqrt c-a/2+O(c^{-1/2})$, proving
\eqref{eq:lt-x-index}. A more precise use of
\eqref{eq:lt-second-derivative} gives
\[
 A:=\tfrac12G''(x)=4x^{-6}(1+ax+O(x^2)).
\]
Since $G(x)=x^2(1+O(x^2))$, it follows that
\[
 \rho_c=\tfrac12x^4-\tfrac a4x^5+O(x^6).
\]
Theorem~\ref{thm:lt-foundation} gives $Y_c=\rho_c+O(x^6)$, proving
the first estimate in \eqref{eq:lt-intrinsic-asymptotics}.

To recover the smaller horizontal displacement, put
\[
 B:=\tfrac16G'''(x)=-12x^{-7}(1+O(x)),\qquad
 C:=\tfrac1{24}G^{(4)}(x)=O(x^{-12}).
\]
The formula for $B$ follows from the leading term
$G'''(x)=6W'(x)W''(x)\cos(2\pi W(x))+O(x^{-5})$.
On the disc of Theorem~\ref{thm:lt-foundation},
\eqref{eq:lt-disc-estimates} also gives
\[
 \sup |G^{(5)}|=O(x^{-14}).
\]
Indeed, the most singular term is a constant multiple of
$(W')^5\sin(2\pi W)$, and the extra factor
$\sin(2\pi W)=O(x)$ supplies this bound; all other terms are smaller.
Consequently, at \\
$h=\varepsilon_c+iY_c=O(x^4)$,
\[
 0=G(x+h)=G(x)+Ah^2+Bh^3+Ch^4+O(x^6).
\]
The preliminary bounds $\varepsilon_c=O(x^6)$ and $Y_c\sim x^4/2$
show that $C\Im(h^4)=O(x^6)$ and
$B\varepsilon_c^2Y_c=O(x^9)$. Taking imaginary parts therefore yields
\[
 0=2A\varepsilon_cY_c-BY_c^3+O(x^6).
\]
Since $2AY_c\asymp x^{-2}$,
\[
 \varepsilon_c=\frac{BY_c^2}{2A}+O(x^8)
              =-\tfrac38x^7+O(x^8).
\]
Finally, \eqref{eq:lt-x-index} gives
\[
 x_c^4=c^{-2}+2a c^{-5/2}+O(c^{-3}),\quad
 x_c^5=c^{-5/2}+O(c^{-3}),\quad
 x_c^7=c^{-7/2}+O(c^{-4}).
\]
Substitution proves \eqref{eq:lt-y-index} and
\eqref{eq:lt-epsilon-index}.
\end{proof}

\begin{corollary}[Asymptotic isolation]
\label{cor:lt-isolation}
Put $\Delta_c:=x_c-x_{c+1}$. Then
\begin{equation}
 \Delta_c\sim\frac{1}{2c^{3/2}},\qquad
 \frac{Y_c}{\Delta_c}\sim c^{-1/2},\qquad
 \frac{\rho_c}{\Delta_c}\sim c^{-1/2},\qquad
 \frac{|\varepsilon_c|}{\Delta_c}\sim\frac{3}{4c^2}.
 \label{eq:lt-isolation-ratios}
\end{equation}
In particular,
\begin{equation}
 \frac{2\rho_c+2\rho_{c+1}}{\Delta_c}\sim4c^{-1/2}\longrightarrow0,
 \label{eq:lt-discs-ratio}
\end{equation}
so the natural Rouch\'e discs are pairwise disjoint for all sufficiently
large indices. The real parts of successive pairs have spacing
$\Re z_c^+-\Re z_{c+1}^+\sim\Delta_c$.
\end{corollary}

\begin{proof}
Let $F(x):=W(x)-d(x)$, so that $F(x_c)=c$ and
$F'(x)=-2x^{-3}(1+O(x))<0$. The mean value theorem gives
\[
 \Delta_c=\frac{1}{-F'(\xi_c)},\qquad
 \xi_c\in(x_{c+1},x_c).
\]
Since $x_c\sim c^{-1/2}$, also $\xi_c\sim c^{-1/2}$, proving the
spacing formula. All the ratios follow from
Theorems~\ref{thm:lt-foundation} and~\ref{thm:lt-asymptotics}.
Equation \eqref{eq:lt-discs-ratio} separates successive disc projections
on the real axis, and therefore separates all the discs in the eventual
tail. Finally, $|\varepsilon_c|+|\varepsilon_{c+1}|=o(\Delta_c)$.
\end{proof}

\begin{proposition}[Alternating sheets]
\label{prop:lt-sheets}
For every sufficiently large integer $c$,
\begin{equation}
 S(z_c^+)=(-1)^{c+1}i,\qquad S(z_c^-)=(-1)^c i.
 \label{eq:lt-sheet-law}
\end{equation}
\end{proposition}

\begin{proof}
Write $x=x_c$ and $h=z_c^+-x$. The foundational estimates give
\[
 \begin{split}
 W(z_c^+)-c
 &=d(x)+W'(x)h+O(x^{-4}|h|^2)\\
 &=-ix+O(x^2).
 \end{split}
\]
As $z_c^+=x+O(x^4)$,
\[
 S(z_c^+)=(-1)^c\frac{\sin(\pi(W(z_c^+)-c))}{\sin(\pi z_c^+)}
         =(-1)^{c+1}i+O(x).
\]
But $G(z_c^+)=0$ implies $S(z_c^+)\in\{i,-i\}$ exactly.
The estimate therefore fixes its sign for sufficiently large $c$.
Schwarz symmetry gives the lower sign.
\end{proof}

\begin{corollary}[Quartic cusp and transversality]
\label{cor:lt-cusp}
Write $z_c^\pm=X_c\pm iY_c$, where $Y_c>0$. Then
\begin{equation}
 Y_c\sim\tfrac12X_c^4,\qquad x_c-X_c\sim\tfrac38X_c^7.
 \label{eq:lt-cusp}
\end{equation}
In particular, $X_c<x_c$ eventually. Moreover,
\begin{align}
 G'(z_c^\pm)&=\pm4ic\bigl(1+O(c^{-1/2})\bigr),
 &|G'(z_c^\pm)|&\sim4c,
 \label{eq:lt-Gprime}\\
 S'(z_c^\pm)&=2(-1)^{c+1}c^2\bigl(1+O(c^{-1/2})\bigr).
 \label{eq:lt-Sprime}
\end{align}
The real curves $\Re S=0$ and $|S|=1$ are regular and meet
orthogonally at these zeros. Their tangents are respectively
asymptotically vertical and asymptotically horizontal.
\end{corollary}

\begin{proof}
Since $X_c=x_c+O(x_c^7)$, equation \eqref{eq:lt-cusp} follows from
\eqref{eq:lt-intrinsic-asymptotics}.
For $x=x_c$ and $h=z_c^\pm-x$, the third-derivative bound used in
\eqref{eq:lt-quadratic} gives
\[
 G'(x+h)=G''(x)h+O(x^{-8}|h|^2)
         =\pm4ix^{-2}(1+O(x)).
\]
As $x_c^{-2}=c(1+O(c^{-1/2}))$, this proves \eqref{eq:lt-Gprime}.
At a nonreal zero, differentiation of
\[
 G(z)=\frac{\sin^2(\pi z)}{\pi^2}\bigl(1+S(z)^2\bigr)
\]
gives the exact identity
\[
 G'(z)=\frac{2}{\pi^2}\sin^2(\pi z)S(z)S'(z).
\]
Using $\sin^2(\pi z_c^\pm)=\pi^2x_c^2(1+O(x_c^2))$ and
Proposition~\ref{prop:lt-sheets}, we obtain
\[
 S'(z_c^\pm)=2(-1)^{c+1}x_c^{-4}(1+O(x_c)),
\]
which is \eqref{eq:lt-Sprime}. The error terms in these complex
derivative estimates are understood in modulus.
In particular, $S'(z_c^\pm)\ne0$. Thus $S$ is conformal locally;
the imaginary axis and unit circle meet orthogonally at $\pm i$, so
their inverse images do as well. Finally,
$$S'(z_c^\pm)/|S'(z_c^\pm)|=(-1)^{c+1}+O(c^{-1/2}) .$$
The tangent directions of the two inverse images consequently tend
to the vertical and horizontal directions, respectively.
\end{proof}

The zeros constructed above form the eventual canonical Family \((-i)\)
left tail described by the classification framework of Section~\ref{sec:classif}. The
TUCKE coordinate conventions are those of Section~\ref{subsec:analytdisc}. In that notation,
the corresponding generating minima are denoted \(x_C\); on the canonical
left tail, the local construction and integer indexing developed here
identify the relevant label with the canonical quasi-index \(c\), and we
therefore write \(x_c\). This identification supplies the family
terminology and the interpretation of \(c\) as the canonical quasi-index.
The existence, asymptotic, and local-geometric assertions above, however,
were proved directly from the local expansion of \(W\) at the origin and
do not depend on the global classification theory.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{rcccc}
\toprule
$c$ & $X_c$ & $Y_c$
& $2Y_c/X_c^4$ & $(x_c-X_c)/X_c^7$ \\
\midrule
20  & 0.23958909 & $1.32684343\times10^{-3}$
    & 0.80534424 & 0.20455646 \\
50  & 0.14704124 & $2.11833965\times10^{-4}$
    & 0.90629380 & 0.28143923 \\
100 & 0.10261157 & $5.24454773\times10^{-5}$
    & 0.94613411 & 0.31937005 \\
200 & 0.07194523 & $1.29743762\times10^{-5}$
    & 0.96851971 & 0.34241402 \\
500 & 0.04518950 & $2.05152260\times10^{-6}$
    & 0.98391204 & 0.35869400 \\
900 & 0.03358708 & $6.29467852\times10^{-7}$
    & 0.98926953 & 0.36433388 \\
\midrule
Limit & $0$ & $0$ & $1$ & $3/8$ \\
\bottomrule
\end{tabular}
\caption{Numerical illustration of the canonical
Family $(-i)$ left tail. Here
$z_c^+=X_c+iY_c$, and $x_c$ is its generating
real minimum. The normalized ratios approach
the limits predicted by Corollary~\ref{cor:lt-cusp}.
Ratios are computed from unrounded coordinates.}
\label{tab:left-tail-numerics}
\end{table}

\subsection{The exact sheet equation and convergent parametrization}
\label{sec:left-tail-germ}

Section~\ref{sec:left-tail-local} constructs and isolates the canonical
conjugate pairs. We now use their exact sheet signs to describe the entire
eventual tail by a single holomorphic germ.

Retain
\begin{equation}
 H(z):=z^2W(z)=\Gamma(1+z)+z,\qquad H(0)=1,
 \label{eq:lt-H-germ}
\end{equation}
and define, in a neighbourhood of $0$,
\begin{equation}
 A(z):=\frac{1}{\pi}\operatorname{arsinh}(\sin\pi z).
 \label{eq:lt-A-germ}
\end{equation}
Here $\operatorname{arsinh}$ is the holomorphic inverse of $\sinh$ at
$0$, normalized by $\operatorname{arsinh}(0)=0$ and
$\operatorname{arsinh}'(0)=1$. Thus $A$ is an odd holomorphic germ,
$A(z)=z+O(z^3)$, with real Taylor coefficients.

\begin{proposition}[Exact canonical branch identity]
\label{prop:lt-exact-branch}
For every sufficiently large integer $c$,
\begin{equation}
 W(z_c^+)-c=-iA(z_c^+)
          =-\frac{i}{\pi}\operatorname{arsinh}(\sin\pi z_c^+).
 \label{eq:lt-exact-branch}
\end{equation}
The conjugate lower tail satisfies
\begin{equation}
 W(z_c^-)-c=+iA(z_c^-).
 \label{eq:lt-exact-lower-branch}
\end{equation}
\end{proposition}

\begin{proof}
Put $w_c:=W(z_c^+)-c$. The localisation
\eqref{eq:lt-disc-estimates} from the proof of
Theorem~\ref{thm:lt-foundation} gives
\begin{equation}
 w_c=O(x_c)\longrightarrow0.
 \label{eq:lt-absolute-level}
\end{equation}
Proposition~\ref{prop:lt-sheets} and the integrality of $c$ imply
\[
 \sin(\pi w_c)=(-1)^c\sin(\pi W(z_c^+))
             =-i\sin(\pi z_c^+).
\]
On the other hand, the defining inverse identity for $\operatorname{arsinh}$
gives
\[
 \sin(-i\pi A(z))=-i\sinh(\pi A(z))=-i\sin(\pi z).
\]
Both $w_c$ and $-iA(z_c^+)$ tend to $0$. Since the derivative of
$w\mapsto\sin(\pi w)$ at $0$ is $\pi\ne0$, this map is injective
on a fixed neighbourhood of $0$. Hence \eqref{eq:lt-exact-branch}
holds exactly. This also explains the branch choice: the normalisation
\eqref{eq:lt-absolute-level} selects the inverse sine at $0$ and excludes
its other branches. Finally, Schwarz symmetry of $W$ and $A$ gives
\eqref{eq:lt-exact-lower-branch}.
\end{proof}

Put $t=c^{-1/2}$ and write $z=tZ$. For $t\ne0$ and $Z$ near $1$,
the identity $W(z)=H(z)/z^2$ rewrites
$W(z)-t^{-2}=-iA(z)$ as
\begin{equation}
 Z^2=H(tZ)+it^2Z^2A(tZ).
 \label{eq:lt-implicit-equation}
\end{equation}
Accordingly, define
\begin{equation}
 F(t,Z):=Z^2-H(tZ)-it^2Z^2A(tZ).
 \label{eq:lt-F}
\end{equation}
This function is holomorphic near $(0,1)$, including at $t=0$.
In particular,
\begin{equation}
 F(0,1)=1-H(0)=0,\qquad \partial_ZF(0,1)=2\ne0,
 \label{eq:lt-IFT-data}
\end{equation}
because
\[
 \partial_ZF(t,Z)=2Z-tH'(tZ)
       -it^2\bigl(2ZA(tZ)+tZ^2A'(tZ)\bigr).
\]

\begin{theorem}[Canonical holomorphic parametrization]
\label{thm:lt-holomorphic-parametrization}
There is a unique holomorphic germ $Z$ at $0$, with $Z(0)=1$,
satisfying \eqref{eq:lt-implicit-equation}. It has a representative
holomorphic on $|t|<\delta$ for some $\delta>0$, and for every
sufficiently large positive integer $c$,
\begin{equation}
 z_c^+=c^{-1/2}Z(c^{-1/2}).
 \label{eq:lt-convergent-parametrization}
\end{equation}
These are precisely the canonical upper zeros constructed in
Theorem~\ref{thm:lt-foundation}; in particular,
\begin{equation}
 \begin{gathered}
 G(z_c^+)=0,\qquad S(z_c^+)=(-1)^{c+1}i,\\
 W(z_c^+)-c=-iA(z_c^+).
 \end{gathered}
 \label{eq:lt-parametrized-identities}
\end{equation}
The Taylor expansion
\begin{equation}
 Z(t)=1+\sum_{m\geq1}q_mt^m
 \label{eq:lt-convergent-Z-series}
\end{equation}
converges absolutely on $|t|<\delta$ and locally uniformly there.
Consequently the exact identity
\begin{equation}
 z_c^+=c^{-1/2}\left(1+\sum_{m\geq1}q_mc^{-m/2}\right)
 \label{eq:lt-exact-convergent-series}
\end{equation}
holds for all sufficiently large integers $c$.
\end{theorem}

\begin{proof}
By \eqref{eq:lt-IFT-data}, the analytic implicit-function theorem gives
$\delta,\epsilon>0$ and a holomorphic function $Z(t)$, $Z(0)=1$,
such that, for every $|t|<\delta$, the equation $F(t,\cdot)=0$ has
exactly one solution in $|Z-1|<\epsilon$, namely $Z(t)$.
This proves existence and uniqueness of the normalised holomorphic germ.

To identify it with the already constructed zeros, set
$t_c:=c^{-1/2}$ and $\widehat Z_c:=z_c^+/t_c$.
Section~\ref{sec:left-tail-local} gives $\widehat Z_c\to1$;
indeed, $W(x_c)-c=O(x_c^4)$ and the Laurent expansion imply
$cx_c^2\to1$, while $z_c^+=x_c+O(x_c^4)$.
Proposition~\ref{prop:lt-exact-branch} gives
$F(t_c,\widehat Z_c)=0$. For sufficiently large $c$, the point
$(t_c,\widehat Z_c)$ belongs to the fixed implicit-function neighbourhood.
The pointwise uniqueness just established therefore implies
$\widehat Z_c=Z(t_c)$, proving
\eqref{eq:lt-convergent-parametrization} and
\eqref{eq:lt-parametrized-identities}.

Finally, holomorphy on a disc gives the stated convergence of the Taylor
series. Substitution of $t=t_c$ proves
\eqref{eq:lt-exact-convergent-series}. Thus the parametrization is
convergent near $0$, not merely a formal asymptotic expansion.
\end{proof}

The identification uses uniqueness of the solution of $F(t,\cdot)=0$
near $1$ for each small $t$. The Rouch\'e uniqueness in
Theorem~\ref{thm:lt-foundation} has already specified the geometric
sequence; no additional disc-containment argument is needed for $tZ(t)$.
After discarding a finite initial segment, we may therefore use
\eqref{eq:lt-convergent-parametrization} directly, with simplicity
supplied by Theorem~\ref{thm:lt-foundation}.

For the transition to Section~\ref{sec:left-tail-coefficients}, write
$H(z)=1+h_1z+h_2z^2+O(z^3)$, where $h_1=1-\gamma$.
Since $it^2Z^2A(tZ)=O(t^3)$, comparison through degree two gives
\begin{equation}
 Z(t)=1+\frac{h_1}{2}t+
       \left(\frac{h_1^2}{8}+\frac{h_2}{2}\right)t^2+O(t^3).
 \label{eq:lt-first-germ-coefficients}
\end{equation}
The general coefficient recursion and its arithmetic consequences are
developed in Section~\ref{sec:left-tail-coefficients}.

\begin{remark}
For the fixed sheet germ \(A\), the implicit-function argument uses only
the holomorphy of \(H\) near \(0\) together with \(H(0)=1\); this is
precisely the local mechanism underlying Theorem~\ref{thm:lt-holomorphic-parametrization}. In particular,
the construction is not specific to the higher Gamma coefficients.
\end{remark}

\begin{remark}[The mirror tail on the negative-real side]
\label{rem:mirror-tail}
The holomorphic germ \(Z\) of Theorem~\ref{thm:lt-holomorphic-parametrization} is defined for both positive
and negative sufficiently small values of \(t\). Hence, for every
sufficiently large positive integer \(c\), put
\[
\widetilde z_c^{+}
:=
-c^{-1/2}Z(-c^{-1/2}).
\]
Since \(t=-c^{-1/2}\) still satisfies \(t^{-2}=c\), equation~(25) gives
\[
W(\widetilde z_c^{+})-c=-iA(\widetilde z_c^{+}),
\]
and consequently
\[
G(\widetilde z_c^{+})=0,
\qquad
S(\widetilde z_c^{+})=(-1)^{c+1}i.
\]

Expansion of equation~(25) to the first non-real order gives
\[
\Im\!\bigl(tZ(t)\bigr)
=
\frac12 t^4+O(t^5).
\]
Thus
\[
\Re \widetilde z_c^{+}\sim-c^{-1/2},
\qquad
\Im \widetilde z_c^{+}\sim\frac12c^{-2}>0.
\]
The same holomorphic germ therefore produces an upper-half-plane tail
approaching \(0\) from the negative-real side; its conjugate gives the
corresponding lower tail.

This also identifies its eventual Gaussian location index. Since
\[
\phi_{-i}(z)=z+iW(z)-\frac12
\]
and \(W(\widetilde z_c^{+})=c-iA(\widetilde z_c^{+})\),
\[
\Re\phi_{-i}(\widetilde z_c^{+})
=
\Re\!\bigl(\widetilde z_c^{+}+A(\widetilde z_c^{+})\bigr)-\frac12
=
-\frac12-2c^{-1/2}+O(c^{-1}).
\]
Hence
\[
[\Re\phi_{-i}(\widetilde z_c^{+})]=-1
\]
for all sufficiently large \(c\). In the Gaussian-classification
terminology, this mirror tail therefore supplies the eventual
\(k=-1\) Family \((-i)\) states corresponding to the \(k=0\)
positive-real-side canonical tail.
\end{remark}
  
\subsection{All-orders geometry and arithmetic coefficients}
\label{sec:left-tail-coefficients}

Retain the convergent germs of Section~\ref{sec:left-tail-germ}, and write
\[
 H(z)=1+\sum_{m\geq1}h_mz^m,\qquad
 Z(t)=1+\sum_{m\geq1}q_mt^m,\qquad q_m=R_m+iI_m.
\]
We now pass from their holomorphic relation to the coefficient identities
that encode the arithmetic information in the real-part jet.
Throughout this section, put $z_c^+=r_c+iy_c$, with $y_c>0$.

\begin{proposition}[All-orders asymptotic expansions]
\label{prop:lt-all-orders}
For every fixed integer $N\geq1$,
\begin{align}
 z_c^+&=c^{-1/2}+\sum_{m=1}^{N}q_mc^{-(m+1)/2}
             +O_N\!\left(c^{-(N+2)/2}\right),
 \label{eq:lt-all-orders-complex}\\
 r_c&=c^{-1/2}+\sum_{m=1}^{N}R_mc^{-(m+1)/2}
             +O_N\!\left(c^{-(N+2)/2}\right),
 \label{eq:lt-all-orders-real}\\
 y_c&=\sum_{m=1}^{N}I_mc^{-(m+1)/2}
             +O_N\!\left(c^{-(N+2)/2}\right).
 \label{eq:lt-all-orders-imaginary}
\end{align}
Moreover, $I_1=I_2=0$, so for $N\geq3$ the last sum starts at $m=3$.
\end{proposition}

\begin{proof}
Theorem~\ref{thm:lt-holomorphic-parametrization} gives a Taylor series
convergent on a fixed disc about $0$. For each fixed $N$, its remainder
after degree $N$ is $O_N(t^{N+1})$. Multiplying by $t=c^{-1/2}$ and
taking real and imaginary parts proves the three expansions.
The coefficients $q_1,q_2$ are real by
\eqref{eq:lt-first-germ-coefficients}.
Thus these finite-order asymptotic expansions are truncations of the
convergent parametrization, with constants allowed to depend on $N$.
\end{proof}

\begin{proposition}[Triangularity of the Gamma coefficients]
\label{prop:lt-Gamma-triangularity}
We have $h_1=1-\gamma$. For every $m\geq2$,
\begin{equation}
 h_m=\frac{(-1)^m}{m}\zeta(m)
       +A_m\bigl(\gamma,\zeta(2),\ldots,\zeta(m-1)\bigr),
 \label{eq:lt-h-triangularity}
\end{equation}
where $A_m$ is a polynomial with rational coefficients, determined
universally by exponentiation of the log-Gamma series.
\end{proposition}

\begin{proof}
The classical convergent expansion, with the logarithm vanishing at $0$,
is
\begin{equation}
 \log\Gamma(1+z)=-\gamma z+
       \sum_{j\geq2}\frac{(-1)^j\zeta(j)}{j}z^j,
       \qquad |z|<1;
 \label{eq:lt-log-Gamma}
\end{equation}
see \cite[\S5.7(i)]{DLMF}.
Write its coefficients as $\ell_1=-\gamma$ and
$\ell_j=(-1)^j\zeta(j)/j$ for $j\geq2$.
In the coefficient of $z^m$ in
$\exp(\sum_{j\geq1}\ell_jz^j)$, the only contribution involving
$\ell_m$ is the linear term $\ell_mz^m$. Every product of at least
two positive-degree terms contributing to degree $m$ uses only
$\ell_1,\ldots,\ell_{m-1}$, with rational coefficients from the
exponential series. Since $H(z)=\Gamma(1+z)+z$, this proves
$h_1=1-\gamma$ and \eqref{eq:lt-h-triangularity}.
In particular, $\zeta(m)$ enters this coefficient construction for the
first time in $h_m$, linearly with coefficient $(-1)^m/m$.
\end{proof}

\begin{theorem}[Triangular recursion for the zero germ]
\label{thm:lt-q-triangularity}
For every $m\geq1$,
\begin{equation}
 \begin{gathered}
 \displaystyle
 q_m=\frac12h_m+Q_m(h_1,\ldots,h_{m-1};\pi^2), \\
 Q_m\in\mathbb Q[i,\pi^2][h_1,\ldots,h_{m-1}].
 \end{gathered}
 \label{eq:lt-q-triangularity}
\end{equation}
The polynomials $Q_m$ are universal for the fixed germ $A$.
More explicitly, if
\[
 Z_{<m}(t):=1+\sum_{j=1}^{m-1}q_jt^j,
\]
then, with $[t^m]$ denoting Taylor coefficient extraction,
\begin{equation}
 2q_m=[t^m]\left\{
 H(tZ_{<m})+it^2Z_{<m}^{\,2}A(tZ_{<m})-Z_{<m}^{\,2}
 \right\}.
 \label{eq:lt-explicit-q-recursion}
\end{equation}
\end{theorem}

\begin{proof}
The odd series $\operatorname{arsinh}(\sin u)$ has rational
coefficients, since both constituent Taylor series do. Therefore
\begin{equation}
 A(z)=\sum_{j\geq0}\alpha_j\pi^{2j}z^{2j+1},\qquad
 \alpha_j\in\mathbb Q,\qquad
 A(z)=z-\frac{\pi^2}{3}z^3+O(z^5).
 \label{eq:lt-A-coefficient-ring}
\end{equation}
Thus every coefficient of $A$ belongs to $\mathbb Q[\pi^2]$.

Compare coefficients of $t^m$ in
\eqref{eq:lt-implicit-equation}. The new coefficient $q_m$ enters
$Z^2$ as $2q_m$. In $H(tZ)$, changing $Z$ by $q_mt^m$
can affect only degrees $m+1$ and higher. Similarly, since the phase
term starts as $it^3Z^3$, that change affects its coefficients only
from degree $m+3$ onward. We may consequently replace $Z$ by
$Z_{<m}$ on the right and in all earlier contributions on the left,
giving \eqref{eq:lt-explicit-q-recursion}.

The term $h_m(tZ_{<m})^m$ contributes exactly $h_m$ at degree $m$,
because $Z_{<m}(0)=1$. Every other term uses only
$h_1,\ldots,h_{m-1}$, $q_1,\ldots,q_{m-1}$ and coefficients of $A$.
Starting with $q_1=h_1/2$, induction eliminates the earlier $q_j$
and proves \eqref{eq:lt-q-triangularity} in the stated coefficient ring.
The nonzero diagonal factor $1/2$ is therefore a consequence of the
coefficient equation itself.
\end{proof}

The first coefficients make this mechanism explicit:
\begin{equation}
 q_1=\frac{h_1}{2},\qquad
 q_2=\frac{h_1^2}{8}+\frac{h_2}{2},\qquad
 q_3=\frac{h_1h_2+h_3}{2}+\frac{i}{2}.
 \label{eq:lt-q123}
\end{equation}
These follow by comparing degrees one, two and three in the recursion;
in particular, $I_3=1/2$.
For the next two height coefficients, use
\[
 it^2Z^2A(tZ)=it^3Z^3-\frac{i\pi^2}{3}t^5Z^5+O(t^7).
\]
Taking imaginary parts through degrees four and five, with $h_j$ real
and $I_1=I_2=0$, gives
\[
 2I_4=\frac32h_1,\qquad
 2I_5+q_2=h_2+3q_2+\frac34h_1^2-\frac{\pi^2}{3}.
\]
Hence
\begin{equation}
 I_3=\frac12,\qquad I_4=\frac{3h_1}{4},\qquad
 I_5=\frac{h_1^2}{2}+h_2-\frac{\pi^2}{6}.
 \label{eq:lt-I345}
\end{equation}
Exponentiating \eqref{eq:lt-log-Gamma} through degree three also gives
\[
 h_2=\frac{\gamma^2+\zeta(2)}{2},\qquad
 h_3=-\frac{\gamma^3}{6}-\frac{\gamma\zeta(2)}{2}
                               -\frac{\zeta(3)}{3}.
\]
Substitution into \eqref{eq:lt-q123} and \eqref{eq:lt-I345}, using
$\pi^2=6\zeta(2)$ \cite[Eq.~25.6.1]{DLMF}, yields
\begin{align}
 r_c={}&c^{-1/2}+\frac{1-\gamma}{2}c^{-1}
       +\left(\frac{(1-\gamma)^2}{8}
              +\frac{\gamma^2}{4}+\frac{\zeta(2)}{4}\right)c^{-3/2}
       +O(c^{-2}),
 \label{eq:lt-explicit-real-expansion}\\
 y_c={}&\frac12c^{-2}+\frac{3(1-\gamma)}{4}c^{-5/2}
       +\frac{(1-\gamma)^2+\gamma^2-\zeta(2)}{2}c^{-3}
       +O(c^{-7/2}).
 \label{eq:lt-explicit-height-expansion}
\end{align}
Thus the initial geometry already exhibits $\gamma$ and $\zeta(2)$.

\begin{theorem}[Arithmetic triangularity of the real-part jet]
\label{thm:lt-real-arithmetic-triangularity}
We have
\begin{equation}
 R_1=\frac{1-\gamma}{2},
 \label{eq:lt-R1}
\end{equation}
and, for every $m\geq2$,
\begin{equation}
\displaystyle
 R_m=\frac{(-1)^m}{2m}\zeta(m)
       +B_m\bigl(\gamma,\zeta(2),\ldots,\zeta(m-1)\bigr),
 \label{eq:lt-R-arithmetic-triangularity}
\end{equation}
where $B_m$ is a universal polynomial with rational coefficients.
In this triangular coefficient construction, the first occurrence of
$\zeta(m)$ in the real-part jet has the nonzero diagonal coefficient
$(-1)^m/(2m)$.
\end{theorem}

\begin{proof}
Since all $h_j$ are real, taking real parts in
\eqref{eq:lt-q-triangularity} leaves $h_m/2$ as its new term.
By \eqref{eq:lt-h-triangularity}, this contributes
$(-1)^m\zeta(m)/(2m)$, while the remaining $h_j$ involve only
earlier arithmetic data. For $m\geq3$, every power of $\pi^2$
in the real part of $Q_m$ may be replaced by the corresponding power
of $6\zeta(2)$, which is already among those earlier data.
The resulting remainder polynomial has rational coefficients.

At $m=2$, the phase term has not yet entered, and
\eqref{eq:lt-q123} gives explicitly
\[
 R_2=\frac14\zeta(2)+\frac{\gamma^2}{4}
                         +\frac{(1-\gamma)^2}{8}.
\]
This establishes the claimed diagonal also in that case, with
$B_2$ depending only on $\gamma$. Finally, \eqref{eq:lt-R1}
follows from $q_1=h_1/2$.
\end{proof}

\begin{corollary}[Recursive recovery from real parts]
\label{cor:lt-real-jet-recovery}
The real-part asymptotic jet of the canonical non-real left tail
recursively determines
\[
 \gamma,\zeta(2),\zeta(3),\zeta(4),\ldots.
\]
More explicitly, the sequence $r_c$, with its canonical integer labels
$c$, determines its real coefficients successively by
\begin{equation}
 R_m=\lim_{c\to\infty}c^{(m+1)/2}
 \left(r_c-c^{-1/2}
       -\sum_{j=1}^{m-1}R_jc^{-(j+1)/2}\right),\qquad m\geq1,
 \label{eq:lt-R-extraction}
\end{equation}
where the sum is empty for $m=1$. Then
\begin{equation}
 \begin{split}
 \gamma&=1-2R_1,\\
 \zeta(m)&=(-1)^m2m\left[
 R_m-B_m\bigl(\gamma,\zeta(2),\ldots,\zeta(m-1)\bigr)
 \right],\qquad m\geq2.
 \end{split}
 \label{eq:lt-arithmetic-recovery}
\end{equation}
\end{corollary}

\begin{proof}
For each fixed $m$, apply \eqref{eq:lt-all-orders-real} with $N=m$.
After subtracting the preceding terms and multiplying by
$c^{(m+1)/2}$, the remainder is $O(c^{-1/2})$.
This proves \eqref{eq:lt-R-extraction}.
Equation \eqref{eq:lt-R1} determines $\gamma$; the nonzero diagonal
in \eqref{eq:lt-R-arithmetic-triangularity} then determines each
$\zeta(m)$ once the earlier values are known, giving
\eqref{eq:lt-arithmetic-recovery}.
\end{proof}

\noindent\textbf{Numerical illustration
(recovery of arithmetic constants).}
The inverse reconstruction of Corollary~\ref{cor:lt-real-jet-recovery} can
be illustrated using only the real parts
$X_c=\Re z_c^+$ of the canonical non-real zeros.

Put
\[
u_c:=c(X_c-c^{-1/2}).
\]
By Proposition~\ref{prop:lt-all-orders} and Theorem~\ref{thm:lt-real-arithmetic-triangularity},
\[
u_c=R_1+R_2c^{-1/2}+R_3c^{-1}
     +R_4c^{-3/2}+O(c^{-2}),
\]
where
\[
R_1=\frac{1-\gamma}{2},
\qquad
R_2=\frac{(1-\gamma)^2}{8}
    +\frac{\gamma^2}{4}+\frac{\zeta(2)}4.
\]

To accelerate convergence, define
\[
\widehat R_1(c):=
\frac{-u_c+14u_{4c}-56u_{16c}+64u_{64c}}{21}
\]
and
\[
\widehat R_2(c):=
\frac{\sqrt c}{3}
\left(2u_c-26u_{4c}+88u_{16c}-64u_{64c}\right).
\]
Cancellation of the intermediate powers of
$c^{-1/2}$ gives
\[
\widehat R_1(c)=R_1+O(c^{-2}),
\qquad
\widehat R_2(c)=R_2+O(c^{-3/2}).
\]
Consequently, the approximations
\[
\widehat\gamma_c:=1-2\widehat R_1(c),
\]
\[
\widehat\zeta_c(2):=
4\widehat R_2(c)-\widehat\gamma_c^2
-\frac{(1-\widehat\gamma_c)^2}{2}
\]
converge to $\gamma$ and $\zeta(2)$,
respectively.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{rcc}
\toprule
$c$ & $\widehat\gamma_c$
    & $\widehat\zeta_c(2)$ \\
\midrule
20   & 0.57716483 & 1.63809009 \\
50   & 0.57720676 & 1.64304195 \\
100  & 0.57721335 & 1.64423867 \\
200  & 0.57721507 & 1.64468059 \\
500  & 0.57721557 & 1.64486786 \\
900  & 0.57721563 & 1.64490621 \\
1000 & 0.57721564 & 1.64491022 \\
5000 & 0.57721566 & 1.64493187 \\
\midrule
Limit & 0.57721566 & 1.64493407 \\
\bottomrule
\end{tabular}
\caption{Numerical recovery of Euler's constant
$\gamma$ and $\zeta(2)$ from the real parts of
canonical Family $(-i)$ zeros. The four-scale
extrapolation uses the zeros indexed by
$c,4c,16c,64c$. All calculations use
high-precision unrounded zero coordinates.}
\label{tab:left-tail-arithmetic}
\end{table}

The numerical agreement illustrates the
triangular arithmetic recovery of
Theorem~\ref{thm:lt-real-arithmetic-triangularity} and Corollary~\ref{cor:lt-real-jet-recovery}.
In particular, neither constant is supplied
as an input to the extrapolation formulas.

\begin{remark}[Dependence on the absolute integer labels]
\label{rem:jet-label-gauge}
Corollary~\ref{cor:lt-real-jet-recovery} is a statement about the canonically labelled tail. The
absolute integer origin of the labels is essential for the higher
arithmetic coefficients.

Indeed, suppose the same geometric sequence is relabelled by
\[
c'=c+N,
\qquad N\in\mathbb Z.
\]
Writing the original real-part expansion as
\[
r_c
=
c^{-1/2}
+
R_1c^{-1}
+
R_2c^{-3/2}
+
O(c^{-2}),
\]
one obtains, in terms of \(c'\),
\[
r_{c'-N}
=
(c')^{-1/2}
+
R_1(c')^{-1}
+
\left(R_2+\frac N2\right)(c')^{-3/2}
+
O((c')^{-2}).
\]
Thus \(R_1\), and hence \(\gamma=1-2R_1\), is unchanged, whereas
\[
R_2\longmapsto R_2+\frac N2.
\]
Since the \(m=2\) instance of the triangular recovery has diagonal
coefficient \(1/4\), the value inferred for \(\zeta(2)\) would change by
\(2N\).

Accordingly, the reconstruction of
\(\zeta(2),\zeta(3),\ldots\) in Corollary~\ref{cor:lt-real-jet-recovery} presupposes the canonical
integer labels. The unlabelled problem, including recovery of the integer
gauge, is treated separately in Section~\ref{sec:left-tail-inverse}. Under the corresponding
Wilson gauge \(W_N=W+N\), one also has
\[
S_N=(-1)^N S,
\]
so the sheet-character reconstruction of Section~\ref{sec:left-tail-arithmetic} likewise uses the
canonical label origin.
\end{remark}
 
\subsection{Zero-cloud geometry}
\label{sec:left-tail-cloud}

We now regard the canonical tail as a geometric divisor accumulating at
$0$. Retain $z_c^+=r_c+iy_c$, with $y_c>0$.
Choose $c_0$ sufficiently large that all the preceding results hold,
the points $z_c^\pm$ are distinct, and their real parts are positive
and strictly decreasing. Put
\[
 \mathcal E_0:=\{z_c^+,z_c^-:c\geq c_0\},\qquad
 \ell_c:=\Re z_c^+-\Re z_{c+1}^+.
\]
The statements below concern this canonical cloud. Adding its limit
point $0$ does not change either of its dimensions.

\begin{theorem}[Fractal geometry of the canonical zero cloud]
\label{thm:lt-cloud-fractal}
The horizontal gaps satisfy
\begin{equation}
 \ell_c\sim\frac12c^{-3/2}.
 \label{eq:lt-cloud-gaps}
\end{equation}
The cloud has Hausdorff dimension $0$, whereas its lower and upper box
dimensions coincide:
\begin{equation}
 \dim_H\mathcal E_0=0,\qquad
 \underline{\dim}_B\mathcal E_0
 =\overline{\dim}_B\mathcal E_0
 = \frac23 .
 \label{eq:lt-cloud-dimensions}
\end{equation}
The gap zeta function
\begin{equation}
 \zeta_{\rm gap}(s):=\sum_{c\geq c_0}\ell_c^s,
 \qquad \ell_c^s:=\exp(s\log\ell_c),
 \label{eq:lt-gap-zeta}
\end{equation}
has abscissa of absolute convergence $2/3$.
Moreover, the reciprocal counting function, including both conjugates,
\begin{equation}
 N_{\rm rec}(R):=\#\{z\in\mathcal E_0:|z|^{-1}\leq R\},
 \label{eq:lt-reciprocal-count-definition}
\end{equation}
satisfies
\begin{equation}
 N_{\rm rec}(R)=2R^2+2(1-\gamma)R+O(1)
 \sim2R^2\qquad(R\to\infty).
 \label{eq:lt-reciprocal-count}
\end{equation}
\end{theorem}

\begin{proof}
The gap estimate is the real-part spacing proved in
Corollary~\ref{cor:lt-isolation}. Theorem~\ref{thm:lt-asymptotics}
also gives $r_c\asymp c^{-1/2}$ and $y_c=O(c^{-2})$.
Countability immediately implies the Hausdorff-dimension assertion.

Let $N_\varepsilon(\mathcal E_0)$ be the least number of squares of
side $\varepsilon$, with sides parallel to the coordinate axes, covering
the cloud. For the lower bound, choose
$N=\lfloor\kappa\varepsilon^{-2/3}\rfloor$, with a sufficiently small
fixed $\kappa>0$. From \eqref{eq:lt-cloud-gaps}, there is $b>0$ such
that $\ell_c\geq b c^{-3/2}$ for $c\geq c_0$; hence the upper points
with $c_0\leq c\leq N$ have successive horizontal separations greater
than $2\varepsilon$. Each covering square contains at most one of these
points, so $N_\varepsilon(\mathcal E_0)\gg\varepsilon^{-2/3}$.

For the upper bound, put $M=\lceil\varepsilon^{-2/3}\rceil$.
The points with $c\leq M$ require $O(M)$ squares. The remaining
conjugate tail lies in a rectangle of horizontal size $O(M^{-1/2})$
and vertical size $O(M^{-2})$. Since these sizes are respectively
$O(\varepsilon^{1/3})$ and $O(\varepsilon^{4/3})$, that rectangle
requires $O(\varepsilon^{-2/3})$ squares. Thus
\begin{equation}
 N_\varepsilon(\mathcal E_0)\asymp\varepsilon^{-2/3},
 \label{eq:lt-cloud-covering}
\end{equation}
which proves both box-dimension assertions. Adding $0$ changes the
covering number by at most one.

For $\sigma=\Re s$, the absolute values in \eqref{eq:lt-gap-zeta}
satisfy
\[
 |\ell_c^s|=\ell_c^\sigma\sim2^{-\sigma}c^{-3\sigma/2}.
\]
The series therefore converges absolutely exactly when $\sigma>2/3$.
The same horizontal gap scale accounts for this abscissa and for
the box dimension.

Finally, let $a:=1-\gamma$. The first two location terms in
\eqref{eq:lt-explicit-real-expansion}, together with
$y_c=O(c^{-2})$, give
\[
 |z_c^+|=c^{-1/2}+\frac a2c^{-1}+O(c^{-3/2}),\qquad
 u_c:=|z_c^+|^{-1}=\sqrt c-\frac a2+O(c^{-1/2}).
\]
For $f(u):=u^2+au$, it follows that $f(u_c)=c+O(1)$ uniformly.
As $f$ is strictly increasing for large positive $u$, the indices with
$u_c\leq R$ are bracketed between the cutoffs
$c\leq f(R)-K$ and $c\leq f(R)+K$ for some fixed $K$.
Their number is consequently $R^2+aR+O(1)$.
Each index contributes both conjugates at the same reciprocal radius,
proving \eqref{eq:lt-reciprocal-count}.
\end{proof}

\begin{remark}[Canonical products for the real
and non-real zero divisors]
\label{rem:prime-canonical-product}
The real prime divisor of $G$ admits an ordinary
Weierstrass product. Recall that every point of
$\mathcal P_1=\{1\}\cup\mathbb P$ is a zero of
multiplicity two. With the genus-one primary
factor
\[
E_1(u):=(1-u)e^u,
\]
define
\[
P_{\mathbb P}(z)
:=(1-z)^2
\prod_{p\in\mathbb P}
E_1\left(\frac{z}{p}\right)^2
=
(1-z)^2
\prod_{p\in\mathbb P}
\left(1-\frac{z}{p}\right)^2 e^{2z/p}.
\]
Since
\[
\log E_1(u)=-\frac{u^2}{2}+O(u^3)
\qquad (u\to0)
\]
and
\[
\sum_{p\in\mathbb P}\frac1{p^2}<\infty,
\]
the product converges locally uniformly on
$\mathbb C$. It defines an entire function
whose zeros are precisely the points of
$\mathcal P_1$, each with multiplicity two.

Thus $P_{\mathbb P}$ reproduces the complete
real zero divisor of $G$, although it does
not reproduce its non-real zeros. The quotient
\[
R_{\mathbb P}(z):=
\frac{G(z)}{P_{\mathbb P}(z)}
\]
extends holomorphically across every point
of $\mathcal P_1$ on the natural domain
$\Omega_G$, and has no real zeros there.

The contrast with the canonical non-real
left tail is instructive. The prime zeros
escape to infinity and admit a genus-one
product in $z$, whereas the canonical
non-real zeros accumulate at $0$ with
modulus asymptotic to $c^{-1/2}$.
Their corresponding product must therefore
be constructed in the reciprocal coordinate
$1/z$, as established by the reciprocal
canonical-product theorem below.
\end{remark}

The accumulation at $0$ precludes a nonzero entire function of $z$
with this divisor. For a canonical product we therefore pass to the
reciprocal coordinate $w=1/z$, in which the zeros $1/z_c^\pm$ tend
to infinity. Write $\alpha_c:=z_c^+$, so that
$z_c^-=\overline{\alpha_c}$, and define the primary factor
\begin{equation}
 E_2(u):=(1-u)\exp\!\left(u+\frac{u^2}{2}\right).
 \label{eq:lt-E2}
\end{equation}

\begin{theorem}[Reciprocal canonical product]
\label{thm:lt-reciprocal-product}
The canonical scale gives
\begin{equation}
 \sum_{c\geq c_0}|\alpha_c|^2=\infty,\qquad
 \sum_{c\geq c_0}|\alpha_c|^3<\infty.
 \label{eq:lt-product-summability}
\end{equation}
Thus genus two is the least standard primary-factor genus with
absolutely summable logarithmic remainders. The reciprocal product
\begin{equation}
 \displaystyle
 P_0(z):=\prod_{c\geq c_0}
       E_2\!\left(\frac{\alpha_c}{z}\right)
       E_2\!\left(\frac{\overline{\alpha_c}}{z}\right)
 \label{eq:lt-reciprocal-product}
\end{equation}
converges locally uniformly on $\mathbb C\setminus\{0\}$.
Its zeros are exactly $\mathcal E_0$, each simple, and $0$ is an
essential singularity of $P_0$.
\end{theorem}

\begin{proof}
Both assertions in \eqref{eq:lt-product-summability} follow from
$|\alpha_c|\asymp c^{-1/2}$. Near $u=0$ the logarithm normalized
to vanish there satisfies
\begin{equation}
 \log E_2(u)=-\sum_{m\geq3}\frac{u^m}{m},\qquad
 |\log E_2(u)|\leq C|u|^3\quad(|u|\leq\tfrac12).
 \label{eq:lt-primary-factor-bound}
\end{equation}
On a compact set $K\subset\mathbb C\setminus\{0\}$, put
$d:=\min_{z\in K}|z|>0$. For all sufficiently large $c$, the two
factor arguments have modulus at most $1/2$ uniformly on $K$, and
\[
 \sum_c\sup_{z\in K}
 \left(\left|\log E_2(\alpha_c/z)\right|
       +\left|\log E_2(\overline{\alpha_c}/z)\right|\right)
 \leq 2Cd^{-3}\sum_c|\alpha_c|^3<\infty,
\]
where the sum on the left is over that tail. Its logarithm therefore
converges locally uniformly, and its exponential is holomorphic and
nonvanishing. Multiplication by the finite initial product proves
the claimed convergence.

Each factor in \eqref{eq:lt-reciprocal-product} has one simple zero,
at its displayed $\alpha_c$ or $\overline{\alpha_c}$.
The nonvanishing tail proves that there are no other zeros and that
their multiplicities remain one, as in Theorem~\ref{thm:lt-foundation}.
The limit is not identically zero, since at any point outside the
displayed divisor its finite head and exponential tail are nonzero.

For completeness, conjugate pairing does not permit a lower genus:
$\Re(\alpha_c^2)=r_c^2-y_c^2\sim c^{-1}$.
For $E_1(u):=(1-u)e^u$, the paired logarithmic modulus at $z=i$ is
\[
 \log\left|E_1(\alpha_c/i)E_1(\overline{\alpha_c}/i)\right|
       =\Re(\alpha_c^2)+O(|\alpha_c|^3).
\]
Its sum diverges to $+\infty$. For genus zero, the paired factor
at $z=-1$ is $|1+\alpha_c|^2$, whose logarithm is
$2r_c+O(|\alpha_c|^2)\sim2c^{-1/2}$, again with divergent sum.

Finally, infinitely many zeros approach $0$. If its singularity were
removable, the identity theorem would force the extension to vanish
identically. A pole would make the function nonzero in a sufficiently
small punctured neighbourhood. Both are impossible, so $0$ is essential.
\end{proof}

The product is canonical in the reciprocal variable: explicitly,
$P_0(z)=Q(1/z)$, where the same logarithmic estimate shows that
$Q(w)=\prod_{c\geq c_0}E_2(\alpha_cw)E_2(\overline{\alpha_c}w)$
is entire and $Q(0)=1$.

\begin{theorem}[Complex-moment zeta function]
\label{thm:lt-complex-moment-zeta}
For $\Re s>2$, define
\begin{equation}
 \begin{gathered}
 \displaystyle
 \Xi_0(s):=\sum_{c\geq c_0}
          \bigl((z_c^+)^s+(z_c^-)^s\bigr),\\
 (z_c^\pm)^s:=\exp\!\bigl(s\operatorname{Log}z_c^\pm\bigr).
 \end{gathered}
 \label{eq:lt-Xi-definition}
\end{equation}
using the principal logarithm on the right half-plane.
The series converges absolutely and locally uniformly there and admits
the meromorphic continuation
\begin{equation}
 \displaystyle
 \Xi_0(s)=2\zeta\!\left(\frac s2\right)
       +(1-\gamma)s\zeta\!\left(\frac{s+1}{2}\right)+H_0(s),
 \label{eq:lt-Xi-continuation}
\end{equation}
where $H_0$ is holomorphic on $\Re s>0$.
The only poles in this half-plane are the simple poles at $2$ and $1$,
with residues
\begin{equation}
 \operatorname*{Res}_{s=2}\Xi_0(s)=4,\qquad
 \operatorname*{Res}_{s=1}\Xi_0(s)=2(1-\gamma).
 \label{eq:lt-Xi-residues}
\end{equation}
\end{theorem}

\begin{proof}
Put $a:=1-\gamma$. The first two terms of the location expansion give
\[
 z_c^\pm=c^{-1/2}\left(1+\frac a2c^{-1/2}+O(c^{-1})\right),
\]
so the defining series converges absolutely and locally uniformly for
$\Re s>2$. On every compact set $K$ of $s$-values, expansion of
the principal logarithm and exponential gives uniformly
\begin{equation}
 \begin{gathered}
 (z_c^+)^s+(z_c^-)^s
   =2c^{-s/2}+as\,c^{-(s+1)/2}+e_c(s),\\
 |e_c(s)|\leq C_Kc^{-(\Re s+2)/2}.
 \end{gathered}
 \label{eq:lt-moment-remainder}
\end{equation}
Each $e_c$ is entire in $s$. Its sum converges locally uniformly on
$\Re s>0$, because on every compact subset the exponent in the bound
is uniformly greater than one. Hence
\begin{align*}
 H_0(s):={}&\sum_{c\geq c_0}e_c(s)\\
 &-2\sum_{c=1}^{c_0-1}c^{-s/2}
     -as\sum_{c=1}^{c_0-1}c^{-(s+1)/2}
\end{align*}
is holomorphic there; the two finite corrections are entire.
Summing \eqref{eq:lt-moment-remainder} first on $\Re s>2$
proves \eqref{eq:lt-Xi-continuation}, and the classical continuation
of $\zeta$ extends it meromorphically to $\Re s>0$.

The Riemann zeta function has its unique simple pole at $1$, with
residue $1$; see \cite[\S25.2(i)]{DLMF}. The affine arguments
$s/2$ and $(s+1)/2$ each supply a factor of $2$ to the corresponding
residue. This yields \eqref{eq:lt-Xi-residues}. Both residues are
nonzero, since $0<\gamma<1$.
\end{proof}

The two poles record the leading $c^{-1/2}$ scale and its first
correction involving Euler's constant. The product and moment
constructions are also related directly: if
$r_0:=\sup_{c\geq c_0}|\alpha_c|$, then for $|z|>r_0$,
\begin{equation}
 \log P_0(z)=-\sum_{m\geq3}\frac{\Xi_0(m)}{m z^m},
 \label{eq:lt-product-moments}
\end{equation}
with the logarithm tending to $0$ at infinity. This follows from
\eqref{eq:lt-primary-factor-bound} by absolute interchange of the
two sums.

\begin{remark}
The gap zeta function measures successive horizontal separations,
whereas $\Xi_0$ takes complex moments of the positions themselves.
The radial convention based on $|z_c^\pm|^{2s}$ has leading poles at
$1$ and $1/2$; it is a different normalization and is not used here.
\end{remark}

\subsection{Arithmetic carried by the tail}
\label{sec:left-tail-arithmetic}

The arithmetic functions appearing in this section are classical
consequences of the Gamma coefficients; no new identities for
\(\eta\), \(\zeta\), or the prime-zeta function are claimed here. The
point is instead inverse-geometric. Once the canonical integer labels
are fixed, the non-real zero geometry determines these classical
arithmetic quantities through explicit reconstruction maps, without
using the positive-real zeros of \(G\) as input.

There are two distinct channels. The sheet signs together with the
canonical labels \(c\) encode an alternating Dirichlet series, while
the canonically labelled real-part asymptotic jet determines the
integer zeta values and, through them, the ordered rational primes. We use Proposition~\ref{prop:lt-sheets} and
Corollary~\ref{cor:lt-real-jet-recovery} as established inputs.

\begin{theorem}[Sheet-character Dirichlet series]
\label{thm:lt-sheet-character}
For $\Re s>0$, the series
\begin{equation}
 E_G(s):=\sum_{c\geq c_0}\frac{-iS(z_c^+)}{c^s}
 \label{eq:lt-EG-definition}
\end{equation}
converges locally uniformly and satisfies
\begin{equation}
 \displaystyle
 E_G(s)=\eta(s)-\sum_{1\leq c<c_0}\frac{(-1)^{c+1}}{c^s},
 \label{eq:lt-EG-eta}
\end{equation}
where
\begin{equation}
 \eta(s)=\sum_{c\geq1}\frac{(-1)^{c+1}}{c^s}
         =(1-2^{1-s})\zeta(s).
 \label{eq:lt-eta-zeta}
\end{equation}
The expression \((1-2^{1-s})\zeta(s)\) has the removable value \(\eta(1)=\log2\) at \(s=1\).

This encoding uses the non-real sheet signs and canonical labels alone.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:lt-sheets} gives
$-iS(z_c^+)=(-1)^{c+1}$ for $c\geq c_0$.
To justify convergence, put \\
$A_M(u):=\sum_{M\leq c\leq u}(-1)^{c+1}$, so that $|A_M(u)|\leq1$.
For integers $N\geq M\geq1$, Abel summation gives
\[
 \sum_{c=M}^{N}(-1)^{c+1}c^{-s}
   =A_M(N)N^{-s}+s\int_M^N A_M(u)u^{-s-1}\,du.
\]
Consequently, if $K\subset\{\Re s>0\}$ is compact,
$\sigma_K:=\min_K\Re s>0$ and $B_K:=\max_K|s|$, then
\[
 \sup_{s\in K}\left|\sum_{c=M}^{N}(-1)^{c+1}c^{-s}\right|
       \leq\left(1+\frac{B_K}{\sigma_K}\right)M^{-\sigma_K}.
\]
This proves the uniform Cauchy property on $K$, hence local uniform
convergence and holomorphy. Removing the finite initial sum gives
\eqref{eq:lt-EG-eta} directly.

For \(\Re s>1\), absolute convergence permits separation into odd and even terms:
\[
\eta(s)
=
\sum_{c\ge1}c^{-s}
-
2\sum_{c\ge1}(2c)^{-s}
=
\bigl(1-2^{1-s}\bigr)\zeta(s).
\]
Both sides are holomorphic on \(\Re s>0\) after filling the removable value at \(s=1\), so the identity extends throughout that half-plane by analytic continuation. At \(s=1\),
\[
\eta(1)=\log 2.
\]
\end{proof}

Let $\mathbb P$ denote the rational primes and, for $\Re s>1$, define
\begin{equation}
 P_{\rm pr}(s):=\sum_{p\in\mathbb P}p^{-s}.
 \label{eq:lt-prime-zeta-definition}
\end{equation}
We write $\log\zeta(s)$ for the holomorphic logarithm supplied by the
Euler product, normalized to be real for real $s>1$. 
In this subsection, $\mu$ denotes the
classical M\"obius function, rather than
the Family invariant of Section~\ref{sec:classif}. Its coefficients can be
computed by the divisor recurrence
\[
 \mu(1)=1,\qquad
 \mu(k)=-\sum_{\substack{d\mid k\\d<k}}\mu(d)\quad(k>1),
\]
so forming them requires only integer divisibility, without a supplied
enumeration of the primes.

For background on the prime zeta function and its relation to the
Riemann zeta function, see \cite{Froberg1968}.

\begin{proposition}[Prime-zeta moments from the left-tail jet]
\label{prop:lt-prime-zeta-moments}
For $\Re s>1$,
\begin{equation}
 \begin{gathered}
 \log\zeta(s)=\sum_{r\geq1}\frac{1}{r}P_{\rm pr}(rs),\\
 \displaystyle
 P_{\rm pr}(s)=\sum_{k\geq1}\frac{\mu(k)}{k}\log\zeta(ks).
 \end{gathered}
 \label{eq:lt-prime-zeta-inversion}
\end{equation}
Both series converge absolutely and locally uniformly on that half-plane.
In particular, for every integer $m\geq2$,
\begin{equation}
 \displaystyle
 P_{\rm pr}(m)=\sum_{k\geq1}\frac{\mu(k)}{k}\log\zeta(km).
 \label{eq:lt-integer-prime-moments}
\end{equation}
Thus the canonically labelled real-part jet determines all the integer
moments $P_{\rm pr}(2),P_{\rm pr}(3),\ldots$.
\end{proposition}

\begin{proof}
The Euler product \cite[Eq.~25.2.11]{DLMF} gives
\[
 \log\zeta(s)=\sum_{p\in\mathbb P}\sum_{r\geq1}\frac{p^{-rs}}{r}
             =\sum_{r\geq1}\frac{P_{\rm pr}(rs)}{r}.
\]
These sums converge absolutely and locally uniformly: if
$\Re s\geq\sigma_0>1$, their absolute sum is at most
$\sum_p p^{-\sigma_0}/(1-p^{-\sigma_0})<\infty$.

For real $u\geq\sigma_0>1$, integral comparison yields
\[
 0<\log\zeta(u)\leq\zeta(u)-1
    \leq2^{-u}\left(1+\frac{2}{u-1}\right)
    \leq C_{\sigma_0}2^{-u},
\]
where $C_{\sigma_0}:=1+2/(\sigma_0-1)$.
The Euler logarithm therefore satisfies, uniformly for
$\Re s\geq\sigma_0$,
\[
 |\log\zeta(ks)|\leq\log\zeta(k\Re s)
                   \leq C_{\sigma_0}2^{-k\sigma_0}.
\]
Since $|\mu(k)|\leq1$, this proves the required convergence of the
M\"obius series. It also justifies the double-sum rearrangement, because
\[
 \sum_{k,r\geq1}\frac{|\mu(k)|}{kr}|P_{\rm pr}(krs)|
 \leq\sum_{k\geq1}\frac{|\mu(k)|}{k}\log\zeta(k\sigma_0)<\infty.
\]
Grouping by $d=kr$ now gives
\begin{align*}
 \sum_{k\geq1}\frac{\mu(k)}{k}\log\zeta(ks)
 &=\sum_{d\geq1}\frac{P_{\rm pr}(ds)}{d}\sum_{k\mid d}\mu(k)\\
 &=P_{\rm pr}(s),
\end{align*}
using $\sum_{k\mid d}\mu(k)=1$ for $d=1$ and $0$ otherwise.
For integer $m\geq2$, the same bound gives
$\log\zeta(km)\leq3\,2^{-km}$.
Corollary~\ref{cor:lt-real-jet-recovery} supplies every value
$\zeta(km)$ appearing in \eqref{eq:lt-integer-prime-moments},
which proves the integer-moment recovery assertion.
\end{proof}

\begin{theorem}[Recursive recovery of the prime divisor]
\label{thm:lt-prime-recovery}
Let $2=p_1<p_2<p_3<\cdots$ be the ordered rational primes.
Their integer moments determine the first prime by
\begin{equation}
 p_1=\lim_{m\to\infty}P_{\rm pr}(m)^{-1/m}.
 \label{eq:lt-first-prime-recovery}
\end{equation}
More generally, once $p_1,\ldots,p_{r-1}$ have been recovered, put
\begin{equation}
 T_r(m):=P_{\rm pr}(m)-\sum_{j<r}p_j^{-m}.
 \label{eq:lt-prime-moment-tail}
\end{equation}
Then
\begin{equation}
 \displaystyle p_r=\lim_{m\to\infty}T_r(m)^{-1/m}.
 \label{eq:lt-recursive-prime-recovery}
\end{equation}
The limits are taken through integers $m\geq2$ and use positive real roots.
\end{theorem}

\begin{proof}
For fixed $r$, the exact moment identity gives
\[
 \begin{gathered}
 T_r(m)=\sum_{j\geq r}p_j^{-m}
       =p_r^{-m}(1+\varepsilon_{r,m}),\\
 \varepsilon_{r,m}:=\sum_{j>r}\left(\frac{p_r}{p_j}\right)^m.
 \end{gathered}
\]
Every integer $p_j$ in the last sum is at least $p_r+1$.
Consequently, for $m\geq2$,
\begin{align*}
 0\leq\varepsilon_{r,m}
 &\leq p_r^m\sum_{n=p_r+1}^{\infty}n^{-m}\\
 &\leq\left(\frac{p_r}{p_r+1}\right)^m
           \left(1+\frac{p_r+1}{m-1}\right)\longrightarrow0.
\end{align*}
It follows that
$T_r(m)^{-1/m}=p_r(1+\varepsilon_{r,m})^{-1/m}\to p_r$.
For $r=1$ the subtracted sum is empty, giving
\eqref{eq:lt-first-prime-recovery}.
\end{proof}

\begin{corollary}[Prime recovery from non-real geometry]
\label{cor:lt-prime-measure-recovery}
The canonically labelled real-part asymptotic jet of the upper non-real
left tail determines the locally finite prime counting measure
\begin{equation}
 \nu_{\rm pr}:=\sum_{p\in\mathbb P}\delta_p,
 \label{eq:lt-prime-counting-measure}
\end{equation}
where $\delta_p$ is the unit point mass at $p$.
Equivalently, it determines the ordered prime set $2,3,5,7,\ldots$.
Only the non-real zero locations and their canonical integer labels are
used; positive-real zeros of $G$ are not input to the reconstruction.
\end{corollary}

\begin{proof}
Corollary~\ref{cor:lt-real-jet-recovery} recovers the values
$\zeta(m)$ for all integers $m\geq2$.
Proposition~\ref{prop:lt-prime-zeta-moments} then recovers
$P_{\rm pr}(m)$ at those integers, and
Theorem~\ref{thm:lt-prime-recovery} recovers each $p_r$ in order.
The resulting measure is locally finite since its support is a subset
of the positive integers. None of these steps uses a positive-real zero
of $G$.
\end{proof}

After this reconstruction, the independent statement from Section~\ref{sec:mainintro},
\[
 Z(G)\cap\mathbb R_{>0}=\{1\}\cup\mathbb P,
\]
identifies the recovered primes with the prime part of that real zero
set. This identification is a consequence of comparing the two results,
not a premise of the recovery.

The two arithmetic channels are thus separate. With the canonical
labels understood, they are
\[
 \{-iS(z_c^+)\}_{c\geq c_0}\longrightarrow\eta(s),
\]
and
\[
 \begin{aligned}
 \{\Re z_c^+\}_{c\geq c_0}
 &\xrightarrow{\text{complete asymptotic jet}}
 \{\zeta(m)\}_{m\geq2}\\
 &\longrightarrow\{P_{\rm pr}(m)\}_{m\geq2}
 \longrightarrow\mathbb P.
 \end{aligned}
\]
The first uses sheet signs; the second uses positions through their
real-part jet and the resulting integer moments.

\subsection{Inverse rigidity}
\label{sec:left-tail-inverse}

Exact locations give a direct sampled-value reconstruction of the
analytic germ. We first retain the canonical labels, then discard their absolute
origin, and finally retain only the embedded non-real zero set near $0$.
Throughout, $A$ is the principal holomorphic germ defined in
\eqref{eq:lt-A-germ}. A determination of a germ means uniqueness on
some neighbourhood of $0$; a global conclusion will always specify
the continuation class.

\begin{theorem}[Labelled sampled-value rigidity]
\label{thm:lt-labelled-rigidity}
The exact labelled canonical upper tail $(c,z_c^+)$ determines the
holomorphic germ $H$ at $0$. Its sampled values are
\begin{equation}
 \begin{aligned}
 H(z_c^+)&=(z_c^+)^2\left(c-iA(z_c^+)\right)\\
 &=(z_c^+)^2\left(c-\frac{i}{\pi}
       \operatorname{arsinh}(\sin(\pi z_c^+))\right).
 \end{aligned}
 \label{eq:lt-labelled-samples}
\end{equation}
\end{theorem}

\begin{proof}
Multiply the exact branch identity of
Proposition~\ref{prop:lt-exact-branch} by $(z_c^+)^2$.
The sampling points are distinct and tend to $0$.
Any two holomorphic germs with these sampled values therefore agree
by the identity theorem: their accumulation point is interior to the
domain of $H$, even though it is a puncture for $W$ and $G$.
\end{proof}

\begin{corollary}[Recovery of the Wilson--Gamma system]
\label{cor:lt-labelled-system}
The labelled samples determine
\begin{equation}
 W(z)=\frac{H(z)}{z^2},\qquad \Gamma(z)=zW(z)-1,
 \label{eq:lt-labelled-system}
\end{equation}
as meromorphic germs, and hence determine $S$ and $G$ on their local
analytic loci. If two candidate Wilson germs compatible with the same
labelled samples have meromorphic
continuations to one connected domain $D$ containing a punctured
neighbourhood of $0$, those continuations coincide on $D$.
\end{corollary}

\begin{proof}
The displayed identities and the definitions of $S,G$ give local
recovery. The meromorphic identity theorem gives uniqueness on $D$.
For the actual Gamma system such continuation exists independently;
local rigidity alone does not assert continuation of an arbitrary germ.
\end{proof}

\noindent\textit{The integer gauge.}
For every $N\in\mathbb Z$, put $W_N=W+N$ and $H_N=H+Nz^2$.
Directly,
\begin{equation}
 H_N(0)=1,\qquad S_N=(-1)^NS,\qquad G_N=G,
 \label{eq:lt-integer-gauge}
\end{equation}
and
\[
 W_N(z_c^+)-(c+N)=W(z_c^+)-c.
\]
Thus an integer translation of all labels preserves the point locations
and $G$ exactly. Absolute labels fix a representative of $W$;
unlabelled locations cannot distinguish these representatives.
The apparent reflection $W\mapsto-W+N$ is excluded by the
normalization $H(0)=1$, since it would give $H(0)=-1$.

\medskip
\noindent\textit{Second-order gauge fixing in the Gamma specialization.}
The integer gauge can already be fixed locally at second order if the
known Gamma normalization is imposed. Write
\[
H(z)=1+h_1z+h_2z^2+O(z^3).
\]
Under
\[
H_N(z)=H(z)+Nz^2
\]
the coefficients transform by
\[
h_1^{(N)}=h_1,
\qquad
h_2^{(N)}=h_2+N.
\]
For the Gamma specialization,
\[
h_1=1-\gamma
\]
and
\[
h_2
=
\frac{\gamma^2+\zeta(2)}{2}
=
\frac{\gamma^2}{2}+\frac{\pi^2}{12}.
\]
Thus \(h_1\) first determines \(\gamma\), independently of the integer
gauge, and among the integer translates there is exactly one value of
\(h_2\) satisfying the displayed Gamma identity. Hence the
Gamma-specialized integer gauge may already be selected from the
second-order germ.

This provides a local alternative to the recurrence criterion used in
Theorem~\ref{thm:lt-direct-cloud-transform} when one is willing to use the known second Gamma
coefficient as structural input. It does not remove the integer
ambiguity for a general normalized candidate.

For the comparison arguments below, a \emph{normalized candidate}
means a real-symmetric holomorphic germ $H_*$ with $H_*(0)=1$;
put $W_*=H_*/z^2$ and define $S_*,G_*$ as in Section~\ref{sec:mainintro}.
Its canonical upper branch is
\[
 \begin{gathered}
 z_{*,c}^+=tZ_*(t),\qquad t=c^{-1/2},\\
 Z_*^2=H_*(tZ_*)+it^2Z_*^2A(tZ_*),\qquad Z_*(0)=1.
 \end{gathered}
\]
The implicit-function argument of Section~\ref{sec:left-tail-germ}
applies unchanged. At integer levels its equation gives
\[
 W_*(z_{*,c}^+)-c=-iA(z_{*,c}^+),\qquad
 G_*(z_{*,c}^+)=0,\qquad S_*(z_{*,c}^+)=(-1)^{c+1}i.
\]
The coefficient comparison in
\eqref{eq:lt-q123}, with real coefficients of $H_*$, gives
$\Im(tZ_*(t))=t^4/2+O(t^5)$ for positive $t$.
This small amount of generality is needed to compare possible
reconstructions; it invokes no global classification.

\begin{proposition}[Puncture-local quantization]
\label{prop:lt-local-quantization}
For every sufficiently small non-real zero $z$ of $G$, there are unique
$c\in\mathbb Z$ and $\eta\in\{\pm1\}$ such that
\begin{equation}
 W(z)-c=-\eta iA(z),\qquad S(z)=\eta(-1)^{c+1}i.
 \label{eq:lt-local-quantization}
\end{equation}
Along any sequence of such zeros tending to $0$,
\begin{equation}
 |c|\longrightarrow\infty,\qquad cz^2\longrightarrow1.
 \label{eq:lt-four-ray-limit}
\end{equation}
Consequently the possible asymptotic rays, after passage to a
subsequence, are $z\sim\pm c^{-1/2}$ for $c>0$ and
$z\sim\pm i|c|^{-1/2}$ for $c<0$.
The same assertions hold for every normalized candidate.
\end{proposition}

\begin{proof}
Factorization at a non-real zero gives
$\sin(\pi W(z))=\sigma i\sin(\pi z)$, where $\sigma=\pm1$.
Writing $W(z)=u+iv$, use
\[
 |\sin(\pi(u+iv))|^2=\sin^2(\pi u)+\sinh^2(\pi v)
\]
to obtain $|v|+\operatorname{dist}(u,\mathbb Z)=O(|z|)$.
There is therefore a unique nearby integer $c$, with
$W(z)-c=O(|z|)$. Put $\eta=-\sigma(-1)^c$.
The inverse sine at $0$, exactly as in
Proposition~\ref{prop:lt-exact-branch}, gives
$W(z)-c=-\eta iA(z)$. This also proves uniqueness of $\eta$,
since $A(z)\ne0$ for small nonzero $z$.
Multiplication by $z^2$ yields
\[
 cz^2=H(z)+\eta iz^2A(z)\longrightarrow1.
\]
It implies both $|c|\to\infty$ and the stated ray alternatives.
Only holomorphy and $H(0)=1$ were used, so the proof also applies
to the candidates.
\end{proof}

\begin{theorem}[Intrinsic quartic-horn recognition]
\label{thm:lt-intrinsic-horn}
For every fixed $0<a<1/2<b$, there are $\delta>0$ and an integer $C$
such that
\begin{equation}
 \displaystyle
 Z(G)\cap\{x+iy:0<x<\delta,\ ax^4<y<bx^4\}
       =\{z_c^+:c\geq C\}.
 \label{eq:lt-intrinsic-horn}
\end{equation}
In particular, $a=1/4$ and $b=3/4$ give the selector in Figure~\ref{fig:quarts}.
The equality is one of unlabelled embedded point sets. The same
recognition holds for the canonical upper tail of each normalized
candidate.
\end{theorem}

\begin{proof}
Write $W(z)=z^{-2}+h_1z^{-1}+B(z)$, where $h_1=1-\gamma$ and
$B$ is real-symmetric and holomorphic. Uniformly for
$z=x+iy$ with $0<y\leq bx^4$,
$\Im B(x+iy)=O(y)$, as follows by integrating $B'$ vertically
from the real axis. Hence
\begin{equation}
 \begin{split}
 \Im W(x+iy)
 &=-\frac{2xy}{(x^2+y^2)^2}-\frac{h_1y}{x^2+y^2}+O(y)\\
 &=-2yx^{-3}(1+O(x))<0
 \end{split}
 \label{eq:lt-horn-imaginary-sign}
\end{equation}
for sufficiently small $x$. The factor $y$ in every error makes
this uniform even arbitrarily close to the real axis.
Also $\Re A(x+iy)=x+O(x^3)>0$.
For a zero in this low horn, \eqref{eq:lt-local-quantization} gives
$\Im W=-\eta\Re A$, forcing $\eta=+1$.
Since $z/x\to1$, \eqref{eq:lt-four-ray-limit} then forces
$c>0$ and $z\sqrt c\to1$.
The point $(c^{-1/2},z\sqrt c)$ lies in the fixed
implicit-function neighbourhood of Section~\ref{sec:left-tail-germ};
its pointwise uniqueness identifies $z$ with $z_c^+$.
Thus every sufficiently small zero in the low horn is canonical.

Conversely, Corollary~\ref{cor:lt-cusp} gives
$\Im z_c^+/(\Re z_c^+)^4\to1/2$, so every sufficiently late
canonical point satisfies both vertical horn inequalities.
The real parts are eventually strictly decreasing by
Corollary~\ref{cor:lt-isolation}. Choose $C$ sufficiently large and
then choose $\delta$ between $\Re z_C^+$ and $\Re z_{C-1}^+$,
below the preceding exclusion threshold. This gives the literal
suffix equality \eqref{eq:lt-intrinsic-horn}.
For a normalized candidate the same proof uses real $h_1$, the
upper quartic scale established above, and
$\frac{d}{dt}\Re(tZ_*(t))=1+O(t)>0$.
\end{proof}

\noindent\textit{Intrinsic order.}
For any canonical germ $Z_*$, the real-analytic function
$t|Z_*(t)|$ on the positive real axis has derivative $1+O(t)>0$
near $0$. Thus $|z_{*,c}^+|$ strictly decreases, and
$|1/z_{*,c}^+|$ strictly increases, for all sufficiently large $c$.
The unlabelled tail consequently has an intrinsic eventual order.
Two such tails agree as \emph{set germs at $0$} if their intersections
with some sufficiently small punctured disc agree; equivalently, they
agree after deletion of finite heads.

\begin{theorem}[Unlabelled canonical-tail rigidity]
\label{thm:lt-unlabelled-rigidity}
Let $H_1,H_2$ be normalized candidates. Their canonical upper tails
agree as unlabelled set germs at $0$ if and only if, for some
$N\in\mathbb Z$,
\begin{equation}
 H_2=H_1+Nz^2,\qquad W_2=W_1+N.
 \label{eq:lt-sharp-gauge-rigidity}
\end{equation}
In that case $G_2=G_1$ as punctured germs. Integer translation is
therefore the complete ambiguity.
\end{theorem}

\begin{proof}
By the intrinsic order, equal tail set germs have suffixes satisfying
\[
 z_k:=z^{(1),+}_{C_1+k}=z^{(2),+}_{C_2+k},\qquad k=0,1,\ldots.
\]
Put $N=C_2-C_1$. Their exact branch identities imply
$W_2(z_k)-W_1(z_k)=N$.
Thus $H_2-H_1-Nz^2$ is holomorphic at $0$ and vanishes on the
distinct points $z_k\to0$. The identity theorem proves
\eqref{eq:lt-sharp-gauge-rigidity}, and
\eqref{eq:lt-integer-gauge} gives $G_2=G_1$.

Conversely, suppose $W_2=W_1+N$. At $z=z_c^{(1),+}$,
\[
 W_2(z)-(c+N)=-iA(z),\qquad z\sqrt{c+N}\longrightarrow1.
\]
The fixed implicit-function uniqueness for $H_2$ gives
$z=z_{c+N}^{(2),+}$ for all sufficiently large $c$.
Their unlabelled tail germs therefore agree.
\end{proof}

\noindent\textit{Continuation.}
If $W_1,W_2$ continue meromorphically to one connected domain $D$
containing a punctured neighbourhood of $0$, the meromorphic identity
theorem gives $W_2=W_1+N$ throughout $D$. Consequently $G_2=G_1$
on their common analytic locus. This clause concerns continuation of
$W$; $G$ can have essential singularities at poles of $W$.

\begin{corollary}[The unlabelled non-real divisor determines the prime divisor]
\label{cor:lt-raw-cloud-rigidity}
Let $\mathscr D$ be the embedded non-real zero set of the actual
Gamma-specialized $G$ in an arbitrarily small punctured neighbourhood
of $0$, with no additional markings. Among normalized real-symmetric
candidates with the same non-real zero-set germ, these locations determine the
canonical upper tail intrinsically, determine $W$ modulo
$\mathbb Z$, and determine $G$ exactly as a punctured germ.
Within the natural meromorphic continuation class for $W$ on
$\mathbb C$, they determine $G$ on $\Omega_G$ and hence its
positive-real zero set $\{1\}\cup\mathbb P$.
\end{corollary}

\begin{proof}
Apply the fixed horn $x^4/4<y<3x^4/4$ to the point set.
Theorem~\ref{thm:lt-intrinsic-horn}, for each candidate, selects
its canonical upper tail. Theorem~\ref{thm:lt-unlabelled-rigidity}
then gives $W$ modulo integers and $G$ exactly; the continuation
clause gives the global conclusion in the stated class.
Only after $G$ has been recovered do we apply Section~\ref{sec:mainintro}'s
independent real-zero theorem to identify $\{1\}\cup\mathbb P$.
No positive-real zero is input to this reconstruction.
\end{proof}

The raw input in this corollary consists solely of point locations in
the given complex coordinate near the marked puncture $0$.
No labels, sheet values, multiplicities, conjugate-pair markings,
generating minima, or unit-level curves are supplied.
We next specify a reconstruction of the full prime-zeta function from
the same data, rather than only the integer moments obtained in
Section~\ref{sec:left-tail-arithmetic}.

Once the Gamma representative has been selected, the subsequent
Laplace, Mellin, and M\"obius steps use classical transform identities;
the inverse-geometric content is that the exact unlabelled zero cloud
supplies the Gamma germ from which those transforms begin.

\begin{theorem}[Direct zero-cloud transform to the prime-zeta function]
\label{thm:lt-direct-cloud-transform}
Under the Gamma-specialized hypothesis of Corollary~\ref{cor:lt-raw-cloud-rigidity}, the exact
embedded point locations of the unlabelled non-real zero cloud determine
\(P_{\rm pr}(s)\) for every \(\Re s>1\) by the following composite
analytic construction.

Here ``determine'' is meant in the exact-data sense: the point locations
are assumed known exactly. No numerical-stability assertion for finite,
truncated, or noisy zero data is made. The Gamma recurrence used below
is structural prior information specifying the Gamma specialization and
is used to select the correct representative of the integer-gauge
family.

Select the fixed horn and order its eventual points by increasing
reciprocal modulus. After deleting a finite head, write
\[
 |\alpha_0|>|\alpha_1|>\cdots,\qquad \alpha_k\longrightarrow0.
\]
For each $M\in\mathbb Z$, form the data and Newton series
\begin{align}
 Y_k^{(M)}&:=\alpha_k^2\bigl(M+k-iA(\alpha_k)\bigr),
 \label{eq:lt-Newton-data}\\
 \mathcal N_M(z)&:=\sum_{k=0}^{\infty}
       Y^{(M)}[\alpha_0,\ldots,\alpha_k]
       \prod_{j=0}^{k-1}(z-\alpha_j),
 \label{eq:lt-Newton-series}
\end{align}
where brackets denote divided differences of the specified data and
the empty product is $1$.
Choose $0<R<1$ and retain the tail inside the domain of $A$, with
$|\alpha_k|\leq d<R/2$.
Then the series converges uniformly on every $|z|\leq r<R-2d$.

Continue $F_M:=\mathcal N_M-z$ to
$\Omega:=\{\Re z>-1\}$ in the Gamma continuation class.
There is exactly one integer $M_*$ in this reconstructed gauge family
for which
\begin{equation}
 F_{M_*}(z+1)=(z+1)F_{M_*}(z)\quad(z\in\Omega).
 \label{eq:lt-Gamma-gauge-normalization}
\end{equation}
The selected function is $F_{\mathscr D}(z)=\Gamma(1+z)$.
Define
\begin{equation}
 \Phi_{\mathscr D}(z):=
 \frac{F_{\mathscr D}''(z)}{F_{\mathscr D}(z)}
 -\left(\frac{F_{\mathscr D}'(z)}{F_{\mathscr D}(z)}\right)^2,
 \label{eq:lt-reconstructed-trigamma}
\end{equation}
and, for $t>0$ and any $\sigma>0$, take the symmetric inversion limit
\begin{equation}
 K_{\mathscr D}(t):=
 \lim_{T\to\infty}\frac{1}{2\pi i}
 \int_{\sigma-iT}^{\sigma+iT}e^{zt}\Phi_{\mathscr D}(z)\,dz
 =\frac{t}{e^t-1}.
 \label{eq:lt-inverse-Laplace-kernel}
\end{equation}
Finally, for $\Re s>1$, put
\begin{align}
 \mathcal Z_{\mathscr D}(s)&:=
 \frac{1}{F_{\mathscr D}(s-1)}
       \int_0^\infty t^{s-2}K_{\mathscr D}(t)\,dt,
 \label{eq:lt-reconstructed-zeta}\\
 \mathcal P_{\mathscr D}(s)&:=
       \sum_{k\geq1}\frac{\mu(k)}{k}
                      \log\mathcal Z_{\mathscr D}(ks).
 \label{eq:lt-reconstructed-prime-zeta}
\end{align}
The integral converges absolutely, the last series converges
absolutely and locally uniformly, and
\begin{equation}
 \mathcal Z_{\mathscr D}(s)=\zeta(s),\qquad
        \mathcal P_{\mathscr D}(s)=P_{\rm pr}(s)\quad(\Re s>1).
 \label{eq:lt-full-transform-output}
\end{equation}
The logarithm is the holomorphic branch real for real $s>1$.
\end{theorem}

\begin{proof}
\emph{Convergent reconstruction.}
There is an unknown integer $C$ such that
$\alpha_k=z_{C+k}^+$. The exact branch samples give
\[
 Y_k^{(M)}=H(\alpha_k)+(M-C)\alpha_k^2.
\]
Thus the Newton polynomials interpolate the holomorphic function
$f_M(z):=H(z)+(M-C)z^2$.
For their degree-$n$ partial sum $P_{M,n}$, Cauchy's interpolation
remainder is
\[
 f_M(z)-P_{M,n}(z)=\frac{1}{2\pi i}
 \int_{|\zeta|=R}\frac{f_M(\zeta)}{\zeta-z}
       \prod_{j=0}^{n}\frac{z-\alpha_j}{\zeta-\alpha_j}\,d\zeta.
\]
On $|z|\leq r<R-2d$, its modulus is bounded by a constant times
$\bigl((r+d)/(R-d)\bigr)^{n+1}$, which tends to zero.
This proves genuine local uniform convergence and
\begin{equation}
 \mathcal N_M=H+(M-C)z^2,\qquad
 F_M=\Gamma(1+z)+(M-C)z^2.
 \label{eq:lt-Newton-gauge-family}
\end{equation}
These germs possess holomorphic continuations to $\Omega$ because
the data come from the actual Gamma system. Reconstruction on
$\Omega$ means that unique continuation of the Newton germ;
the local interpolation estimate alone makes no global existence claim.

\emph{Fixing the integer gauge.}
Put $k=M-C$. The recurrence defect of $F_M$ is
\[
 F_M(z+1)-(z+1)F_M(z)
       =k\bigl((z+1)^2-(z+1)z^2\bigr).
\]
The polynomial is not identically zero, so the recurrence selects
$k=0$, or $M_*=C$. This uniqueness is within the additive gauge
family \eqref{eq:lt-Newton-gauge-family}; no unrestricted
characterization of Gamma by its recurrence is being asserted.
Changing the retained finite head changes the temporary origin $C$
but leaves $F_{\mathscr D}$ unchanged.

\emph{Laplace and Mellin steps.}
The recovered function $F_{\mathscr D}=\Gamma(1+z)$ is zero-free on
$\Omega$, and its logarithmic second derivative satisfies
\begin{equation}
 \Phi_{\mathscr D}(z)=\psi'(1+z)
      =\int_0^\infty e^{-zt}\frac{t}{e^t-1}\,dt,
      \qquad \Re z>-1.
 \label{eq:lt-correct-Laplace-identity}
\end{equation}
This follows by differentiating the classical digamma integral
\cite[Eq.~5.9.16]{DLMF}.
The kernel extends smoothly to $t=0$ with value $1$ and decays
exponentially at infinity. The classical pointwise Laplace inversion
formula \cite[Eq.~1.14.20]{DLMF} therefore gives
\eqref{eq:lt-inverse-Laplace-kernel} for $t>0$.
In particular, it is $\Phi_{\mathscr D}$, not $F_{\mathscr D}$,
whose inverse Laplace transform is $t/(e^t-1)$.

Now $K_{\mathscr D}(t)=1+O(t)$ at $0$ and
$K_{\mathscr D}(t)=O(te^{-t})$ at infinity, so
\eqref{eq:lt-reconstructed-zeta} converges absolutely and locally
uniformly on $\Re s>1$. The classical Mellin identity
\cite[Eq.~25.5.1]{DLMF} gives
\[
 \int_0^\infty t^{s-2}K_{\mathscr D}(t)\,dt
      =\Gamma(s)\zeta(s).
\]
Its denominator is already recovered:
$F_{\mathscr D}(s-1)=\Gamma(s)$.
Thus $\mathcal Z_{\mathscr D}=\zeta$ on the whole half-plane.
Proposition~\ref{prop:lt-prime-zeta-moments}, including its
normal-convergence proof for complex arguments, now gives
$\mathcal P_{\mathscr D}=P_{\rm pr}$ there.
\end{proof}

This is a composite analytic transform, rather than a single linear
kernel sum over the zeros. It uses exact locations, convergent
interpolation and unique analytic continuation. No numerical
conditioning or stability under perturbation is claimed.

\begin{corollary}[The inverse hierarchy]
\label{cor:lt-final-inverse-hierarchy}
In the Gamma specialization, the embedded non-real zero set in a
sufficiently small punctured neighbourhood of $0$, without any
additional markings, determines
\begin{equation}
 \begin{gathered}
 \mathscr D\ \Longrightarrow\ \text{the canonical upper tail intrinsically}\\
 \Longrightarrow\ W\bmod\mathbb Z
 \Longrightarrow\ G\text{ exactly as a punctured germ},\\
 \text{in the natural continuation class:}\quad
 G\text{ on }\Omega_G\ \Longrightarrow\ \{1\}\cup\mathbb P.
 \end{gathered}
 \label{eq:lt-final-inverse-hierarchy}
\end{equation}
With the Gamma recurrence fixing the integer representative, the same
data determine the full analytic function $P_{\rm pr}(s)$ on
$\Re s>1$ by the explicit composite transform above.
\end{corollary}

\begin{proof}
Combine Theorem~\ref{thm:lt-intrinsic-horn},
Theorem~\ref{thm:lt-unlabelled-rigidity},
Corollary~\ref{cor:lt-raw-cloud-rigidity} and
Theorem~\ref{thm:lt-direct-cloud-transform}.
The positive-real zero theorem enters only after recovery of $G$;
it is not an input to either inverse reconstruction.
\end{proof}

\section{Arithmetic nodal waves}
\label{sec:introduction}

The preceding sections concern the complex zero geometry of \(G\).
We now turn to a construction that uses only its already known real
arithmetic divisor
\[
\mathcal P_1=\{1\}\cup\mathbb P.
\]
As emphasized in Section~\ref{sec:mainintro}, this part of the theory is logically
independent of the Fundamental Classification Conjecture.

Put
\[
\mathbb R_*:=\mathbb R\setminus\{0,-1,-2,\ldots\}
\]
and define the regular real spacetime domain
\[
\mathcal D_{\mathbb R}
:=
\{(x,t)\in\mathbb R^2:x-t,\ x+t\in\mathbb R_*\}.
\]
For \((x,t)\in\mathcal D_{\mathbb R}\), define the Goodspeed wave
\[
Q_G(x,t)
:=
\frac12\bigl(G(x-t)+G(x+t)\bigr).
\]
Since \(G\ge0\) on \(\mathbb R_*\) and
\[
Z(G)\cap\mathbb R_*=\mathcal P_1,
\]
the arithmetic content of this construction comes from the real
Wilson--Gamma divisor rather than from the wave equation itself.

This construction meets several classical themes without coinciding with
any of them. The additive and simultaneous-primality questions arising
from the nodal slices belong to the Hardy--Littlewood and Dickson
programmes for prime sums and prime values of affine-linear forms;
see~\cite{HardyLittlewood1923,Dickson1904}. Our use of nodal geometry is also
different from the theory of arithmetic random waves, where arithmetic
enters through Laplace eigenfunctions on the torus and one studies
probabilistic nodal statistics; see Krishnapur, Kurlberg, and
Wigman~\cite{KrishnapurKurlbergWigman}. Here the wave is deterministic:
arithmetic enters through the real zero divisor of \(G\), and
characteristic evolution converts pairs of those zeros into an exact
spacetime nodal set.

The elementary evolution law is recorded first.

\begin{proposition}[Wave equation and Cauchy data]
\label{prop:waveeqn}
Wherever the defining characteristic arguments are regular, the
Goodspeed wave satisfies
\[
 (Q_G)_{tt}=(Q_G)_{xx}.
\]
On the regular part of the initial line, its Cauchy data are
\[
 Q_G(x,0)=G(x),
 \qquad
 (Q_G)_t(x,0)=0.
\]
\end{proposition}

\begin{proof}
Direct differentiation gives
\[
 (Q_G)_{tt}(x,t)
 =\frac12\bigl(G''(x-t)+G''(x+t)\bigr)
 =(Q_G)_{xx}(x,t).
\]
At $t=0$, substitution gives $Q_G(x,0)=G(x)$, while the two first
time derivatives cancel.
\end{proof}

Thus the Goodspeed wave propagates with unit speed: in the standard form \(u_{tt}=c^2u_{xx}\) one has \(c=1\), and its characteristic coordinates are precisely \(x-t\) and \(x+t\). For the classical one-dimensional wave equation, the d'Alembert representation, and the associated characteristic and spacetime viewpoints, see, for example, Strauss~\cite{StraussPDE}.

The wave equation is universal for a d'Alembert expression of this form:
the same calculation applies to every $C^2$ initial profile. Solving that
equation is not, by itself, the arithmetic novelty. The arithmetic content
comes from the positivity of $G$ and its special positive-real zero divisor.

\begin{figure}[ht]
\centering
\includegraphics[width=0.85\textwidth]{goodspeed.pdf}
\caption{The Goodspeed wave \(Q_G(x,t)\) on a bounded portion of the positive characteristic cone. The wave is nonnegative throughout this region. The marked points on the zero plane are the arithmetic nodes
\[
(x,t)=\left(\frac{p+q}{2},\frac{q-p}{2}\right),
\qquad p,q\in\mathcal P_1,\quad p\le q,
\]
with characteristic endpoints in the displayed range. Thus the isolated zero minima of the wave encode pairs of positive-real arithmetic zeros of \(G\).}
\label{fig:wave1}
\end{figure}

Introduce the characteristic variables
\[
p=x-t,
\qquad
q=x+t,
\]
and the positive characteristic cone
\[
\mathcal C_+
:=
\{(x,t)\in\mathbb R^2:x>|t|\}
=
\{p>0,\ q>0\}.
\]
The characteristic map
\[
L(p,q)
:=
\left(
\frac{p+q}{2},
\frac{q-p}{2}
\right)
\]
will identify the real nodal set with
\[
L(\mathcal P_1\times\mathcal P_1).
\]
Thus every node records exactly two arithmetic endpoints, while
interchanging those endpoints reflects the node across \(t=0\).

The remainder of this section develops the consequences of this
endpoint description. We first identify the nodal set and its counting
measure, then study the complete local characteristic jet and Hessian
at a node. Vertical, horizontal, and rational-affine slices are used to
organize prime sums, fixed differences, and more general two-prime
affine relations. Finally, we separate exact structural identities from
the classical prime-correlation questions that remain conjectural and
prove two unconditional quantitative results: a positive finite
fixed-gap detector and a macroscopic nodal density law obtained from
the prime number theorem.

\subsection{Arithmetic nodal set}
\label{sec:arithnodalset}

We first identify the nodal set on the full regular real spacetime
domain. The positive characteristic cone will emerge automatically from
the arithmetic endpoints.

\begin{theorem}[Arithmetic nodal set of the Goodspeed wave]
\label{thm:arithnodes}
For every \((x,t)\in\mathcal D_{\mathbb R}\),
\[
Q_G(x,t)\ge 0,
\]
and
\[
Q_G(x,t)=0
\quad\Longleftrightarrow\quad
x-t\in\mathcal P_1
\ \text{and}\
x+t\in\mathcal P_1.
\]
Consequently every real node lies in \(\mathcal C_+\). With
\[
L(p,q)
:=
\left(
\frac{p+q}{2},
\frac{q-p}{2}
\right),
\]
the full regular real nodal set is
\[
\mathcal N_G
:=
\left\{
(x,t)\in\mathcal D_{\mathbb R}:Q_G(x,t)=0
\right\}
=
L(\mathcal P_1\times\mathcal P_1)
\subset\mathcal C_+.
\]
Its restriction to nonnegative time is
\[
\mathcal N_G\cap\{t\ge0\}
=
\left\{
\left(
\frac{p+q}{2},
\frac{q-p}{2}
\right):
p,q\in\mathcal P_1,\ p\le q
\right\}.
\]
\end{theorem}

\begin{proof}
Let
\[
p=x-t,
\qquad
q=x+t.
\]
For \((x,t)\in\mathcal D_{\mathbb R}\), both \(p\) and \(q\) belong to
\(\mathbb R_*\). Section~\ref{sec:mainintro} gives
\[
G(p)\ge0,
\qquad
G(q)\ge0,
\]
and therefore
\[
Q_G(x,t)
=
\frac12\bigl(G(p)+G(q)\bigr)
\ge0.
\]
No cancellation is possible. Hence
\[
Q_G(x,t)=0
\quad\Longleftrightarrow\quad
G(p)=G(q)=0
\quad\Longleftrightarrow\quad
p,q\in\mathcal P_1.
\]
Since \(\mathcal P_1\subset(0,\infty)\), every such node satisfies
\(p,q>0\), equivalently \(x>|t|\), and therefore lies in
\(\mathcal C_+\).

Solving the characteristic equations gives
\[
(x,t)=L(p,q).
\]
Conversely every \(p,q\in\mathcal P_1\) produces such a node. Finally,
\[
t=\frac{q-p}{2}\ge0
\quad\Longleftrightarrow\quad
p\le q.
\]
\end{proof}

The map $L$ is an invertible linear map on $\mathbb R^2$ and restricts
to a homeomorphism from $(0,\infty)^2$ onto $\mathcal C_+$, with inverse
\[
 L^{-1}(x,t)=(x-t,x+t).
\]
Thus a node records exactly the two positive-real arithmetic endpoints
of its characteristics. Interchanging the endpoints reflects the node
across $t=0$; the two orderings coincide only on the diagonal $p=q$.

Geometrically, the normalized characteristic change
$(x,t)\mapsto(p/\sqrt2,q/\sqrt2)$ is the counterclockwise rotation
through $\pi/4$. In characteristic coordinates the entire nodal set
becomes simply $\mathcal P_1\times\mathcal P_1$. Thus the arithmetic nodal set is, in characteristic coordinates, simply the Cartesian product \(\mathcal P_1\times\mathcal P_1\); the spacetime picture is its rotated and rescaled image. 
To retain the counting information, let $\delta_a$ denote unit point
mass at $a$ and define
\[
 \mu_{\mathcal P_1}:=\sum_{p\in\mathcal P_1}\delta_p,
 \qquad
 \mathcal N_G:=L_\#\bigl(
 \mu_{\mathcal P_1}\otimes\mu_{\mathcal P_1}\bigr).
\]
The endpoint measure is defined on $(0,\infty)$ and is also regarded
as a measure on $\mathbb R$ by extension by zero. Here push-forward means
$f_\#\nu(B)=\nu(f^{-1}(B))$ for Borel sets $B$.
For $X\ge1$, set
\[
 \mu_{\mathcal P_1,X}
 :=\sum_{\substack{p\in\mathcal P_1\\p\le X}}\delta_p,
 \qquad
 \mathcal N_{G,X}
 :=L_\#\bigl(
 \mu_{\mathcal P_1,X}\otimes\mu_{\mathcal P_1,X}\bigr).
\]
These are finite endpoint truncations. Define the two coordinate maps
\[
 s(x,t):=2x,
 \qquad
 d(x,t):=2t,
\]
and the reflected endpoint measure by
\[
 \widetilde{\mu}_{\mathcal P_1,X}(A)
 :=\mu_{\mathcal P_1,X}(-A)
 \qquad(A\subset\mathbb R\ \text{Borel}).
\]
Convolution is taken on $\mathbb R$; in particular,
$\delta_a*\delta_b=\delta_{a+b}$.

\begin{theorem}[The Goodspeed nodal measure and its additive projections]
\label{thm:GSnodalmeasure}
The measure $\mathcal N_G$ is a locally finite purely atomic
measure on $\mathbb R^2$, with
\[
 \mathcal N_G
 =\sum_{p,q\in\mathcal P_1}
 \delta_{\left((p+q)/2,(q-p)/2\right)},
 \qquad
 \operatorname{supp}\mathcal N_G=\mathscr N_G.
\]
Each ordered characteristic pair $(p,q)$ carries unit mass.
For every $X\ge1$, its finite endpoint truncation satisfies
\[
 \begin{aligned}
 s_\#\mathcal N_{G,X}
 &=\mu_{\mathcal P_1,X}*\mu_{\mathcal P_1,X},\\
 d_\#\mathcal N_{G,X}
 &=\widetilde{\mu}_{\mathcal P_1,X}*\mu_{\mathcal P_1,X}.
 \end{aligned}
\]
The global sum projection is also locally finite and satisfies
\[
 s_\#\mathcal N_G
 =\mu_{\mathcal P_1}*\mu_{\mathcal P_1}.
\]
\end{theorem}

\begin{proof}
Pushing forward the product of the endpoint counting measures gives
\[
 \mathcal N_G
 =\sum_{p,q\in\mathcal P_1}\delta_{L(p,q)},
\]
which is the asserted atomic formula. Since $L$ is injective, distinct
ordered pairs give distinct atoms, each of mass one.

If $K\subset\mathbb R^2$ is compact, then $L^{-1}(K)$ is compact
and meets
$\mathcal P_1\times\mathcal P_1\subset\mathbb N^2$
in only finitely many points. Thus $\mathcal N_G(K)<\infty$.
Moreover, $\mathcal P_1\times\mathcal P_1$ is closed and discrete
in $\mathbb R^2$, and so is its image under $L$. Every point of
this image is an atom of positive mass. Theorem~\ref{thm:arithnodes} therefore gives
$\operatorname{supp}\mathcal N_G=\mathscr N_G$.

The projection identities follow directly from
\[
 s(L(p,q))=p+q,
 \qquad
 d(L(p,q))=q-p.
\]
Indeed,
\[
 \begin{aligned}
 s_\#\mathcal N_{G,X}
 &=\sum_{\substack{p,q\in\mathcal P_1\\p,q\le X}}\delta_{p+q}
 =\mu_{\mathcal P_1,X}*\mu_{\mathcal P_1,X},\\
 d_\#\mathcal N_{G,X}
 &=\sum_{\substack{p,q\in\mathcal P_1\\p,q\le X}}\delta_{-p+q}
 =\widetilde{\mu}_{\mathcal P_1,X}*\mu_{\mathcal P_1,X}.
 \end{aligned}
\]
For the global sum projection, take a compact set
$B\subset\mathbb R$ and choose $M>0$ with $B\subset[-M,M]$.
If $p,q>0$ and $p+q\in B$, then $p,q\le M$, leaving only
finitely many endpoint pairs. Hence the sum projection is locally
finite, and the same atomic computation yields
\[
 s_\#\mathcal N_G
 =\sum_{p,q\in\mathcal P_1}\delta_{p+q}
 =\mu_{\mathcal P_1}*\mu_{\mathcal P_1}.
\]
\end{proof}

The full-cone measure retains the ordering of the endpoints.
Its restriction to $t\ge0$ imposes $p\le q$, giving one representative
of each unordered pair, with diagonal pairs still carrying unit mass.
These are counting weights, independent of the analytic multiplicities
of the zeros of $G$. Throughout, the endpoint $1$ remains part of
$\mathcal P_1$; it has not been discarded in either the nodal measure
or its projections.

The truncation in the difference identity is essential. Every diagonal
arithmetic node \\
$L(p,p)=(p,0)$ belongs to $d^{-1}(\{0\})$, so
\[
 (d_\#\mathcal N_G)(\{0\})
 =\mathcal N_G\bigl(d^{-1}(\{0\})\bigr)
 =\sum_{p\in\mathcal P_1}1
 =\infty.
\]
The untruncated difference push-forward is consequently not locally
finite. Finite endpoint truncation gives the appropriate Radon-measure
formulation of the prime-difference identity, with the exceptional
endpoint $1$ included.

The projection formulas show that prime sums and prime differences,
together with the contributions involving $1$, are the two linear
coordinate projections of one arithmetic spacetime nodal measure.
For example, the ordered pair $(p,q)=(3,17)$ gives the node
$(x,t)=(10,7)$, at which
\[
 2x=20=p+q,
 \qquad
 2t=14=q-p.
\]
Having identified the nodal set and its counting measure, we next
examine the local geometry at an individual arithmetic node.

\subsection{Local geometry and arithmetic recovery at a node}
\label{sec:local-geometry}

We now fix an arithmetic node and examine the information carried by the
wave near it. The two characteristic directions separate the endpoint
contributions at every derivative order. At second order, this separation
identifies two positive curvature coefficients and gives a direct geometric
description of the node.

\begin{lemma}[Quadratic arithmetic zeros]\label{lem:quadrarithzeros}
For every $r\in\mathcal P_1$,
\[
 G(r)=G'(r)=0,
 \qquad
 A_r:=\frac{G''(r)}2=1+W'(r)^2>0.
\]
In particular, every positive-real arithmetic zero of $G$ has order
exactly two.
\end{lemma}

\begin{proof}
Both $r$ and $W(r)$ are integers, including $W(1)=2$. Since $W$ is
analytic near $r$,
\[
 W(r+h)-W(r)=W'(r)h+O(h^2).
\]
Using the integer periodicity of the squared sine in the definition of $G$
therefore gives
\[
 \begin{aligned}
 G(r+h)
 &=\frac{\sin^2(\pi h)
 +\sin^2\bigl(\pi(W(r+h)-W(r))\bigr)}{\pi^2}\\
 &=\bigl(1+W'(r)^2\bigr)h^2+O(h^3).
 \end{aligned}
\]
The assertions follow by comparison with the Taylor expansion of $G$.
The coefficient is strictly positive because $W'(r)$ is real.
\end{proof}

For $r\in\mathcal P_1$, write
\[
 c_{r,n}:=\frac{G^{(n)}(r)}{n!}\qquad(n\ge0).
\]
Thus $c_{r,0}=c_{r,1}=0$ and $c_{r,2}=A_r$.

\begin{theorem}[Two-endpoint lifting and characteristic-jet splitting]\label{thm:twoendp}
Let $p,q\in\mathcal P_1$, and put
\[
 (x_0,t_0)=\left(\frac{p+q}{2},\frac{q-p}{2}\right).
\]
For $x=x_0+\xi$ and $t=t_0+\tau$, set
\[
 u:=\xi-\tau,
 \qquad
 v:=\xi+\tau.
\]
Then, wherever the characteristic arguments are regular,
\[
 Q_G(x_0+\xi,t_0+\tau)
 =\frac12\bigl(G(p+u)+G(q+v)\bigr).
\]
For every fixed integer $N\ge2$, as $(\xi,\tau)\to(0,0)$,
\[
 Q_G(x_0+\xi,t_0+\tau)
 =\frac12\sum_{n=2}^{N}
 \bigl(c_{p,n}u^n+c_{q,n}v^n\bigr)
 +O_{p,q,N}\bigl((|\xi|+|\tau|)^{N+1}\bigr).
\]
In particular,
\[
 Q_G(x_0+\xi,t_0+\tau)
 =\frac12\bigl(A_p(\xi-\tau)^2+A_q(\xi+\tau)^2\bigr)
 +O_{p,q}\bigl((|\xi|+|\tau|)^3\bigr).
\]
Define the characteristic differential operators
\[
 D_-:=\frac12(\partial_x-\partial_t),
 \qquad
 D_+:=\frac12(\partial_x+\partial_t).
\]
At every regular spacetime point,
\[
 D_-^nQ_G(x,t)=\frac12G^{(n)}(x-t),
 \qquad
 D_+^nQ_G(x,t)=\frac12G^{(n)}(x+t),
 \qquad n\ge1,
\]
and all mixed characteristic derivatives vanish:
\[
 D_-^aD_+^bQ_G\equiv0,
 \qquad a,b\ge1.
\]
\end{theorem}

\begin{proof}
The node coordinates satisfy $x_0-t_0=p$ and $x_0+t_0=q$. Hence
\[
 x-t=p+u,
 \qquad
 x+t=q+v,
\]
and substitution into the definition of $Q_G$ proves the exact
decomposition. Taylor expansion of $G$ at each endpoint, using
Lemma~\ref{lem:quadrarithzeros}, gives
\[
 G(r+h)=\sum_{n=2}^{N}c_{r,n}h^n+O_{r,N}(|h|^{N+1}).
\]
Apply this with $(r,h)=(p,u)$ and $(q,v)$. Since
$|u|,|v|\le|\xi|+|\tau|$, the stated remainder follows. Taking $N=2$
gives the quadratic expansion.

In the characteristic coordinates $(x-t,x+t)$, the chain rule identifies
$D_-$ with differentiation in the first coordinate and $D_+$ with
differentiation in the second. Each operator therefore differentiates
only its corresponding summand of $Q_G$. Repeated differentiation
proves the pure derivative identities, and differentiating in both
coordinates annihilates each summand.
\end{proof}

Consequently, the complete characteristic jet at an arithmetic node
splits canonically into the two real-axis endpoint jets of $G$.
Explicitly,
\[
 \begin{aligned}
 G^{(n)}(p)&=2(D_-^nQ_G)(x_0,t_0),\\
 G^{(n)}(q)&=2(D_+^nQ_G)(x_0,t_0),
 \end{aligned}
 \qquad n\ge1,
\]
while the zeroth-order endpoint values are both zero. Thus the local
wave data recover the two endpoint jets independently, with the
characteristic directions labelling the two contributions.

\begin{corollary}[Hessian splitting and local arithmetic recovery]\label{cor:Hesssplit}
At the node $(x_0,t_0)$ of Theorem~\ref{thm:twoendp},
\[
 (Q_G)_{xx}=(Q_G)_{tt}=A_p+A_q,
 \qquad
 (Q_G)_{xt}=A_q-A_p.
\]
In particular, the two endpoint curvature coefficients are
recovered by
\[
 A_p=\frac{(Q_G)_{xx}-(Q_G)_{xt}}2,
 \qquad
 A_q=\frac{(Q_G)_{xx}+(Q_G)_{xt}}2,
\]
where all derivatives are evaluated at $(x_0,t_0)$.
The Euclidean Hessian is
\[
 \operatorname{Hess}Q_G(x_0,t_0)
 =\begin{pmatrix}
 A_p+A_q&A_q-A_p\\
 A_q-A_p&A_p+A_q
 \end{pmatrix},
\]
with orthonormal eigenpairs
\[
 \left(\frac{(1,-1)}{\sqrt2},\,2A_p\right),
 \qquad
 \left(\frac{(1,1)}{\sqrt2},\,2A_q\right).
\]
Every arithmetic node is therefore an isolated strict local
minimum of $Q_G$. In the orthonormal characteristic coordinates
\[
 \alpha:=\frac{\xi-\tau}{\sqrt2},
 \qquad
 \beta:=\frac{\xi+\tau}{\sqrt2},
\]
its quadratic part is $A_p\alpha^2+A_q\beta^2$.
The small positive levels near the node are asymptotic to the ellipses
\[
 A_p\alpha^2+A_q\beta^2=\varepsilon,
\]
whose leading semiaxes are
\[
 \sqrt{\frac{\varepsilon}{A_p}},
 \qquad
 \sqrt{\frac{\varepsilon}{A_q}}.
\]
\end{corollary}

\begin{proof}
Differentiate the exact decomposition twice and use
$G''(p)=2A_p$ and $G''(q)=2A_q$. This gives the Hessian entries,
and adding and subtracting the first and mixed entries gives the
recovery formulas. Multiplication by the two displayed unit vectors
gives the eigenvalues $2A_p$ and $2A_q$.

The gradient vanishes by Lemma~\ref{lem:quadrarithzeros}. Since $A_p,A_q>0$, the Hessian
is positive definite, so the node is a nondegenerate strict local
minimum and is isolated in the zero set. The orthonormal change of
variables gives
\[
 Q_G(x_0+\xi,t_0+\tau)
 =A_p\alpha^2+A_q\beta^2
 +O_{p,q}\bigl((|\alpha|+|\beta|)^3\bigr).
\]
For precision, set $(\alpha,\beta)=\sqrt\varepsilon\,(a,b)$ and
divide the level equation by $\varepsilon$. On bounded $(a,b)$-sets
the rescaled function converges, together with its first derivatives,
to $A_pa^2+A_qb^2$. Its unit level is regular, so the implicit
function theorem gives convergence of the local rescaled level curves
to $A_pa^2+A_qb^2=1$. This proves the ellipse asymptotics and the
stated leading semiaxes.
\end{proof}

The two characteristic directions thus carry the two endpoint
curvatures independently. When $p=q$, one has $A_p=A_q$, and the
quadratic form is isotropic. In general its second-order anisotropy
is measured by $A_q-A_p$.

The arithmetic recovery uses both location and curvature. The node
location itself gives
\[
 p=x_0-t_0,
 \qquad
 q=x_0+t_0,
\]
and its Hessian gives $A_p$ and $A_q$ separately. Thus the local
spacetime data recover both arithmetic endpoints and their corresponding
real-axis curvature coefficients. This statement includes the exceptional
endpoint $1$ throughout.

For prime endpoints, the curvature coefficient satisfies a useful
identity involving the Wilson quotient. This should be viewed as a
relation among arithmetic data attached to a known endpoint \(r\), not
as independent recovery of information unavailable from the node
location. For a rational prime \(r\), write
\[
 w_r:=\frac{(r-1)!+1}{r}=W(r).
\]
Let $H_m:=\sum_{k=1}^{m}k^{-1}$ and let $\gamma$ denote Euler's
constant.

\begin{corollary}[Wilson-quotient identity from endpoint curvature]\label{cor:wilsquot}
For every rational prime $r\ge3$,
\[
 W'(r)=\sqrt{A_r-1},
 \qquad
 w_r=(r-1)!\bigl(H_{r-1}-\gamma\bigr)-r\sqrt{A_r-1}.
\]
Consequently, for each known prime endpoint \(r\ge 3\), its curvature
coefficient and Wilson quotient are related explicitly by the displayed
formula.
\end{corollary}

\begin{proof}
Write $\psi=\Gamma'/\Gamma$. Differentiating $W$ gives
\[
 W'(z)=\frac{z\Gamma'(z)-\Gamma(z)-1}{z^2}.
\]
At a prime $r$, use $\Gamma(r)=(r-1)!$,
$\Gamma'(r)=(r-1)!\psi(r)$, and $\Gamma(r)+1=rw_r$ to obtain
\[
 W'(r)=\frac{(r-1)!\,r\psi(r)-rw_r}{r^2},
 \qquad
 w_r=(r-1)!\psi(r)-rW'(r).
\]
The classical identity $\psi(r)=H_{r-1}-\gamma$ follows from the
digamma recurrence and $\psi(1)=-\gamma$. To determine the sign,
observe that for $r\ge3$,
\[
 W'(r)
 =\frac{(r-1)!\bigl(r\psi(r)-1\bigr)-1}{r^2}>0.
\]
Indeed, $\gamma<1$ gives
$\psi(r)\ge H_2-\gamma>1/2$, while $(r-1)!\ge2$, so the numerator
is strictly positive. Lemma~\ref{lem:quadrarithzeros} now gives
$W'(r)=\sqrt{A_r-1}$. Substitution proves the formula, and
Corollary~\ref{cor:Hesssplit} supplies the separate curvature coefficient for each
endpoint.
\end{proof}

The Wilson-quotient formula reorganizes arithmetic information already
present in the local curvature of $G$. The wave construction carries
that information independently along the two characteristic directions;
it does not create a new independent arithmetic invariant. Section~\ref{sec:goldbach-prime-pair-slices}
turns from the geometry at an individual node to the locations of nodes
on prime-sum and prime-difference slices.

\subsection{Goldbach and prime-pair slices}
\label{sec:goldbach-prime-pair-slices}

Vertical and horizontal slices read the two elementary additive relations
between characteristic endpoints:
\[
 p+q=2x,
 \qquad
 q-p=2t.
\]
Throughout this section, nodes belong to $\mathscr N_G\subset\mathcal C_+$.
A node is called \emph{non-exceptional} when both characteristic endpoints
are rational primes; the remaining arithmetic nodes involve the endpoint $1$.

\begin{theorem}[Sum and difference slices]
\label{thm:sumdiffslices}
For $N>0$, the vertical slice is
\[
 \mathscr N_G\cap\{x=N/2\}
 =\left\{
 \left(\frac N2,\frac{q-p}{2}\right):
 p,q\in\mathcal P_1,\ p+q=N
 \right\}.
\]
Equivalently, for $|t|<N/2$,
\[
 Q_G\!\left(\frac N2,t\right)=0
 \quad\Longleftrightarrow\quad
 \frac N2-t,\ \frac N2+t\in\mathcal P_1.
\]
For $h\in\mathbb R$, the horizontal slice is
\[
 \mathscr N_G\cap\{t=h/2\}
 =\left\{
 \left(p+\frac h2,\frac h2\right):
 p,p+h\in\mathcal P_1
 \right\}.
\]
Equivalently, for $x>|h|/2$,
\[
 Q_G\!\left(x,\frac h2\right)=0
 \quad\Longleftrightarrow\quad
 x-\frac h2,\ x+\frac h2\in\mathcal P_1.
\]
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:arithnodes}, a point of $\mathcal C_+$ is a node exactly when its
characteristic endpoints $p=x-t$ and $q=x+t$ belong to $\mathcal P_1$.
On $x=N/2$ their sum is $N$, and the node has time coordinate
$(q-p)/2$. On $t=h/2$ their difference is $h$, so $q=p+h$ and
$x=p+h/2$. Conversely, each endpoint pair in the displayed sets gives
a point of $\mathcal C_+$ with the required coordinates and hence a node.
\end{proof}

These identities are exact. They identify individual intersections with
individual arithmetic representations, without any limiting process or
asymptotic estimate.

\begin{corollary}[Goldbach slices]
For every even integer $N\ge4$, the nodes on $x=N/2$ with $t\ge0$
correspond bijectively to representations
\[
 N=p+q,
 \qquad p,q\in\mathcal P_1,\quad p\le q.
\]
After excluding representations involving $1$, the remaining nodes
correspond exactly to the unordered Goldbach representations of $N$.
Consequently, the strong Goldbach conjecture is equivalent to the assertion
that every even integer $N\ge4$ has a node on $x=N/2$, $t\ge0$, whose
two characteristic endpoints are rational primes.
\end{corollary}

\begin{proof}
Apply the vertical identity of Theorem~\ref{thm:sumdiffslices} and observe that
$t=(q-p)/2\ge0$ is equivalent to $p\le q$. The inverse characteristic
map makes the correspondence bijective. Requiring both endpoints to lie
in $\mathbb P$ gives precisely a Goldbach representation.
\end{proof}

The restriction to nonnegative time counts each unordered representation
once. Equal prime summands are allowed: a representation $N=2p$ gives
the node $(p,0)$. The exceptional endpoint $1$ must nevertheless be
excluded when asserting a genuine Goldbach representation.

\begin{example}[The vertical slice $x=10$]
The complete list of unordered $\mathcal P_1$-representations of $20$ is
\[
 20=1+19=3+17=7+13.
\]
Their nodal coordinates and arithmetic interpretations are
\[
 \begin{array}{c|c|c}
 (p,q)&(x,t)&\text{interpretation}\\ \hline
 (1,19)&(10,9)&\text{exceptional endpoint }1\\
 (3,17)&(10,7)&\text{Goldbach representation}\\
 (7,13)&(10,3)&\text{Goldbach representation}
 \end{array}
\]
Thus the vertical line contains three arithmetic nodes in $t\ge0$,
of which exactly two are Goldbach nodes.
\end{example}

\begin{corollary}[Fixed prime-pair slices]
For every positive even integer $h$, the non-exceptional nodes on
$t=h/2$ correspond bijectively to prime pairs $p,q\in\mathbb P$
with $q-p=h$, through
\[
 (p,p+h)\longmapsto\left(p+\frac h2,\frac h2\right).
\]
In particular, the line $t=1$ contains the exceptional node
$(2,1)$ arising from $(1,3)$, and all its other arithmetic nodes
correspond exactly to twin-prime pairs. For $x>1$ and $x\ne2$,
\[
 Q_G(x,1)=0
 \quad\Longleftrightarrow\quad
 x-1,\ x+1\text{ are twin primes}.
\]
\end{corollary}

\begin{proof}
Restrict the horizontal identity of Theorem~\ref{thm:sumdiffslices} to prime endpoints.
When $h=2$, an exceptional pair must have smaller endpoint $1$ and
larger endpoint $3$, giving $(x,t)=(2,1)$. Every remaining pair
consists of two primes differing by $2$.
\end{proof}

For example,
\[
 (3,5)\longmapsto(4,1),
 \qquad
 (5,7)\longmapsto(6,1),
 \qquad
 (11,13)\longmapsto(12,1).
\]
The twin-prime conjecture therefore has the equivalent geometric form
\[
 \begin{gathered}
 \text{The horizontal line }t=1\text{ contains infinitely many}\\
 \text{non-exceptional arithmetic nodes.}
 \end{gathered}
\]
This is a reformulation of the conjecture, not an infinitude result.
Figure~\ref{fig:goodspeed-sum-gap-slices} places the sum and difference
examples in the same two-dimensional nodal picture.

\begin{figure}[tbp]
 \centering
 \IfFileExists{goodspeed_sum_gap_slices.pdf}{%
  \includegraphics[width=0.88\textwidth]{goodspeed_sum_gap_slices.pdf}%
 }{%
  \fbox{\parbox[c][0.25\textheight][c]{0.86\textwidth}{%
   \centering
   Arithmetic nodal plot\\[0.5em]
   \texttt{goodspeed\_sum\_gap\_slices.pdf}
  }}%
 }
 \caption{Arithmetic nodes in the $(x,t)$-plane for
 $p,q\in\mathcal P_1$ with $1\le p\le q\le23$, plotted at
 $((p+q)/2,(q-p)/2)$. Vertical slices encode endpoint sums, and
 horizontal slices encode endpoint differences. The highlighted line
 $x=10$ contains the three nodes associated with
 $20=1+19=3+17=7+13$; $(10,9)$ involves the exceptional endpoint $1$.
 The highlighted line $t=1$ encodes gap $2$: its exceptional node
 $(2,1)$ comes from $(1,3)$, while its remaining displayed nodes
 correspond to twin-prime pairs.}
 \label{fig:goodspeed-sum-gap-slices}
\end{figure}

Fixed prime differences must be distinguished from gaps between successive
primes. Call an arithmetic node a \emph{consecutive-prime node} when its
characteristic endpoints $p<q$ are consecutive rational primes.

\begin{corollary}[Polignac slices]
For every integer $m\ge1$, Polignac's conjecture for the even
gap $2m$ is equivalent to the assertion that the horizontal line $t=m$
contains infinitely many consecutive-prime nodes.
\end{corollary}

\begin{proof}
At a node on $t=m$, the characteristic endpoints satisfy $q-p=2m$.
Imposing that these endpoints are consecutive primes gives exactly the
prime gaps counted by Polignac's conjecture, and the characteristic
map is a bijection between these pairs and their nodes.
\end{proof}

The consecutive-prime condition is essential. The equation $q-p=2m$
alone allows primes strictly between the endpoints. For instance,
$(3,7)$ gives a node on $t=2$, but the intervening prime $5$ makes
it unsuitable for the consecutive-gap interpretation. Twin-prime pairs
are automatically consecutive, so this distinction does not alter the
interpretation of $t=1$ after its exceptional node is removed.

\begin{proposition}[An unconditional bounded nodal strip]
There exists a finite constant $B>0$ such that $Q_G$ has infinitely
many consecutive-prime arithmetic nodes in the horizontal strip
\[
 0<t\le\frac B2.
\]
\end{proposition}

\begin{proof}
The modern bounded-gap theory for consecutive primes, initiated by
Zhang and subsequently strengthened by Maynard and the Polymath8
project, gives a finite constant \(B\) such that infinitely many
consecutive-prime pairs \(p<q\) satisfy \(q-p\le B\);
see~\cite{Zhang,Maynard2015,Polymath8b}. Each such pair gives the
consecutive-prime node
\[
 (x,t)=\left(\frac{p+q}{2},\frac{q-p}{2}\right),
 \qquad 0<t\le\frac B2.
\]
Distinct pairs give distinct nodes, proving the assertion.
\end{proof}

\begin{corollary}[An infinite fixed horizontal nodal slice]
\label{cor:infinite-horizontal-slice}
There exists an integer
\[
j\in\{1,2,\ldots,123\}
\]
such that the horizontal line $t=j$ contains
infinitely many non-exceptional consecutive-prime
nodes of the Goodspeed wave. Equivalently,
\[
\#\left\{
x>0:Q_G(x,j)=0,\quad
x-j,\ x+j\text{ are consecutive primes}
\right\}=\infty.
\]
\end{corollary}

\begin{proof}
The unconditional bounded-gap theorem of
Polymath8 \cite{Polymath8b} gives infinitely many pairs of
consecutive primes $p<q$ satisfying
\[
q-p\le246.
\]
Apart from the single pair $(2,3)$, consecutive
prime gaps are positive even integers.
Thus infinitely many of these pairs have
\[
q-p\in\{2,4,\ldots,246\}.
\]
By the pigeonhole principle, at least one
even integer $2j$ in this finite set occurs
infinitely often as a consecutive-prime gap.

Each such pair determines the distinct
Goodspeed node
\[
\left(\frac{p+q}{2},\frac{q-p}{2}\right)
=
\left(\frac{p+q}{2},j\right).
\]
Hence the line $t=j$ contains infinitely
many non-exceptional consecutive-prime
nodes.
\end{proof}

The bounded-strip proposition and its corollary
are unconditional consequences of established
bounded-gap theory. Although at least one fixed
horizontal line $t=j$, with $1\le j\le123$,
contains infinitely many consecutive-prime nodes,
the argument does not identify such a line.
In particular, it does not establish infinitude
for any prescribed even prime gap. The twin-prime
conjecture, Polignac's conjecture for each
specified even gap, and Goldbach existence
remain open.

For fixed even $h>0$, recall the endpoint count
\[
 C_h(Y):=\#\{p\in\mathbb P:p+h\in\mathbb P,\ p+h\le Y\}.
\]
The horizontal dictionary identifies it exactly with
\[
 C_h(Y)
 =\#\left\{
 \left(x,\frac h2\right)\in\mathscr N_G:
 x-\frac h2,\ x+\frac h2\in\mathbb P,
 \quad x+\frac h2\le Y
 \right\}.
\]
The cutoff is on the larger characteristic endpoint; equivalently,
the midpoint satisfies \\
$x\le Y-h/2$. These counts include all prime
pairs of difference $h$, without requiring consecutiveness.
The classical Hardy--Littlewood prime-pair conjecture predicts growth
on the scale $Y/(\log Y)^2$, with an $h$-dependent arithmetic constant.
It is therefore equivalently a conjectural counting law along the
fixed horizontal slice $t=h/2$. Section~\ref{sec:rational-affine-slices} will introduce the arithmetic
coefficient and its local factors.

The Goldbach, twin-prime, Polignac, and fixed-gap Hardy--Littlewood
statements in this section are exact geometric reformulations of
classical arithmetic problems. The Goodspeed wave supplies a common
nodal geometry in which they become vertical or horizontal slice
questions; it does not by itself provide the prime-correlation estimates
required to prove the conjectural statements. The bounded-strip
consequence has a different logical status because it follows from
the unconditional bounded-gap theorem.

Vertical and horizontal slices are only two special directions in this
geometry. Section~\ref{sec:rational-affine-slices} extends the dictionary to rational affine slices,
placing other two-prime relations within the same nodal framework.

\subsection{Rational affine slices and larger arithmetic families}
\label{sec:rational-affine-slices}

The sum and difference slices of Section~\ref{sec:goldbach-prime-pair-slices} belong to a common affine
dictionary. A rational line in spacetime imposes an integer affine relation
on the characteristic endpoints. Its non-exceptional nodes are therefore
simultaneous prime values of two affine-linear forms.

\begin{theorem}[Affine-line dictionary for the Goodspeed nodal set]
\label{thm:dictionary}
Let
\[
 \ell=\{(x,t)\in\mathbb R^2:\alpha x+\beta t=\delta \},
 \qquad
 \alpha,\beta,\delta \in\mathbb Q,
 \quad (\alpha,\beta)\ne(0,0).
\]
In characteristic coordinates its equation is
\[
 (\alpha-\beta)p+(\alpha+\beta)q=2\delta.
\]
After clearing denominators, write this as
\[
 Ap+Bq=C,
 \qquad A,B,C\in\mathbb Z,
 \quad (A,B)\ne(0,0).
\]
Then
\[
 \ell\cap\mathscr N_G
 =\left\{
 \left(\frac{p+q}{2},\frac{q-p}{2}\right):
 p,q\in\mathcal P_1,\ Ap+Bq=C
 \right\}.
\]
The non-exceptional nodes are obtained by requiring
$p,q\in\mathbb P$. If an integer endpoint pair exists, then
$\gcd(A,B)\mid C$; after division by this common divisor, assume
$\gcd(A,B)=1$. For any particular integer solution $(p_0,q_0)$,
all integer solutions are uniquely parametrized by
\[
 P(n):=p_0+Bn,
 \qquad Q(n):=q_0-An,
 \qquad n\in\mathbb Z.
\]
Here $P$ and $Q$ denote the two affine-linear
endpoint forms; throughout this subsection,
$\mathbb P$ continues to denote the rational
primes and $Q_G$ the Goodspeed wave. Consequently, the non-exceptional nodes on $\ell$ correspond
bijectively to the integers $n$ for which $P(n),Q(n)\in\mathbb P$.
These endpoints are positive, and restriction to $t\ge0$ additionally
requires $P(n)\le Q(n)$.
\end{theorem}

\begin{proof}
Substituting $x=(p+q)/2$ and $t=(q-p)/2$ into the line equation gives
\[
\alpha x+\beta t
=
\frac{(\alpha-\beta)p+(\alpha+\beta)q}{2}.
\]
The nodal identity follows from Theorem~\ref{thm:arithnodes}. The divisibility condition
is necessary for an integer solution. After normalization, the displayed
parametrization preserves the relation because
\[
 AP(n)+BQ(n)=Ap_0+Bq_0=C.
\]
For completeness, choose integers $a,b$ with $aA+bB=1$. If
$A\Delta p+B\Delta q=0$, then
$n=b\Delta p-a\Delta q$ satisfies
$(\Delta p,\Delta q)=n(B,-A)$. Thus every solution has the stated
form, uniquely since $(A,B)\ne(0,0)$. This argument also covers
$A=0$ or $B=0$. Finally, $t=(Q(n)-P(n))/2$, giving the half-plane
restriction.
\end{proof}

Theorem~\ref{thm:dictionary} is unconditional. It includes the vertical direction through
$(A,B,C)=(1,1,N)$ and the horizontal direction through
$(A,B,C)=(-1,1,h)$. A genuinely oblique example is supplied by
Sophie Germain pairs: primes $p$ and $q=2p+1$ satisfy $-2p+q=1$.
Substitution gives $-x+3t=1$, or $x=3t-1$. The three representative
directions are therefore
\[
 \begin{array}{ccl}
 p+q=N&\Longleftrightarrow&x=N/2,\\[1mm]
 q-p=h&\Longleftrightarrow&t=h/2,\\[1mm]
 q=2p+1&\Longleftrightarrow&x=3t-1.
 \end{array}
\]
For the oblique line, explicit prime-endpoint nodes include
\[
 \begin{aligned}
 (2,5)&\longmapsto\left(\frac72,\frac32\right),
 & (3,7)&\longmapsto(5,2),\\
 (5,11)&\longmapsto(8,3),
 & (11,23)&\longmapsto(17,6).
 \end{aligned}
\]
The same line also contains the exceptional arithmetic node
$(1,3)\mapsto(2,1)$, which is excluded from the Sophie Germain
interpretation.

\begin{figure}[ht]
 \centering
 \includegraphics[width=0.82\textwidth]{goodspeed_affine_sophie_germain.pdf}
 \caption{An oblique arithmetic slice of the Goodspeed nodal set.
 The background points are arithmetic nodes in the displayed range.
 The highlighted line $x=3t-1$ is equivalent, in characteristic
 coordinates, to $q=2p+1$. Its highlighted non-exceptional nodes
 therefore correspond to Sophie Germain prime pairs. This oblique
 slice complements the vertical and horizontal directions of Figure~\ref{fig:goodspeed-sum-gap-slices}.}
 \label{fig:sophie-affine-slice}
\end{figure}

We next separate the exact local obstruction from the conjectural
counting law. Assume $\gcd(A,B)=1$ and $AB\ne0$, and use the forms
$P,Q$ above. For each rational prime $\ell$, define
\[
 \nu_\ell(A,B,C)
 :=\#\{n\bmod\ell:P(n)Q(n)\equiv0\pmod\ell\}.
\]
Call the relation \emph{admissible} if $\nu_\ell(A,B,C)<\ell$
for every prime $\ell$. For the two-prime singular series and counting
principle, we impose the nondegeneracy condition $C\ne0$. Indeed,
the coefficient determinant $Bq_0+Ap_0=C$ shows that this is exactly
the condition that $P$ and $Q$ are not proportional. In particular,
the diagonal $p=q$, already excluded from the two-prime heuristic
in Section~\ref{sec:introduction}, is a one-prime problem.

Under this nondegeneracy assumption, define the normalized product
of local densities by
\[
 \mathfrak S(A,B,C)
 :=\prod_{\ell}
 \frac{1-\nu_\ell(A,B,C)/\ell}{(1-1/\ell)^2}.
\]

\begin{proposition}[Local admissibility and singular series]\label{prop:local}
Suppose $\gcd(A,B)=1$ and $ABC\ne0$. The numbers
$\nu_\ell(A,B,C)$ are independent of the chosen particular solution,
and
\[
 \nu_\ell(A,B,C)=
 \begin{cases}
 \ell,&\ell\mid AB,\ \ell\mid C,\\
 1,&\ell\mid AB,\ \ell\nmid C,\\
 1,&\ell\nmid AB,\ \ell\mid C,\\
 2,&\ell\nmid ABC.
 \end{cases}
\]
Thus the relation is admissible exactly when
\[
 \gcd(AB,C)=1,
 \qquad 2\mid ABC.
\]
For an admissible relation, $\mathfrak S(A,B,C)$ converges
to a finite positive value. For an inadmissible relation it vanishes.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:dictionary}, another particular solution has the form
$(p_0+Bk,q_0-Ak)$ for some integer $k$. Its forms are $P(n+k)$
and $Q(n+k)$, so translation modulo $\ell$ preserves the number
of excluded classes.

If $\ell\nmid AB$, both forms have one root modulo $\ell$.
These roots coincide exactly when
$Ap_0+Bq_0=C\equiv0\pmod\ell$. If $\ell\mid AB$, coprimality
ensures that precisely one form is constant modulo $\ell$.
That constant vanishes exactly when $\ell\mid C$; otherwise only
the nonconstant form contributes a root. This proves the four cases.
The only obstructions are therefore a prime dividing both $AB$ and $C$,
or the prime $2$ when it divides none of $A,B,C$.

The factor $1-\nu_\ell/\ell$ is the exact fraction of residue classes
on which neither form is divisible by $\ell$. For squarefree $M$,
the Chinese remainder theorem gives
\[
 \frac1M\#\{n\bmod M:\gcd(P(n)Q(n),M)=1\}
 =\prod_{\ell\mid M}\left(1-\frac{\nu_\ell}{\ell}\right).
\]
Dividing each local density by the naive independent factor
$(1-1/\ell)^2$ gives the stated singular series. Outside the finitely
many primes dividing $ABC$, its local factor is
\[
 \frac{1-2/\ell}{(1-1/\ell)^2}
 =1-\frac1{(\ell-1)^2}.
\]
The nonzero tail therefore converges to a positive value.
Admissibility makes the remaining factors positive; inadmissibility
supplies a zero factor.
\end{proof}

An inadmissible relation has a prime $\ell$ dividing $P(n)Q(n)$
for every integer $n$. Simultaneous primality can then occur only
when $P(n)=\ell$ or $Q(n)=\ell$, allowing at most two parameter values.
Thus local obstruction need not exclude every prime pair, but it
precludes a positive-density two-prime law. Conversely, admissibility
alone supplies no asymptotic count.

\begin{conjecture}[Affine-line nodal counting principle]\label{conj:affine}
Let $Ap+Bq=C$ be a primitive admissible relation with
$AB\ne0$ and $C\ne0$. The non-exceptional nodal counts obey the
following two asymptotic laws.

\smallskip
\noindent
Unbounded-line regime. Suppose $AB<0$, and multiply the
relation by $-1$ if necessary so that $A<0<B$. Then
$P(n),Q(n)\to+\infty$ as $n\to+\infty$. Choose an integer $n_0$
such that $P(n),Q(n)>1$ for all $n\ge n_0$.
As $X\to\infty$,
\[
 \#\{n\in\mathbb Z:n_0\le n\le X,\ P(n),Q(n)\in\mathbb P\}
 \sim
 \mathfrak S(A,B,C)
 \sum_{n=n_0}^{\lfloor X\rfloor}
 \frac1{\log P(n)\log Q(n)}.
\]

\smallskip
\noindent
Bounded-line-family regime. Fix coprime $A,B>0$ and let
$C\to+\infty$ through admissible values. For each $C$, choose a
particular integer solution and write
\[
 P_C(n)=p_0(C)+Bn,
 \qquad Q_C(n)=q_0(C)-An,
\]
and
\[
 I_C:=\{n\in\mathbb Z:P_C(n)>1,\ Q_C(n)>1\}.
\]
Then
\[
 \#\{n\in I_C:P_C(n),Q_C(n)\in\mathbb P\}
 \sim
 \mathfrak S(A,B,C)
 \sum_{n\in I_C}\frac1{\log P_C(n)\log Q_C(n)}
\]
as $C\to+\infty$ through admissible values.
\end{conjecture}

The geometric distinction between the regimes is essential.
When $AB<0$, one fixed line has an unbounded positive ray,
along which both endpoint forms grow. Fixed differences and
Sophie Germain pairs belong to this regime. When $A,B>0$,
positivity bounds both endpoints on each line:
$p<C/A$ and $q<C/B$ when $p,q>1$. Each positive segment therefore
contains only finitely many integer pairs. The asymptotic question
must concern an expanding family of segments as $C$ grows;
Goldbach belongs to this second regime.

Both conjectural formulas count ordered endpoint pairs in the full
cone. In the Goldbach specialization $A=B=1$, the bounded-family
formula counts ordered prime representations of $C$. Restricting
to $t\ge0$ imposes $P_C(n)\le Q_C(n)$ and selects the unordered
representations. Changing the particular solution merely translates
the integer parameter; in the bounded regime it leaves both the
count and the logarithmic sum exactly unchanged.

\begin{remark}[Relation with the Hardy--Littlewood programme]
Conjecture~\ref{conj:affine} is a Goodspeed-spacetime formulation of classical
Hardy--Littlewood--Dickson prime-pair heuristics, not independent
arithmetic evidence for them. The unbounded-line regime is the simultaneous-primality prediction for
two nonproportional affine-linear forms, including fixed prime gaps and
Sophie Germain pairs. It may also be viewed as the degree-one, two-polynomial specialization
of the Bateman--Horn heuristic~\cite{BatemanHorn}. The bounded-line-family regime includes the Hardy--Littlewood
prediction for binary Goldbach representations. The contribution
of the wave construction is geometric unification: these problems
become directional intersection laws for one arithmetic nodal set.
The exact affine dictionary and local admissibility factors are
unconditional; the asserted asymptotic counts remain conjectural.

These conjectures concern one-dimensional directional counts. Section~\ref{sec:counting-laws}
returns to unconditional quantitative results, including the positive
fixed-gap detector and the two-dimensional macroscopic nodal density law.
\end{remark}

\subsection{Counting laws and macroscopic nodal geometry}
\label{sec:counting-laws}

We now return to unconditional quantitative statements. Positivity gives a
finite detector whose floor recovers an exact prime-pair count. At the
two-dimensional level, the prime number theorem gives a macroscopic density
law for the full prime-node measure. Neither result supplies the lower
bounds needed for infinitude on a prescribed horizontal slice.

\begin{lemma}[Exact Goodspeed values at composite integers]
\label{lem:sepcomp}
If \(n\ge2\) is composite, then
\[
G(n)
=
\frac{\sin^2(\pi/n)}{\pi^2},
\]
and consequently
\[
G(n)\ge\frac{4}{\pi^2n^2}.
\]
\end{lemma}

\begin{proof}
At an integer \(n\),
\[
G(n)
=
\frac{\sin^2(\pi W(n))}{\pi^2},
\qquad
W(n)=\frac{(n-1)!+1}{n}.
\]

Suppose first that \(n>4\) is composite. Then
\[
n\mid(n-1)!.
\]
Indeed, write \(n=ab\) with \(2\le a\le b<n\). If \(a<b\), the
distinct factors \(a\) and \(b\) both occur in \((n-1)!\), so their
product \(n\) divides the factorial. If \(a=b\), then \(a\ge3\), and
both \(a\) and \(2a\) occur among \(1,\ldots,n-1\); their product
\(2a^2\) is divisible by \(n=a^2\).

Hence
\[
W(n)=m+\frac1n
\]
for some integer \(m\), and therefore
\[
\sin^2(\pi W(n))
=
\sin^2\!\left(\frac{\pi}{n}\right).
\]

The remaining composite case is \(n=4\), for which
\[
W(4)=\frac74
\]
and
\[
\sin^2\!\left(\frac{7\pi}{4}\right)
=
\sin^2\!\left(\frac{\pi}{4}\right).
\]
Thus
\[
G(n)
=
\frac{\sin^2(\pi/n)}{\pi^2}
\]
for every composite \(n\ge2\).

Finally, the chord bound
\[
\sin u\ge\frac{2u}{\pi},
\qquad
0\le u\le\frac{\pi}{2},
\]
applied to \(u=\pi/n\), gives
\[
G(n)
=
\frac{\sin^2(\pi/n)}{\pi^2}
\ge
\frac{4}{\pi^2n^2}.
\]
\end{proof}

\begin{theorem}[Positive fixed-gap detector]\label{thm:detector}
Fix a positive even integer $h$. For every
integer $Y>h+1$, put
\[
T_3^*(Y):=
\frac{4\pi^2\log Y}{\sin^2(\pi/Y)}
\]
and define
\[
E_h(Y):=
\sum_{n=2}^{Y-h}
\exp\left(
-T_3^*(Y)\bigl(G(n)+G(n+h)\bigr)
\right).
\]
Then
\[
0\le E_h(Y)-C_h(Y)<Y^{-3},
\qquad
C_h(Y)=\lfloor E_h(Y)\rfloor.
\]
Every summand is nonnegative, and no
cancellation is used. Moreover,
\[
T_3^*(Y)\sim4Y^2\log Y
\qquad (Y\to\infty).
\]
This choice of temperature is strictly smaller
than $\pi^2Y^2\log Y$.
\end{theorem}

\begin{proof}
For real $u\ge2$, the function
\[
g(u):=\frac{\sin^2(\pi/u)}{\pi^2}
\]
is decreasing.

If both $n$ and $n+h$ are prime, then
$G(n)=G(n+h)=0$, so the corresponding
summand equals $1$. These terms contribute
exactly $C_h(Y)$.

Otherwise at least one endpoint $m$ is
composite, with $2\le m\le Y$.
By Lemma~\ref{lem:sepcomp},
\[
G(n)+G(n+h)
\ge g(m)\ge g(Y).
\]
Consequently every remaining summand is
at most
\[
\exp\left(-T_3^*(Y)g(Y)\right)
=\exp(-4\log Y)=Y^{-4}.
\]
There are fewer than $Y$ such terms.
Hence
\[
0\le E_h(Y)-C_h(Y)<Y^{-3}<1.
\]
Since $C_h(Y)$ is an integer, the floor
identity follows.

Finally, $\sin(\pi/Y)\sim\pi/Y$
gives
\[
T_3^*(Y)\sim4Y^2\log Y.
\]
The strict inequality
$\sin(\pi/Y)>2/Y$ for $Y>2$
gives
\[
T_3^*(Y)<\pi^2Y^2\log Y.
\]
\end{proof}

The theorem gives a positive, cancellation-free expression from which
the exact finite count can be recovered. It does not imply that
$C_h(Y)$ is unbounded. To obtain prescribed-gap infinitude from this
representation, one would still need a lower bound forcing
$\mathcal E_h(Y)$ to grow without bound. The detector transfers the
prime-pair counting problem into a particular analytic expression;
its positivity alone does not resolve that problem.

For the macroscopic statement, define the prime-only endpoint and
nodal measures
\[
 \mu_{\mathbb P}:=\sum_{p\in\mathbb P}\delta_p,
 \qquad
 \mathcal N_{\mathbb P}
 :=L_\#\bigl(\mu_{\mathbb P}\otimes\mu_{\mathbb P}\bigr),
\]
where $L(p,q)=((p+q)/2,(q-p)/2)$. Thus $\mathcal N_{\mathbb P}$
is obtained from $\mathcal N_G$ by deleting every atom with an
endpoint equal to $1$. It retains ordered prime pairs, diagonal
pairs, and both signs of time.

\begin{theorem}[Macroscopic nodal density law for Goodspeed nodes]\label{thm:spacetimeWeyl}
For every $\Phi\in C_c(\mathcal C_+)$, extended by zero
outside $\mathcal C_+$,
\[
 \frac{\log^2R}{R^2}
 \int_{\mathbb R^2}
 \Phi\!\left(\frac{x}{R},\frac{t}{R}\right)
 \,d\mathcal N_{\mathbb P}(x,t)
 \longrightarrow
 2\int_{\mathcal C_+}\Phi(x,t)\,dx\,dt
\]
as $R\to\infty$. Equivalently, with
$D_R(x,t)=(x/R,t/R)$,
\[
 \frac{\log^2R}{R^2}(D_R)_\#\mathcal N_{\mathbb P}
 \Longrightarrow 2\,dx\,dt
 \qquad\text{vaguely on }\mathcal C_+.
\]
\end{theorem}

\begin{proof}
Put
\[
 \eta_R:=\frac{\log R}{R}
 \sum_{p\in\mathbb P}\delta_{p/R}.
\]
For $0<a<b$, the prime number theorem gives
$\eta_R((a,b])\to b-a$. It follows that
$\eta_R\Longrightarrow du$ vaguely on $(0,\infty)$.
The masses on compact intervals are uniformly bounded, so
approximation by finite sums of product test functions gives
\[
 \eta_R\otimes\eta_R\Longrightarrow du\,dv
 \qquad\text{on }(0,\infty)^2.
\]
Since $L$ is a homeomorphism from the positive quadrant onto
$\mathcal C_+$, the function $\Phi\circ L$ has compact support
in that quadrant. Homogeneity of $L$ gives
\[
 \begin{aligned}
 &\frac{\log^2R}{R^2}
 \int_{\mathbb R^2}\Phi(D_R(x,t))\,d\mathcal N_{\mathbb P}(x,t)\\
 &\qquad=
 \int_{(0,\infty)^2}\Phi(L(u,v))\,
 d(\eta_R\otimes\eta_R)(u,v)\\
 &\qquad\longrightarrow
 \int_{(0,\infty)^2}\Phi(L(u,v))\,du\,dv.
 \end{aligned}
\]
The inverse change of variables is $u=x-t$, $v=x+t$, with
\[
 \left|\det\frac{\partial(u,v)}{\partial(x,t)}\right|
 =\left|\det
 \begin{pmatrix}1&-1\\1&1\end{pmatrix}\right|=2.
\]
Thus the last integral equals
$2\int_{\mathcal C_+}\Phi(x,t)\,dx\,dt$, as required.
\end{proof}

The limiting density $2$ is precisely the characteristic Jacobian
factor. The arithmetic input is the classical prime number theorem
applied separately to the two endpoint variables. This controls the
full two-dimensional cloud without estimating a correlation on any
prescribed one-dimensional slice.

Let $\pi(Y):=\#\{p\in\mathbb P:p\le Y\}$ denote the prime-counting
function. An exact average over positive even differences gives
another unconditional consequence.

\begin{corollary}[Average fixed-gap count]\label{cor:averagegap}
For every integer $Y\ge3$,
\[
 \sum_{\substack{2\le h\le Y\\h\ \mathrm{even}}}C_h(Y)
 =\binom{\pi(Y)-1}{2}.
\]
Consequently, as $Y\to\infty$,
\[
 \sum_{\substack{2\le h\le Y\\h\ \mathrm{even}}}C_h(Y)
 \sim\frac{Y^2}{2\log^2Y},
\]
and
\[
 \max_{\substack{2\le h\le Y\\h\ \mathrm{even}}}C_h(Y)
 \ge(1+o(1))\frac{Y}{\log^2Y}.
\]
\end{corollary}

\begin{proof}
Every unordered pair of distinct odd primes $p<q\le Y$ has
exactly one positive even difference $h=q-p$, necessarily at
most $Y$, and contributes once to $C_h(Y)$. Conversely, a prime
pair of positive even difference cannot involve $2$, so every
contribution arises from such an unordered pair. There are
$\pi(Y)-1$ odd primes at most $Y$, proving the exact identity.
The prime number theorem gives the asymptotic formula.
There are $\lfloor Y/2\rfloor=Y/2+O(1)$ positive even values
of $h\le Y$; the largest summand is at least their average,
giving the final bound.
\end{proof}

This is a \emph{moving-gap} consequence: at every sufficiently
large scale $Y$, some even gap $h=h(Y)$ has at least the stated
number of prime-pair occurrences. The maximizing gap may vary
with $Y$. The average does not establish that a single fixed
gap has arbitrarily many occurrences.

The remaining fixed-gap question can be stated entirely in the
notation of this article. Write $\mathbf1_{\mathbb P}$ for the
prime indicator.

\begin{proposition}[Sharp fixed-gap obstruction]\label{prop:sharp}
For a prescribed positive even integer $h$, the following
are equivalent, with limits taken through integer $Y$:
\begin{enumerate}
 \item[(i)] The line $t=h/2$ contains infinitely many
 non-exceptional arithmetic nodes.

 \item[(ii)] $C_h(Y)\to\infty$.

 \item[(iii)] $\mathcal E_h(Y)\to\infty$.

 \item[(iv)] The sums
 \[
 \sum_{2\le n\le Y}
 \mathbf1_{\mathbb P}(n)\mathbf1_{\mathbb P}(n+h)
 \]
 are unbounded as $Y\to\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
The fixed-slice dictionary of Section~\ref{sec:goldbach-prime-pair-slices} identifies the nodes
in (i) with the prime pairs counted by $C_h$. Each finite
endpoint range contains only finitely many such pairs, and
$C_h(Y)$ is nondecreasing. Thus (i) and (ii) are equivalent.
Exactly,
\[
 C_h(Y)=\sum_{2\le n\le Y-h}
 \mathbf1_{\mathbb P}(n)\mathbf1_{\mathbb P}(n+h),
\]
while the sum in (iv) is $C_h(Y+h)$. A fixed shift of the
cutoff does not change unboundedness, proving equivalence
with (iv). Finally, Theorem~\ref{thm:detector} gives
\[
 0\le\mathcal E_h(Y)-C_h(Y)\le Y^{-3}\longrightarrow0,
\]
which proves equivalence with (iii).
\end{proof}

Although $\mathcal E_h(Y)$ need not be monotone, the same
estimate shows that its unboundedness is equivalent to all
the conditions of Proposition~\ref{prop:sharp}: unboundedness forces the
nondecreasing count $C_h(Y)$ to tend to infinity, and then so
does the detector. The present Goodspeed theory proves none
of these unboundedness assertions for an arbitrary prescribed
positive even $h$. The missing ingredient is a quantitative
lower bound forcing unbounded growth of the intersection of
the positive-real prime divisor with its translate by $h$.
This is the classical prime-pair correlation problem.

Section~\ref{sec:rational-affine-slices} makes the local side of this distinction exact.
For every positive even $h$, the relation $q-p=h$ is
admissible and $\mathfrak S(-1,1,h)>0$. These local congruence
densities describe survival of the pair modulo each prime;
their positivity supplies no global lower bound for $C_h(Y)$.
In particular, exact local admissibility does not estimate the
simultaneous-primality sum in Proposition~\ref{prop:sharp}. The unresolved
step is global prime correlation.

The macroscopic nodal density law concerns a different scale of information.
A line has zero area in its limiting measure, and the fixed
microscopic slice $t=h/2$ becomes $t=h/(2R)$ after rescaling.
Vague convergence of the two-dimensional measure does not yield
the one-dimensional lower bounds needed on that prescribed
slice. Thus the positive detector, the exact all-gap average,
and the macroscopic nodal density law coexist with the unresolved
fixed-gap problem:
\[
  \begin{gathered}
 \text{A prescribed slice requires prime-correlation estimates;}\\
 \text{the full two-dimensional nodal cloud has an unconditional scaling law.}
 \end{gathered}
\]
This distinction will be placed in the broader context of the classification
and left-tail results in the final synthesis of Section~\ref{sec:discussion}. Goodspeed spacetime
provides exact arithmetic structure and unconditional global counting laws,
while prescribed directional infinitude remains governed by classical arithmetic
correlation problems.

\section{Synthesis and outlook}
\label{sec:discussion}

The three constructions developed above arise from the same
Wilson--Gamma function but probe different aspects of its geometry.
Taken together, they separate three levels of structure:
\[
\text{formal discrete organization},
\qquad
\text{proved local complex geometry},
\qquad
\text{real arithmetic nodal geometry}.
\]
This separation is useful because the logical status of the three
levels is different.

Section~\ref{sec:classif} gives a global discrete model for the zero set.  The
normalized Gaussian coordinate
\[
\widehat\xi_G\in\mathbb Z[i]
\]
contains the large-scale lattice geometry, while the residue
\[
\lambda_5\in\mathbb Z/5\mathbb Z
\]
uniformly records the remaining half-plane and sheet information.
Together they recover every formally admissible TUCKE state.  The
formal combinatorics and reconstruction are proved; what remains open
is the global analytic realization problem.  In particular, the
Fundamental Classification Conjecture asks whether every zero of
\(G\) realizes exactly one admissible state and whether every
admissible state is realized by exactly one zero.

Section~\ref{sec:canonicintro} supplies a substantial analytic realization without assuming
that conjecture.  Near the puncture \(0\), the canonical Family
\((-i)\) tail is proved to exist, to be simple and asymptotically
isolated, and to be governed by the single holomorphic germ
\[
z_c^+=c^{-1/2}Z(c^{-1/2}).
\]
The same germ also produces the mirror tail on the negative-real side.
In the discrete language of Section~\ref{sec:classif}, these two branches occupy the
eventual \(k=0\) and \(k=-1\) Family \((-i)\) columns.  Thus the
left-tail theory gives an explicit region in which the formal
classification and the analytic zero geometry meet.

The local tail also exhibits a second phenomenon that is independent
of the global classification problem.  Its asymptotic coefficients
retain the Gamma coefficients in triangular form.  Once the canonical
integer labels are fixed, the real-part jet recovers
\[
\gamma,\zeta(2),\zeta(3),\ldots.
\]
More strongly, the exact unlabelled zero cloud near \(0\) determines
the Wilson germ up to its integer gauge within the normalized
real-symmetric candidate class, and in the Gamma specialization that
gauge is fixed by the Gamma normalization.  The subsequent
Newton--Laplace--Mellin--M\"obius reconstruction then recovers the
prime-zeta function on \(\Re s>1\).  The arithmetic functions appearing
in this chain are classical; the inverse-geometric content is that
they can be reconstructed from a non-real zero configuration without
using the positive-real prime zeros as input.

Section~\ref{sec:introduction} begins from the opposite end of the theory.  It requires
neither the Fundamental Classification Conjecture nor the left-tail
inverse problem.  Its input is only the already known real divisor
\[
\mathcal P_1=\{1\}\cup\mathbb P.
\]
The Goodspeed wave
\[
Q_G(x,t)
=
\frac12\bigl(G(x-t)+G(x+t)\bigr)
\]
places every ordered pair
\[
(p,q)\in\mathcal P_1^2
\]
at the node
\[
\left(
\frac{p+q}{2},
\frac{q-p}{2}
\right).
\]
The characteristic coordinates therefore recover the two endpoints
exactly, and the complete characteristic jet separates into the two
real-axis jets of \(G\).

This endpoint geometry organizes several classical arithmetic
relations in a common plane:
\[
p+q=N
\quad\Longleftrightarrow\quad
x=\frac N2,
\]
\[
q-p=h
\quad\Longleftrightarrow\quad
t=\frac h2,
\]
and, more generally,
\[
Ap+Bq=C
\quad\Longleftrightarrow\quad
\text{a rational affine line in Goodspeed spacetime}.
\]
Accordingly, Goldbach representations, twin primes, prescribed prime
differences, Sophie Germain pairs, and general two-prime affine
relations appear as directional questions for a single nodal set.

The geometric reformulation does not alter the arithmetic difficulty
of those problems.  The nodal parametrization, measure projections,
characteristic-jet splitting, Hessian identities, affine-line
dictionary, and local admissibility factors are unconditional.  The
positive fixed-gap detector gives an exact finite count, and the
macroscopic nodal density law gives an unconditional two-dimensional
scaling limit derived from the prime number theorem.  By contrast,
infinitude on a prescribed one-dimensional slice still requires
prime-correlation estimates.  In particular, Goldbach existence,
twin-prime infinitude, Polignac-type assertions, and the asymptotics
described in Conjecture~\ref{conj:affine} retain their classical conjectural status.

The contrast between Sections~\ref{sec:canonicintro} and~\ref{sec:introduction} is therefore especially useful.
Section~\ref{sec:canonicintro} asks how much arithmetic can be reconstructed from the
\emph{non-real} zero geometry of \(G\); Section~\ref{sec:introduction} asks how the already
known \emph{real} arithmetic divisor is reorganized by characteristic
evolution.  The first is an inverse problem, while the second is a
geometric encoding problem.  Neither should be interpreted as replacing
the classical arithmetic input underlying the Gamma function or the
prime-distribution problems that arise on prescribed slices.

Several natural problems remain open.  The most immediate is the global
analytic realization of the formal lattice of Section~\ref{sec:classif}.  The local
left-tail theory shows that a nontrivial portion of this geometry can
be controlled directly, but a complete effective exhaustion of the
remaining Family \((-i)\) and Type~2 configurations is still missing.
The invariant-coincidence problem similarly remains global, despite
its validity on the positive generated branches and several negative
subclasses.

A second direction concerns stability of the inverse theory.  The
reconstruction results of Section~\ref{sec:canonicintro} are exact-data statements.  It
would be natural to ask which parts of the Gamma germ, the zeta values,
or the prime-zeta function can be recovered stably from finitely many
or perturbed non-real zero locations, and how the quartic separation
of the canonical tail affects such estimates.

A third direction is to extend the nodal viewpoint beyond the affine
relations treated in Section~\ref{sec:introduction}.  Rational affine slices are especially
natural because they are exactly equivalent to two-variable affine
Diophantine relations.  Other geometric subsets of the characteristic
plane may encode different arithmetic constraints, but their usefulness
would depend on arithmetic information not supplied by the wave equation
alone.  Likewise, passing to logarithmic characteristic coordinates
suggests a complementary multiplicative geometry in which products and
ratios of prime endpoints replace sums and differences.

The common theme is that the Goodspeed function supports several
distinct but compatible geometries.  Its non-real zeros admit a formal
Gaussian organization; one canonical part of that organization is
governed analytically by a single holomorphic germ and carries an
inverse arithmetic structure; and its real arithmetic divisor generates
an exact nodal geometry for the wave equation.  These results do not
close the global classification or the classical prime-correlation
problems.  They instead identify a common analytic object in which
discrete classification, local complex asymptotics, and arithmetic
endpoint geometry can be studied within one framework.


\begin{thebibliography}{9}

\bibitem{BatemanHorn}
P.~T. Bateman and R.~A. Horn,
\emph{A heuristic asymptotic formula concerning the distribution of prime numbers},
Math. Comp. \textbf{16} (1962), 363--367.

\bibitem{ChenZerosPoles}
H.-T.~Chen,
\emph{On locating the zeros and poles of a meromorphic function},
J. Comput. Appl. Math. \textbf{402} (2022), 113796.

\bibitem{ConnesWilson}
A.~Connes,
\emph{Around Wilson's theorem},
J. Number Theory \textbf{194} (2019), 1--7.

\bibitem{Dickson1904}
L.~E. Dickson,
\emph{A new extension of Dirichlet's theorem on prime numbers},
Messenger of Mathematics \textbf{33} (1904), 155--161.

\bibitem{Froberg1968}
C.-E. Fr\"{o}berg, 
\emph{On the prime zeta function}, 
BIT 8 (1968), 187-202.

\bibitem{GoldbergOstrovskii}
A.~A. Goldberg and I.~V. Ostrovskii,
\emph{Value Distribution of Meromorphic Functions},
Translations of Mathematical Monographs, vol.~236,
American Mathematical Society, Providence, RI, 2008.

\bibitem{cfg4} S.\ A.\ Hambleton, H.\ C.\ Williams, Cubic fields with geometry, CMS Books in Mathematics, Springer, 2018.

\bibitem{HardyLittlewood1923}
G.~H. Hardy and J.~E. Littlewood,
\emph{Some problems of `Partitio numerorum'; III: On the expression of a number as a sum of primes},
Acta Math. \textbf{44} (1923), 1--70.
\newblock DOI: \href{https://doi.org/10.1007/BF02403921}{10.1007/BF02403921}.

\bibitem{HardyWright}
G.~H. Hardy and E.~M. Wright,
\emph{An Introduction to the Theory of Numbers},
6th ed., revised by D.~R. Heath-Brown and J.~H. Silverman,
Oxford University Press, Oxford, 2008.

\bibitem{KrishnapurKurlbergWigman}
M.~Krishnapur, P.~Kurlberg, and I.~Wigman,
\emph{Nodal length fluctuations for arithmetic random waves},
Ann. of Math. (2) \textbf{177} (2013), no.~2, 699--737.
\newblock DOI: \href{https://doi.org/10.4007/annals.2013.177.2.8}
{10.4007/annals.2013.177.2.8}.

\bibitem{Nevanlinna}
R.~Nevanlinna,
\emph{Analytic Functions},
translated from the second German edition by P.~Emig,
Grundlehren der Mathematischen Wissenschaften, vol.~162,
Springer-Verlag, New York--Berlin, 1970.

\bibitem{DLMF}
NIST Digital Library of Mathematical Functions,
F.~W.~J. Olver, A.~B. Olde Daalhuis, D.~W. Lozier,
B.~I. Schneider, R.~F. Boisvert, C.~W. Clark,
B.~R. Miller, B.~V. Saunders, H.~S. Cohl, and
M.~A. McClain, eds.,
Release 1.2.8, 15 September 2026,
\url{https://dlmf.nist.gov/}.

\bibitem{Maynard2015}
J.~Maynard, \emph{Small gaps between primes},
Ann. of Math. (2) \textbf{181} (2015), no.~1, 383--413.
DOI: 10.4007/annals.2015.181.1.7.

\bibitem{Polymath8b}
D.~H.~J. Polymath,
\emph{Variants of the Selberg sieve, and bounded intervals containing many primes},
Res. Math. Sci. \textbf{1} (2014), Art.~12.

\bibitem{StraussPDE}
W.~A. Strauss,
\emph{Partial Differential Equations: An Introduction},
2nd ed., John Wiley \& Sons, Hoboken, NJ, 2007.

\bibitem{Zhang}
Y.~Zhang,
\emph{Bounded gaps between primes},
Ann. of Math. (2) \textbf{179} (2014), no.~3, 1121--1174.

\end{thebibliography}
\end{document}